\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{array,longtable}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\hypersetup{
  pdftitle={Galashin's Conjecture 4.3 via a convex gradient},
  pdfauthor={Adam Guetz},
  pdfsubject={External-review proof candidate for the loopless case of Galashin's Conjecture 4.3},
  pdfkeywords={critical varieties, positroids, convex gradients, bounded affine permutations, Grassmannians}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Meas}{Meas}
\DeclareMathOperator{\Crit}{Crit}
\DeclareMathOperator{\Span}{Span}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Hess}{Hess}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Thef}{\Theta_f^{>0}}
\newcommand{\Theadm}{\Theta_f^{\mathrm{adm}}}
\newcommand{\Critf}{\Crit_f^{>0}}
\newcommand{\ba}{\bar f}
\newcommand{\PaperDOI}{\href{https://doi.org/10.5281/zenodo.25139932}{\nolinkurl{10.5281/zenodo.25139932}}}

\newcommand{\CertDOI}{\href{https://doi.org/10.5281/zenodo.21664478}{\nolinkurl{10.5281/zenodo.21664478}}}
\newcommand{\SourceSupplementRef}{\href{https://doi.org/10.5281/zenodo.25221344}{\nolinkurl{10.5281/zenodo.25221344}}}
\newcommand{\SourceSupplementSHA}{\texttt{bd1ebdf1514cf114264b651642c39bbd}\allowbreak\texttt{fe7145e945bbd485a882cc61b6339ef4}}

\title{Galashin's Conjecture 4.3 via a convex gradient}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628};
\texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process''
for authorship and review status.}}
\date{December 15, 2026\\Earlier version: \PaperDOI}

\begin{document}
\maketitle

\begin{abstract}
For a loopless bounded affine permutation $f$, let $\Theadm$ be the admissible angle chamber and let
$\Thef\subseteq\Theadm$ be Galashin's gauge slice, cut out by fixing one angle in each crossing
component. Let $\Meas_f$ be the critical measurement map defined in
\cite[\S\S1.2--1.3]{Galashin}, and let $\Critf$ be its image
\cite[Def.~1.8]{Galashin}. Conjecture~4.3 of \cite{Galashin} asserts that
$\Meas_f\colon\Thef\to\Critf$ is a homeomorphism. We present an argument for the conjecture,
covering every loopless $f$ uniformly in $(k,n)$, by exhibiting a
convex-analytic structure. After the Muller--Speyer left twist
\cite{MullerSpeyer} and passage to logarithmic Grassmann-necklace coordinates $R_f$, the measurement
map becomes the \emph{gradient} of an explicit potential:
\[
   R_f\circ\Meas_f \;=\; G_f \;=\; \nabla\Psi_f,\qquad
   \Psi_f(\theta)=\sum_{e}L\bigl(\delta_e(\theta)\bigr),\quad L'(u)=\log\sin u,
\]
where the sum is over the directed edges $e=(p,q)$ of the crossing graph $G_f^{\,x}$ and
$\delta_e=\theta_{\widetilde q}-\theta_p\in(0,\pi)$ is the corresponding admissibility angle, read in
Galashin's affine lift $\theta_{j+n}=\theta_j+\pi$ with $\widetilde q$ the forward lift of $q$ past $p$
(see \eqref{eq:delta-def}). Its Hessian is
$H_f=B\operatorname{diag}(\cot\delta_e)B^{\mathsf T}$, with $B$ the directed vertex--edge incidence
matrix. Although an individual cotangent can be negative, the crossing edges partition into
edge-disjoint \emph{winding-one} cycles, and a cotangent cycle inequality makes $H_f$ positive
semidefinite with kernel exactly the crossing-component shifts. Convexity on a gauge slice then makes
$G_f$ an injective local diffeomorphism, and $\Meas_f^{-1}=G_f^{-1}\circ R_f$ is a constructive
continuous inverse, characterized by a strictly convex minimization on the gauge slice. The critical cell
is moreover a real-analytic submanifold, and $\Meas_f$ a real-analytic diffeomorphism onto it.

The gradient identity rests on an exact combinatorial fact: the cyclic row-difference of the
twisted-necklace exponent matrix in \cite[Prop.~5.12]{Galashin} is the incidence matrix $B$. We give a
uniform half-open cyclic-arc argument for that identity, with no enumeration of cells, and two independent arguments for the
winding-one partition, one by a finite window induction, which is machine checked, and one from a reduced
alternating strand diagram. Quantitatively, if every crossing
angle is at least $\eta$, the cycle decomposition gives the sharp single-cycle modulus
$\kappa_m^\star(\eta)=[\cot\eta-(m-1)\cot((m-1)\eta)]/m$, a graph-Laplacian sandwich for $H_f$, and an
inverse-Lipschitz estimate in logarithmic necklace-gradient coordinates.

As an application, the main theorem combined with Proposition~8.9 of \cite{Galashin} gives, in every rank, a constructive
homeomorphism from $\Crit_f^{>0}$ to the dual critical variety of the shift $f^\downarrow$; for the
electrical permutation of any matching $\tau$, this restricts to a homeomorphism between the critical
electrical and critical Ising loci of the same generalized region. The boundary behaviour of that shift,
together with a partition-independent sharp modulus for the dense cyclic five-cell, is developed in the
companion paper \cite{GuetzBoundary}; nothing in this paper depends
on it.
\end{abstract}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection*{Critical measurement maps and the main theorem}
Let $f$ be a loopless bounded affine permutation of rank $k$ on $[n]$ in the sense of
\cite[\S2.1, Def.~2.1]{Galashin} --- the notion introduced by Knutson--Lam--Speyer
\cite{KnutsonLamSpeyer}, equivalent to Postnikov's decorated permutations
\cite[Def.~13.3, Thm.~17.1]{Postnikov}. An
$f$-admissible tuple is an angle tuple $\theta=(\theta_1,\dots,\theta_n)$ satisfying
$\theta_p<\theta_q<\theta_p+\pi$ for every $f$-crossing $p<q$; these form the \emph{ambient admissible
chamber} $\Theadm\subseteq\R^n$. Fixing one angle in each connected component of the crossing graph
$G_f^{\,x}$ cuts out Galashin's \emph{gauge slice} $\Thef\subseteq\Theadm$
\cite[\S4, eq.~(4.3)]{Galashin}; throughout, $\Thef$ denotes that slice and never the ambient chamber.
The boundary measurement of the critical edge weights on any reduced graph
\cite[\S\S1.2--1.3]{Galashin} defines the critical measurement map
$\Meas_f$ on the ambient chamber (at generic angles it is the span of the curve of
\cite[Def.~1.15 and Thm.~1.17]{Galashin}), and $\Critf:=\Meas_f(\Theadm)$ is its image
\cite[Def.~1.8]{Galashin}. By Galashin's gauge invariance the map is still onto $\Critf$ when restricted to
the slice (\eqref{eq:gauge-surjectivity} in \S\ref{sec:setup}). Conjecture~4.3 of \cite{Galashin} states:
\begin{quote}
$\Meas_f\colon\Thef\to\Critf$ is a homeomorphism.
\end{quote}
The conjecture is immediate when the crossing graph
$G_f^{\,x}$ has no edges --- every component is then a single label, the gauge fixes every angle, and
$\Thef$ is a point. Beyond that, Theorem~4.4
of \cite{Galashin} proves it for the top cells $f=f_{k,n}$, $1\le k\le n$ \cite[\S9]{Galashin}; the
general loopless case is the subject of Conjecture~4.3. Our main theorem addresses it for every
loopless $f$, including coloops.

The restriction to the positive real chamber is essential. Example~5.7 of \cite{Galashin} gives two
distinct complex parameter tuples with the same critical measurement for $f_{3,4}$; exactly one of the
corresponding angle tuples lies in $\Theta_{f_{3,4}}^{>0}$. Thus there is no contradiction with the
top-cell theorem or with Theorem~\ref{thm:main}: the convexity mechanism below is intrinsically real.

\begin{theorem}\label{thm:main}
For every loopless bounded affine permutation $f$, the critical measurement map
$\Meas_f\colon\Thef\to\Critf$ is a homeomorphism. Moreover the inverse is constructive:
$\Meas_f^{-1}=G_f^{-1}\circ R_f$, where $R_f$ reads off logarithmic twisted Grassmann-necklace coordinates (equivalently, logarithmic
ratios of the ordinary necklace minors, Remark~\ref{rem:untwisted}) and $G_f^{-1}$ inverts the gradient of the explicit convex potential $\Psi_f$ of
\eqref{eq:potential} below. Equivalently, for every $X\in\Critf$,
\begin{equation}\label{eq:variational-inverse}
 \Meas_f^{-1}(X)=\operatorname*{argmin}_{\theta\in\Thef}
 \bigl\{\Psi_f(\theta)-\langle R_f(X),\theta\rangle\bigr\}.
\end{equation}
The minimizer exists and is unique for these targets.
\end{theorem}

The twist is needed to prove the gradient identity, not to invert the map. By
Remark~\ref{rem:untwisted}, $R_f$ is read off the ordinary Grassmann-necklace minors, and
Corollary~\ref{cor:necklace-embedding} restates Theorem~\ref{thm:main} in terms of them alone: the map
\[
 N_f\colon\Critf\to\mathbb P^{n-1}_{>0},\qquad X\mapsto\bigl[\Delta_{I_1}(X):\cdots:\Delta_{I_n}(X)\bigr],
\]
is a topological embedding, with $X=\Meas_f\bigl(G_f^{-1}(-P_fD\log N_f(X))\bigr)$. So the ratios of the
$n$ necklace minors of a critical point determine it, and recovering it needs no evaluation of the twist.
Corollary~\ref{cor:analytic-critical} strengthens both statements: $\Critf$ is a real-analytic submanifold, $\Meas_f$ is
a real-analytic diffeomorphism onto it, and $N_f$ is a real-analytic embedding.

\paragraph{A consequence: the critical Gr--OG shift.}
Combined with Galashin's Proposition~8.9 \cite{Galashin}, Theorem~\ref{thm:main} gives, for every loopless $f$, a
constructive homeomorphism from the critical cell of $f$ to the dual critical cell of Galashin's shift
$f^\downarrow(p)=f(p-1)$. For the electrical permutation of a matching it restricts to a homeomorphism from
the critical electrical locus to the critical Ising locus. Corollary~\ref{cor:shift} in \S\ref{sec:shift}
states it precisely; it concerns critical loci only (Remark~\ref{rem:shift-scope}).

\subsection*{The idea: the measurement map is a convex gradient}
\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/clh_convex_gradient_inverse.pdf}
\caption{The proof architecture after the Muller--Speyer twist and logarithmic necklace coordinate change. The map becomes the gradient of an explicit potential; the row-difference and winding-cycle identities make its Hessian positive definite on the gauge slice, exposing the constructive inverse.}
\label{fig:clh-architecture}
\end{figure}
The proof does not manipulate $\Meas_f$ directly. Two coordinate changes reveal a variational structure.
First, the Muller--Speyer left twist $\widetilde\tau$ (\cite[\S5.4]{Galashin}, \cite{MullerSpeyer}) is an
automorphism of the open positroid variety, and Galashin's boundary-measurement formula
(\cite[Prop.~5.12]{Galashin}) makes the twisted Grassmann-necklace Pl\"ucker coordinates explicit monomials
in the edge factors. Taking logarithms of their absolute values, and using the hinge identity
$\lvert[\![t_q,t_p]\!]_+\rvert=2\sin\delta_e$ of Lemma~\ref{lem:hinge} --- proved in \S\ref{sec:bracket}
from Galashin's bracket $[\![x,y]\!]=x/y-y/x$ and the specialization $t_p=e^{i\theta_p}$, and equal to the
chord length $\lvert e^{2i\theta_q}-e^{2i\theta_p}\rvert$ of \cite[Rem.~1.2]{Galashin} --- defines a
continuous map $R_f$ from $\Critf$ to a Euclidean space with
\begin{equation}\label{eq:gradient}
   R_f\circ\Meas_f \;=\; G_f \;=\; \nabla\Psi_f, \qquad
   \Psi_f(\theta)=\sum_{e}L(\delta_e(\theta)),\quad L'(u)=\log\sin u.
\end{equation}
Thus, in these coordinates, the measurement map is the gradient of the potential $\Psi_f$. Its Hessian is
\begin{equation}\label{eq:hessian}
   H_f(\theta)=\Hess\Psi_f = B\operatorname{diag}\bigl(\cot\delta_e(\theta)\bigr)B^{\mathsf T},
\end{equation}
where $B$ is the directed vertex--edge incidence matrix of $G_f^{\,x}$ (column $e_q-e_p$ for $e=(p,q)$).
A gradient map is injective on any convex domain where its potential is strictly convex; and an injective
gradient map whose Hessian is nonsingular is, by the inverse function theorem, a homeomorphism onto its
open image, with a continuous inverse. The
content of the theorem is therefore reduced to a single convexity statement:

\begin{quote}
$\Psi_f$ is convex on $\Theadm$, with $H_f\succeq0$ and $\ker H_f$ exactly the crossing-component shifts.
\end{quote}

This is not obvious --- $\cot\delta_e<0$ when $\delta_e>\pi/2$, so $\Psi_f$ is \emph{not} convex edge by
edge. The resolution (\S\ref{sec:convex}) is combinatorial: the crossing edge set partitions into
edge-disjoint \emph{winding-one} cycles, and a cotangent inequality shows each cycle contributes a positive
semidefinite form. Grouped this way, the negative cotangents are dominated exactly.

\subsection*{Contributions and proof architecture}
The new results are organized around the following chain, which Figure~\ref{fig:clh-architecture}
summarizes.
\begin{enumerate}
\item The twisted logarithmic necklace coordinates turn the critical measurement map into the explicit
gradient~\eqref{eq:gradient}. The combinatorial identity behind it is
$P_fDM_N=B$: cyclic row differences of the necklace exponents in
\cite[Prop.~5.12]{Galashin} give the crossing-graph incidence matrix
(Proposition~\ref{prop:rowdiff}).
\item The crossing edges of every loopless $f$ admit an edge-disjoint partition into winding-one
directed cycles (Proposition~\ref{prop:wp}). Together with the cotangent cycle inequality, this proves
positive semidefiniteness of~\eqref{eq:hessian}, with kernel exactly the component shifts
(Proposition~\ref{prop:psd}).
\item Strict convexity on the gauge slice makes $G_f$ injective and, by the inverse function theorem, a
homeomorphism onto its open image. The continuous coordinate map $R_f$ then gives the constructive inverse in
Theorem~\ref{thm:main}, including its variational form~\eqref{eq:variational-inverse}; inverting $G_f$
at any point of its image is that same minimization (Corollary~\ref{cor:gradient-preimage}).
\item The inverse needs only the ordinary necklace minors: $X\mapsto[\Delta_{I_1}(X):\cdots:\Delta_{I_n}(X)]$
embeds $\Critf$ in $\mathbb P^{n-1}_{>0}$, and the twist enters only the proof of the gradient identity
(Remark~\ref{rem:untwisted} and Corollary~\ref{cor:necklace-embedding}). The critical cell is a
real-analytic submanifold, and the measurement map and this embedding are real-analytic
(Corollary~\ref{cor:analytic-critical}).
\item The same Hessian decomposition yields the sharp single-cycle modulus and a fixed-partition
graph-Laplacian sandwich (Theorem~\ref{thm:sharp-cot} and
Corollary~\ref{cor:sharp-laplacian-sandwich}).
\item Combining Theorem~\ref{thm:main} with \cite[Prop.~8.9]{Galashin} produces the all-rank critical
Gr--OG shift and the critical electrical--Ising correspondence of Corollary~\ref{cor:shift}; Remark~\ref{rem:shift-scope}
says what it does not give.
\end{enumerate}

The definitions of the critical curve, admissibility chamber, measurement map, and necklace exponent
formula are taken from \cite{Galashin}; the left twist is the automorphism of open positroid varieties
constructed by Muller--Speyer \cite{MullerSpeyer}. Sections~\ref{sec:gradient}--\ref{sec:homeo} prove
the convex-gradient homeomorphism, and Section~\ref{sec:shift} derives the shift corollary.

Theorem~\ref{thm:main} is stated for loopless $f$, as Conjecture~4.3 is; Remark~\ref{rem:loops} records what a
looped extension would involve, which we do not claim. The companion paper \cite{GuetzBoundary}
develops the same machinery at the boundary and in finite computer-assisted results; nothing here
depends on it (Appendix~\ref{app:scope}).

Many of the claims are formally verified in Lean~4 with Mathlib, some in a conditional form;
Appendix~\ref{app:lean-interface} describes the formal source, deposited as the source supplement
(\SourceSupplementRef), and its Table~\ref{tab:formal-map} gives the formal status of each numbered result.
Among others, the table marks as formalized the row-difference identity (Proposition~\ref{prop:rowdiff}),
the winding-one partition (Proposition~\ref{prop:wp}), the cotangent cycle inequality (Lemma~\ref{lem:cot}),
positive semidefiniteness (Proposition~\ref{prop:psd}) and the sharp cycle inequality
(Theorem~\ref{thm:sharp-cot}). Lean constructs neither the critical measurement map nor the Muller--Speyer
twist, so Lean proves Theorem~\ref{thm:main} only in a conditional form, which assumes four geometric hypotheses (the
measurement map is continuous and onto the critical cell, the twisted necklace coordinates are continuous, and the
monomial formula of \cite[Prop.~5.12]{Galashin} holds). These stand for
\cite[Props.~5.1, 4.2 and~5.12 and Lem.~5.13]{Galashin} and the twist of \cite{MullerSpeyer}; Lean does not show
that Galashin's objects satisfy them.

The figures illustrate and are used in no proof. Most draw the running example of \S\ref{sec:setup}.
Their values were computed in Lean: combinatorial values by evaluating
the formal definitions of Appendix~\ref{app:lean-interface} or by direct count, real values in
floating point. Each caption says which.

\subsection*{Relation to earlier work}
The immediate antecedent is Kenyon's critical dimer model \cite{Kenyon}, from which Galashin constructs critical
cells on isoradial plabic tilings \cite[Introduction and \S1.2]{Galashin}. Kenyon's critical dimer weight
$2\sin\alpha$ \cite[\S2.3]{Kenyon} is the sine factor of Lemma~\ref{lem:hinge}, and his variational argument for
isoradial embeddings \cite[\S8]{Kenyon}, which obtains strict concavity by restricting a sum of per-rhombus
functions to a linear subspace, is a close antecedent of the mechanism here in the embedded regime. When every
$\delta_e<\pi/2$ the Hessian~\eqref{eq:hessian} is a graph Laplacian with positive weights. The admissible chamber
also permits $\delta_e>\pi/2$, where individual weights are negative (folded rhombi, which also occur in the
isoradial immersions of \cite{BoutillierCimasoniDeTiliere}); there the winding-one cycles of
Proposition~\ref{prop:wp} preserve positivity.

The potential itself is classical: $\Psi_f$ is minus a sum of Lobachevsky functions, a total hyperbolic volume
of ideal polyhedra over the winding-one cycles (Appendix~\ref{app:volume}). So Proposition~\ref{prop:psd} says
that this volume is concave in the angles, the analytic mechanism of the Casson--Rivin programme
\cite{Rivin1994,Rivin1996} and of Bobenko and Springborn's variational principles for circle patterns
\cite{BobenkoSpringborn}, and Lemma~\ref{lem:cot} reduces to the classical cotangent formula for the Dirichlet
energy on a triangle \cite{Duffin}, \cite[Lem.~5]{PinkallPolthier}; for every $m$ at once it is the critical
case of Yuan's convexity of special Lagrangian level sets \cite[Lem.~2.1]{Yuan}. What is new is the setting and the
decomposition: the variables are the $n$ circle positions, the relation $\sum_{e\in Z}\delta_e=\pi$ is an identity
in $\theta$ rather than a constraint, and the new ingredient is Proposition~\ref{prop:wp}, that the crossing graph
of every loopless bounded affine permutation decomposes into inscribed polygons each winding once around the
circle. Appendix~\ref{app:volume} gives the identification, the comparison, and what this reading does not give,
boundary control in particular.

\section{Setup}\label{sec:setup}

We follow Galashin's conventions \cite[\S1,\S4,\S5]{Galashin}. Let $f$ be loopless of rank $k$ on $[n]$,
with induced permutation $\ba$ and Grassmann necklace $(I_r)_{r\in[n]}$, $I_{r+1}=(I_r\setminus\{r\})\cup\{f(r)\}$.
The \emph{crossing graph} $G_f^{\,x}$ has vertex set all of $[n]$ \cite[eq.~(4.1)]{Galashin}, with an edge
$\{p,q\}$ whenever $p,q$ form an $f$-crossing; we orient it $p\to q$ when the
$\varepsilon$-resolved boundary endpoints occur clockwise as $b^+_{s_p},b^+_{s_q},b^-_p,b^-_q$, where
$s_x=\ba^{-1}(x)$ (\cite[\S5.4]{Galashin}). A label fixed by $\ba$ is an isolated vertex, not an omitted
one. Its connected components partition $[n]$ as $C^{(1)}\sqcup\dots\sqcup C^{(c_f)}$
\cite[\S4.4]{Galashin}; the component-shift
vectors $\{\mathbf 1_C:C\text{ a component}\}$ span the gauge directions, so $\operatorname{rank}B=n-c_f$.

\paragraph{The gauge slice.}
Recall from \S\ref{sec:intro} that $\Critf:=\Meas_f(\Theadm)$ is the image of the ambient chamber.
That image is already attained on the slice:
\begin{equation}\label{eq:gauge-surjectivity}
   \Meas_f(\Thef)=\Meas_f(\Theadm)=\Critf .
\end{equation}
This is Galashin's gauge invariance: adding a common constant to the angles
$\theta_p$ of the labels $p$ in one connected component $C$ of $G_f^{\,x}$ leaves $\Meas_f(\theta)$
unchanged \cite[Prop.~4.2 and the paragraph following it]{Galashin}, and such component shifts move any
admissible $\theta$ into the slice, so that $\Meas_f\colon\Thef\to\Critf$ is surjective
\cite[\S4.1, the sentence after eq.~(4.3)]{Galashin}. Component shifts also preserve admissibility,
because the two labels of an $f$-crossing are by construction joined by an edge of $G_f^{\,x}$ and hence
lie in the same component, so every $\delta_e$ is unchanged; the shifted tuple is therefore again in
$\Theadm$. We use \eqref{eq:gauge-surjectivity} once, in the proof of Theorem~\ref{thm:main}, and it is
what supplies surjectivity there.

\paragraph{A running example.}
Most figures draw one cell: $f=(3,5,6,7,9)$, with $n=5$, $k=3$ and induced permutation $\ba=(3,5,1,2,4)$,
at the admissible angles $\theta/\pi=(0,0.1,0.7,0.3,0.8)$. Its directed crossing edges are
\[
 E_f=\{(1,2),(2,3),(2,4),(3,5),(4,5),(5,1),(5,2)\},
\]
two of them, $(5,1)$ and $(5,2)$, wrapped in the sense of \S\ref{sec:delta}; the crossing graph is
connected. The figures take it through the paper in order: the admissible chamber, the hinge, the gradient,
the partition into winding-one cycles, and the Hessian. Appendix~\ref{app:worked-example} gives its necklace
rows and matrices.

\subsection{The admissibility angles \texorpdfstring{$\delta_e$}{delta e}}\label{sec:delta}

Throughout we use Galashin's affine convention: a tuple $\theta\in\R^n$ is extended to a sequence
indexed by $\Z$ by
\begin{equation}\label{eq:affine-lift}
   \theta_{j+n}=\theta_j+\pi\qquad(j\in\Z)
\end{equation}
\cite[eq.~(3.1)]{Galashin}. For a directed crossing edge $e=(p,q)$ of $G_f^{\,x}$ let $\widetilde q$ be
the \emph{forward lift} of $q$ past $p$, that is $\widetilde q=q$ if $p<q$ and $\widetilde q=q+n$ if
$p>q$, and set
\begin{equation}\label{eq:delta-def}
   \delta_e(\theta):=\theta_{\widetilde q}-\theta_p
   \;=\;\theta_q-\theta_p+\pi\cdot\mathbf 1[p>q].
\end{equation}
An edge with $p>q$ is called \emph{wrapped}. We use the lift to keep the potential
real-valued: the orientation of $G_f^{\,x}$ is given by the endpoint rule above,
so on a wrapped edge the raw difference $\theta_q-\theta_p$ lies in $(-\pi,0)$
and $\log\sin(\theta_q-\theta_p)$ is undefined over $\R$.

With \eqref{eq:delta-def}, admissibility is exactly positivity of the angles:
\begin{equation}\label{eq:adm-delta}
   \theta\in\Theadm
   \iff
   0<\delta_e(\theta)<\pi\ \text{ for every directed crossing edge } e .
\end{equation}
Indeed, \cite[Def.~1.6]{Galashin} imposes $\theta_p<\theta_q<\theta_p+\pi$ for every $f$-crossing $p<q$.
If $e=(p,q)$ with $p<q$ this reads $\delta_e=\theta_q-\theta_p\in(0,\pi)$ directly; if $e=(p,q)$ with
$p>q$, the same inequality applied to the pair $q<p$ gives $\theta_p-\theta_q\in(0,\pi)$, hence
$\delta_e=\pi-(\theta_p-\theta_q)\in(0,\pi)$. In particular $\sin\delta_e>0$ and
$\ell_e:=\log\sin\delta_e$ is defined on all of $\Theadm$.
Figure~\ref{fig:clh-lean-admissible} shows $\Theadm$ on two planes through a point of the worked example of Appendix~\ref{app:worked-example}.
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_admissible.pdf}
\caption{The admissible set $\Theadm$ on two planes through $\theta$, for $\ba=(3,5,1,2,4)$ and $\theta/\pi=(0,0.1,0.7,0.3,0.8)$, in the coordinates $(s,t)$ of the point $\theta+\pi(s\,h+t\,v)$. (a) $h=e_3$, $v=e_4$: a rectangle; the plane lies in the affine space of the gauge slice ($h_1=v_1=0$). (b) $h=(1,1,0,0,0)$, $v=e_2$: a triangle. Each side lies on one hyperplane $\delta_e=0$ of \eqref{eq:adm-delta}. Numerical values, in floating point.}
\label{fig:clh-lean-admissible}
\end{figure}

Two consequences of \eqref{eq:delta-def} are used repeatedly. First, the oriented increment is
unaffected by the lift,
\begin{equation}\label{eq:delta-increment}
   \partial_\theta\delta_e=e_q-e_p ,
\end{equation}
so $\delta_e$ is an \emph{affine} (not linear) function of $\theta$, constant along component shifts.
Second, passing from $\theta_q$ to its lift $\theta_q+\pi$ leaves $\lvert\sin\delta_e\rvert$ and
$\cot\delta_e$ unchanged but \emph{reverses the sign} of $\sin\delta_e$; the quantity the potential needs
is $\sin\delta_e>0$, and that is what \eqref{eq:adm-delta} delivers.
With the edge orientations, and hence $B$, fixed, writing
$\ell_e=\log\lvert\sin(\theta_q-\theta_p)\rvert$ gives the same gradient values;
the $\pi$-periodicity of cotangent likewise leaves the Hessian unchanged.
The lift supplies the real domain of $L'=\log\sin$ and the positive cycle
angles whose sum is $\pi$, as used in the convexity argument below. This
invariance under adding $\pi$ does not authorize changing edge orientations.
Figure~\ref{fig:clh-lean-gauge} shows two shifts of $\theta$ on the worked example: one constant on the crossing component, which changes no $\delta_e$, and one that is not.
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_gauge.pdf}
\caption{The shift $\theta\mapsto\theta+0.05\pi\,h$ for $\ba=(3,5,1,2,4)$ and $\theta/\pi=(0,0.1,0.7,0.3,0.8)$. Points are $e^{2i\theta_p}$ before (filled) and after (open); bars give $G_f=B\ell$ at each label. (a) $h=(1,1,1,1,1)$, constant on the crossing component: every $\delta_e$ and $G_f$ are unchanged. (b) $h=e_1$, which moves $\theta_1$ alone: $\delta_{1\to2}$ and $\delta_{5\to1}$ change, and $G_f$ with them. Numerical values, in floating point.}
\label{fig:clh-lean-gauge}
\end{figure}

Finally we record the cycle identity that Lemma~\ref{lem:cot} will consume. A directed cycle
$Z=(p_1\to p_2\to\cdots\to p_m\to p_1)$ of crossing edges has winding one --- total exit-advance $n$ ---
if and only if it has exactly one descent in the cyclic label order, i.e.\ exactly one wrapped edge (see
the closing paragraph of \S\ref{sec:wp-combinatorial-bridge} --- a forward reference; nothing in
\S\ref{sec:wp-combinatorial-bridge} depends on this section, so there is no circularity). Lifting each
successive exit forward, the
sum of \eqref{eq:delta-def} along $Z$ telescopes to $\theta_{p_1+n}-\theta_{p_1}$, so by
\eqref{eq:affine-lift}
\begin{equation}\label{eq:cycle-sum}
   \sum_{e\in Z}\delta_e(\theta)=\pi
   \qquad\text{for every winding-one cycle }Z\text{ and every }\theta .
\end{equation}
This is an identity in $\theta$ on all of $\R^n$, not a constraint cutting out $\Theadm$.

\subsection{Galashin's complex parameters, the bracket, and the hinge identity}\label{sec:bracket}

The exponent formula we import is stated in the complex parameters of \cite[\S1.4]{Galashin}, so we fix
that notation here rather than inside the proof that uses it. Let $\mathcal G_{\mathrm{red}}(f)$ be the
set of reduced planar bipartite graphs in the disk with strand permutation $\ba$, and for a weight
function $\mathrm{wt}$ on $E(G)$ let $\Meas_G(\mathrm{wt}):=(\Delta_I(G,\mathrm{wt}))_{I\in\binom{[n]}k}$
be the vector of dimer partition functions, viewed in $\Gr(k,n)$ when it is nonzero
\cite[\S1.1,\S5.1]{Galashin}. Let $\widetilde\tau$ denote the Muller--Speyer \emph{left twist}
automorphism of the open positroid variety $\Pi_f^\circ$ (\cite[\S5.4, eq.~(5.6)]{Galashin},
\cite{MullerSpeyer}).

For $x,y\in\C^*$ put
\begin{equation}\label{eq:bracket}
   [\![x,y]\!]:=\frac xy-\frac yx ,
\end{equation}
and for $t=(t_1,\dots,t_n)\in(\C^*)^n$ let $\mathrm{wt}_t$ be the weight function which gives an interior
edge labelled $\{p,q\}$, $p<q$, the weight $[\![t_q,t_p]\!]$ and every boundary edge the weight $1$
\cite[Def.~1.12, eq.~(1.4)]{Galashin}. Following \cite[\S5.4]{Galashin} we abbreviate
\begin{equation}\label{eq:bracket-plus}
   [\![t_p,t_q]\!]_+=[\![t_q,t_p]\!]_+:=[\![t_q,t_p]\!]\qquad(1\le p<q\le n),
\end{equation}
which is the symmetric form in which the brackets appear in \eqref{eq:gal512}. The tuple $t$ is
$f$-admissible when $t_p\ne\pm t_q$ for every $f$-crossing $\{p,q\}$, and
\begin{equation}\label{eq:theta-circ}
   \Theta_f^{\circ}:=\{t\in(\C^*)^n:\ t\ \text{is }f\text{-admissible and }
   t_{p_1}=\cdots=t_{p_{c_f}}=1\}
\end{equation}
\cite[eq.~(5.2)]{Galashin} is the complex analogue of the gauge slice $\Thef$, with $p_1,\dots,p_{c_f}$
the same component representatives that cut out $\Thef$ in \cite[eq.~(4.3)]{Galashin}.

Angles enter through the specialization of \cite[eq.~(5.1)]{Galashin},
\begin{equation}\label{eq:t-of-theta}
   t_p:=\exp(i\theta_p)\qquad(p\in[n]),
\end{equation}
under which $\mathrm{wt}_\theta=\tfrac1{2i}\,\mathrm{wt}_t$ on interior edges. The two weight functions
are gauge-equivalent, so \cite[Lem.~5.13]{Galashin} gives, for every contracted $G\in\mathcal G_{\mathrm{red}}(f)$
(one with no vertex of degree~$2$ that is not adjacent to the boundary, \cite[Def.~4.1]{Galashin})
and every $f$-admissible $\theta$,
\begin{equation}\label{eq:meas-identification}
   \Meas_G(\mathrm{wt}_t)=\Meas_G(\mathrm{wt}_\theta)=\Meas_f(\theta)\quad\text{in }\Gr(k,n),
\end{equation}
the last equality being the square-move invariance by which $\Meas_f(\theta)$ is defined
\cite[\S1.2]{Galashin}. Thus \eqref{eq:gal512} below, although written in $t$, is a statement about
$\Meas_f(\theta)$.

\begin{lemma}[Hinge identity]\label{lem:hinge}
Under \eqref{eq:t-of-theta}, for every directed crossing edge $e=(p,q)$ and every $\theta\in\Theadm$,
\begin{equation}\label{eq:hinge}
   \bigl\lvert[\![t_q,t_p]\!]_+\bigr\rvert=2\sin\delta_e(\theta).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:bracket} and \eqref{eq:t-of-theta}, for any $a,b\in[n]$,
$[\![t_a,t_b]\!]=e^{i(\theta_a-\theta_b)}-e^{-i(\theta_a-\theta_b)}=2i\sin(\theta_a-\theta_b)$, so
$\lvert[\![t_a,t_b]\!]\rvert=2\lvert\sin(\theta_a-\theta_b)\rvert$. Both orientations of the edge are now
covered. If $p<q$, \eqref{eq:bracket-plus} gives $[\![t_q,t_p]\!]_+=[\![t_q,t_p]\!]$ and
$\delta_e=\theta_q-\theta_p\in(0,\pi)$, so both sides equal $2\sin(\theta_q-\theta_p)$. If $p>q$ --- the
wrapped case --- then $[\![t_q,t_p]\!]_+=[\![t_p,t_q]\!]$ because $q<p$, whose modulus is
$2\lvert\sin(\theta_p-\theta_q)\rvert=2\sin(\theta_p-\theta_q)$ by admissibility, while
$\delta_e=\pi-(\theta_p-\theta_q)$ gives $\sin\delta_e=\sin(\theta_p-\theta_q)$. The two sides agree
again.
\end{proof}

\begin{remark}[the hinge is a chord length]\label{rem:chord}
Setting $v_r:=\exp(2i\theta_r)$, Galashin observes that $\sin(\theta_q-\theta_p)=\tfrac12\lvert
v_q-v_p\rvert$ \cite[Rem.~1.2]{Galashin}. So \eqref{eq:hinge} says that the edge factor of a crossing is
the distance between two points $v_p,v_q$ on a circle, and the argument of the sine is pinned by that
reading: $\lvert[\![t_q,t_p]\!]_+\rvert=\lvert v_q-v_p\rvert$, not $c\sin(\delta_e/2)$ or
$c\sin(2\delta_e)$. For $k=3$, $n=4$, \cite[Ex.~1.9]{Galashin} reads the resulting Pl\"ucker coordinates
as the side lengths of a convex inscribed quadrilateral. Admissibility does not put all $n$ points in
cyclic order: for $f=(3,5,6,7,9)$ and $\theta/\pi=(0,0.1,0.7,0.3,0.8)$, the worked example of
Appendix~\ref{app:worked-example}, every crossing angle lies in $(0,\pi)$,
yet labels $3$ and $4$ are out of order. The vertices of each winding-one cycle are in cyclic order, since
their angles $2\delta_e$ are positive and sum to $2\pi$; that is all the volume reading of
Appendix~\ref{app:volume} uses.
\end{remark}

Figure~\ref{fig:clh-lean-hinge} draws the points $v_r$ and the chords $\lvert v_q-v_p\rvert$ for the worked example of Appendix~\ref{app:worked-example}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_hinge.pdf}
\caption{The points $v_r=e^{2i\theta_r}$ on the unit circle for $f=(3,5,6,7,9)$ and $\theta/\pi=(0,0.1,0.7,0.3,0.8)$. Each directed crossing edge $e=(p,q)$ is the chord from $v_p$ to $v_q$, labelled by its length $\lvert v_q-v_p\rvert=2\sin\delta_e$ as in \eqref{eq:hinge}; the table lists $\delta_e/\pi$ and $2\sin\delta_e$. Numerical values, in floating point.}
\label{fig:clh-lean-hinge}
\end{figure}

\subsection{The necklace exponent matrix}\label{sec:mn}

The \emph{necklace exponent matrix} $M_N$ has rows indexed by the necklace positions
$r\in[n]$ and columns by unordered pairs $\{p,q\}$; by Galashin's Proposition~5.12 (eq.~(5.8), displayed
as \eqref{eq:gal512} below) the twisted
Pl\"ucker coordinate $\Delta_{I_r}(\widetilde\tau(\cdot))$ is a monomial whose $\{p,q\}$-exponent is determined by the
pair's misalignment/crossing class together with the membership of $p,q$ in $I_r$. We index $B$ by the
same set of unordered pairs: since the crossing relation is antisymmetric (again the closing paragraph of
\S\ref{sec:wp-combinatorial-bridge}, a forward reference of the same harmless kind), a pair $\{p,q\}$
carries at
most one directed crossing edge, and we let its $B$-column be $e_q-e_p$ when $p\to q$ is that edge and
the zero column when $\{p,q\}$ carries no crossing. With this convention $M_N$ and $B$ have the same
column set, the vector $\ell=(\ell_e)$ is understood as extended by an arbitrary value on non-crossing
pairs, and every such value is annihilated by the corresponding zero column of $B$. All identities below
are proved column by column, so the extension is immaterial.

\subsection{Coloops, and the component reduction}\label{sec:reduction}

A label fixed by $\ba$ --- a coloop, $f(p)=p+n$ --- is an isolated vertex of $G_f^{\,x}$ and carries no
crossing (proved in the ``Coloops'' step of Proposition~\ref{prop:rowdiff}), so it contributes nothing to
$\Psi_f$, to $B$, or to $H_f$. The fixed-point-free case is
therefore the essential one. Two independent devices make this precise, and we record both because they
discharge different worries: Proposition~\ref{prop:rowdiff} is proved below \emph{with coloops allowed},
so no statement in this paper carries a fixed-point-free hypothesis; and the component reduction of
Appendix~\ref{app:reduction} independently factors the whole problem over the components of $G_f^{\,x}$.

The component reduction is not needed for Theorem~\ref{thm:main}: no statement of
\S\S\ref{sec:gradient}--\ref{sec:shift} assumes $\ba$ fixed-point-free. Appendix~\ref{app:reduction} states and
proves it as Lemma~\ref{lem:reduction}, with the product structure of $\Critf$ that it gives.

\begin{remark}[loops: a proof candidate for the extension, not claimed here]\label{rem:loops}
Galashin states Conjecture~4.3 for loopless $f$ only, and Theorem~\ref{thm:main} is stated on exactly that
domain. Read verbatim for a looped $f$ (a reading that is ours, not Galashin's), \cite[Def.~1.8]{Galashin} makes
a loop a lollipop whose column of $\Meas_f$ vanishes, and deleting it reduces the looped statement to
Theorem~\ref{thm:main} for $f$ with its loops deleted; \S\ref{app:loops} gives the argument, whose combinatorial
facts are Lean theorems. This is a proof candidate under that reading; \emph{none of it is claimed in this
paper}, whose scope remains loopless.
\end{remark}

\section{The measurement map is a gradient}\label{sec:gradient}

\subsection{The row-difference identity}
The engine of \eqref{eq:gradient} is an exact integer-matrix identity between Galashin's necklace exponents
and the crossing incidence. Let $D$ be the cyclic forward row-difference $(Dz)_r=z_{r+1}-z_r$ and let
$P_f$ be the necklace relabeling $(P_fz)_x=z_{s_x}$.

\begin{proposition}\label{prop:rowdiff}
For every loopless $f$,
\[
   P_f\,D\,M_N \;=\; B,
\]
where $M_N$ is the necklace-row restriction of Galashin's Proposition~5.12 exponent matrix and $B$ is the
directed incidence matrix of $G_f^{\,x}$, both indexed by unordered pairs as in \S\ref{sec:mn}.
\end{proposition}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_matrix_small.pdf}
\caption{The row-difference identity for $\ba=(3,1,2)$. The columns are the three crossings $1\to2$, $2\to3$, $3\to1$, each with $s_p=q$. Rows of $M_N$ are necklace positions; rows of $P_fDM_N$ and $B$ are exit labels. Thus the negative arc indicators become incidence columns, with $-1$ at the tail and $+1$ at the head.}
\label{fig:clh-matrix-small}
\end{figure}

\paragraph{Why the identity holds.}
Each crossing $p\to q$ contributes to the necklace exponents through a single column: by Galashin's
Proposition~5.12, recalled as \eqref{eq:gal512} in Appendix~\ref{app:rowdiff-proof}, the $\{p,q\}$ column of $M_N$
is minus the indicator of the cyclic half-open arc of rows $(s_p,s_q]$, and a pair carrying no crossing has a zero
column. The cyclic row difference of that column is supported on the arc's two ends: it is $-1$ at row $s_p$,
just before the arc begins, and $+1$ at row $s_q$, where it ends. The relabeling $P_f$
sends rows $s_p,s_q$ to the labels $p,q$, so the column becomes $e_q-e_p$, the incidence column of
$p\to q$. Figure~\ref{fig:clh-matrix-small} shows this for $\ba=(3,1,2)$. What takes work is computing
the columns: reading the necklace sets $I_r$ as arcs, sorting each pair into Galashin's misalignment and
crossing classes, and checking every coincidence of endpoints, coloops included. Appendix~\ref{app:rowdiff-proof}
gives that proof in full, with the bookkeeping lemma on the resolved boundary that it rests on.

\begin{remark}[Finite corroboration, not a premise]\label{rem:finite-corroboration}
Independent reimplementations of the necklace rows and pair classes found no row-difference mismatch on
any fixed-point-free cell with $3\le n\le8$, nor on any loopless cell with a coloop and $n\le7$;
Appendix~\ref{app:lean-interface} (\emph{Finite checks}) records them. They are corroboration, not
premises.
\end{remark}

\subsection{Degree balance}\label{sec:degree-balance}
The gradient identity uses one counting fact about the crossing graph: every vertex has as many incoming as
outgoing crossing edges. It is proved directly from the resolved endpoint order, in a $0$-based notation that
Appendix~\ref{app:wp-proof} also uses.

Let
\[
   \mathbb Z_n=\{0,\ldots,n-1\}
\]
with its cyclic order, and let \(\sigma\) be a permutation of
\(\mathbb Z_n\). Put \(s=\sigma^{-1}\). At each boundary position \(i\)
retain two distinct refined points \(i^-,i^+\), in that clockwise order.
For \(p\in\mathbb Z_n\), the chord \(C_p\) is directed from \(s(p)^+\) to
\(p^-\). For distinct \(p,q\), write \(p\to q\) when
\begin{equation}
   s(p)^+,\ s(q)^+,\ p^-,\ q^-
   \label{eq:wp-directed-crossing}
\end{equation}
occur in clockwise cyclic order. Denote the resulting directed edge set by
\(E(\sigma)\), and put
\[
   \operatorname{adv}(p,q)=(q-p)\bmod n\in\{1,\ldots,n-1\}.
\]
The winding of a directed closed walk is its total advance divided by \(n\).

To bridge conventions, identify the \(0\)-based permutation \(\sigma\) of
\(\mathbb Z_n\) used here with the paper's induced permutation \(\ba\) (under
\(x\mapsto x+1\)), so that \(s=\sigma^{-1}\) becomes \(s_x=\ba^{-1}(x)\). Since
\(f\) is loopless, the fixed points of \(\sigma\) are its coloops.  The
directed edge set \(E(\sigma)\) is then exactly the directed crossing-edge set of
\(G_f^{\,x}\): both are read from the same \(\varepsilon\)-resolved endpoint order,
in which each exit \(i^-\) occurs immediately before the entry \(i^+\) at boundary
position \(i\), and the relation \(p\to q\) of \eqref{eq:wp-directed-crossing}
is precisely Galashin's clockwise crossing order
\(b^+_{s_p},b^+_{s_q},b^-_p,b^-_q\).

We first record a direct consequence of the refined endpoint convention.

\begin{proposition}[Direct degree balance]
\label{prop:wp-direct-balance}
For every \(p\in\mathbb Z_n\),
\[
   \operatorname{outdeg}_{E(\sigma)}(p)
   =
   \operatorname{indeg}_{E(\sigma)}(p).
\]
\end{proposition}

\begin{proof}
Fix \(p\), and let
\[
   U_p=(s(p)^+,p^-)
\]
be the open clockwise refined interval. This interval contains whole pairs
\(r^-,r^+\): after leaving \(s(p)^+\), every intermediate boundary position
is encountered first at \(r^-\) and then at \(r^+\), while the two endpoints
of \(U_p\) themselves are excluded. Consequently \(U_p\) contains equally
many entry points and exit points.

For \(q\ne p\), the cyclic-order definition gives
\[
\begin{aligned}
   p\to q
   &\quad\Longleftrightarrow\quad
   s(q)^+\in U_p\ \text{ and }\ q^-\notin U_p,\\
   q\to p
   &\quad\Longleftrightarrow\quad
   q^-\in U_p\ \text{ and }\ s(q)^+\notin U_p.
\end{aligned}
\]
If both endpoints of \(C_q\) lie in \(U_p\), or both lie outside it, the two
chords do not cross. Hence
\[
\begin{aligned}
  \operatorname{outdeg}(p)-\operatorname{indeg}(p)
   &=
   \sum_{q\in\mathbb Z_n}
   \left(
      \mathbf 1_{\{s(q)^+\in U_p\}}
      -
      \mathbf 1_{\{q^-\in U_p\}}
   \right)\\
   &=
   \#\{\text{entry points in }U_p\}
   -
   \#\{\text{exit points in }U_p\}
   =0.
\end{aligned}
\]
\end{proof}

\begin{remark}
The degree-balance proposition (Proposition~\ref{prop:wp-direct-balance})
proves in- and out-degree balance of the directed crossing graph directly
from the refined endpoint order, without the cycle decomposition; it is in
this form that the gradient identity uses it (Proposition~\ref{prop:grad}).
\end{remark}

\subsection{The gradient identity}
Write $\ell_e(\theta)=\log\sin\delta_e(\theta)$ and $G_f(\theta)=B\,\ell(\theta)$.

\begin{proposition}\label{prop:grad}
The map
\[
   R_f(X)\;:=\;P_fD\Bigl(\log\bigl\lvert\Delta_{I_r}(\widetilde\tau(X))\bigr\rvert\Bigr)_{r=1}^{n},
   \qquad R_f\colon\Critf\to\im(B),
\]
is continuous, with $R_f\circ\Meas_f=G_f$, and
\begin{equation}\label{eq:potential}
   G_f=\nabla\Psi_f,\qquad \Psi_f(\theta)=\sum_e L(\delta_e(\theta)),\quad L'(u)=\log\sin u,
\end{equation}
with Hessian $H_f=B\operatorname{diag}(\cot\delta_e)B^{\mathsf T}$.
\end{proposition}

Figure~\ref{fig:clh-lean-potential} draws $L$ and $\Psi_f$ along a line, for the worked example of Appendix~\ref{app:worked-example}.
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_potential.pdf}
\caption{(a) $\log\sin u$ on $(0,\pi)$ and its primitive $L(u)=\int_{\pi/2}^{u}\log\sin t\,dt$, with the tangent of $L$ at $u=0.1\pi$, of slope $\log\sin u$. (b) $\Psi_f(\theta+t\,h)$, with $L$ normalised as in (a), for $h=e_3$, $\ba=(3,5,1,2,4)$ and $\theta/\pi=(0,0.1,0.7,0.3,0.8)$, over the $t$ for which every gap stays in $(0,\pi)$. The tangent at $t=0$ has slope $G_f(\theta)\cdot h$; the curve lies above it. Numerical values, in floating point.}
\label{fig:clh-lean-potential}
\end{figure}

\begin{proof}
From a point $X=\Meas_f(\theta)\in\Critf$, form the left twist $\widetilde\tau(X)$ (regular on the open
positroid cell, \cite{MullerSpeyer}), read its Grassmann-necklace Pl\"ucker coordinates
$\Delta_{I_r}(\widetilde\tau(X))$ (nonzero on the open cell), and take the vector of logarithms of their
absolute values; the projective scale is removed by passing to differences. This is
$R_f(X)$ as displayed in the statement; that it lies in $\im(B)$ follows from the identity
$R_f\circ\Meas_f=B\ell$ proved below, since every point of $\Critf$ is $\Meas_f(\theta)$ for some $\theta$. Take $\theta$ first in the gauge slice, and let $t$ be the complex parameter of
\eqref{eq:t-of-theta}, so that $\widetilde\tau(X)=\widetilde\tau(\Meas_G(\mathrm{wt}_t))$ by
\eqref{eq:meas-identification} and \eqref{eq:gal512} applies verbatim (the last paragraph of this proof
says why, collisions included). Taking $\log\lvert\cdot\rvert$ of \eqref{eq:gal512} turns the monomial
into a linear form,
\[
   \log\lvert\Delta_{I_r}(\widetilde\tau(X))\rvert
   =\bigl(M_N\,\log\lvert[\![t_q,t_p]\!]_+\rvert\bigr)_r
\]
up to the projective constant, and by Lemma~\ref{lem:hinge}
$\log\lvert[\![t_q,t_p]\!]_+\rvert=\ell_e+\log2$ on every crossing pair (the non-crossing columns of
$M_N$ being zero by Proposition~\ref{prop:rowdiff}, the value assigned there is irrelevant, cf.\
\S\ref{sec:mn}). The cyclic row-difference and $P_f$-relabeling then give, via
Proposition~\ref{prop:rowdiff},
$R_f\circ\Meas_f = P_f D M_N\,(\ell+\log2\cdot\mathbf 1)=B\ell = G_f$; the per-edge constant contributes
$(\log2)\,P_fDM_N\mathbf1=(\log2)\,B\mathbf1=0$, because in-degree equals out-degree at every vertex of
$G_f^{\,x}$ by Proposition~\ref{prop:wp-direct-balance}.
Finally $\partial_\theta\ell_e=\cot\delta_e\,\partial_\theta\delta_e$ and
$\partial_\theta\delta_e=e_q-e_p$ (equation~\eqref{eq:delta-increment}, unaffected by the affine lift)
give $G_f=B\ell=\nabla\Psi_f$ with $\Psi_f$ as in \eqref{eq:potential},
and $\Hess\Psi_f=B\operatorname{diag}(\cot\delta_e)B^{\mathsf T}$.
Figure~\ref{fig:clh-lean-incidence} shows the identity $G_f=B\ell$ on the worked example, label by label.
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_incidence.pdf}
\caption{The crossing graph of $\ba=(3,5,1,2,4)$ at $\theta/\pi=(0,0.1,0.7,0.3,0.8)$: the weight $\ell_e=\log\sin\delta_e$ on each edge (ochre) and, at each label $x$, the weights into $x$ minus the weights out of $x$ (black), which is $G_f(\theta)_x=(B\ell)_x$. Numerical values, in floating point.}
\label{fig:clh-lean-incidence}
\end{figure}

Where the identity holds. Galashin states Proposition~5.12 for every $t\in\Theta_f^\circ$ at which
$\Meas_G$ is well defined. For $\theta$ in the gauge slice, $t=e^{i\theta}$ lies in $\Theta_f^\circ$:
the slice fixes the component representatives at angle $0$, so $t_{p_1}=\dots=t_{p_{c_f}}=1$, and
admissibility of $\theta$ gives $t_p\ne\pm t_q$ on every crossing pair. And $\Meas_G$ is well defined at
$t$ by \cite[Lem.~5.13]{Galashin} for a contracted $G$. So the computation above holds at every point of the gauge slice,
including points where two noncrossing labels collide ($t_p=\pm t_q$); no density or continuity
argument is needed. At such a point the vanishing bracket does not occur in the necklace expression,
because colliding labels cannot form a crossing pair and Proposition~\ref{prop:rowdiff} shows that every
noncrossing-pair exponent is zero on every necklace row. And $\Meas_f(\theta)$ stays in the open
positroid cell, where the twist and the nonzero necklace coordinates, hence $R_f$, are defined and
continuous: all interior edge weights of a contracted reduced graph are strictly positive at an admissible tuple
\cite[Prop.~4.2 and its proof]{Galashin}, so $\Meas_f(\theta)\in\Pi_f^{>0}$ \cite[Def.~1.8 and eq.~(2.6)]{Galashin}.
On the ambient chamber the identity follows by a component shift: it moves any $\theta\in\Theadm$ into
the slice without changing $\Meas_f(\theta)$ \cite[Prop.~4.2 and the paragraph following it]{Galashin}
or any $\delta_e$, so neither side of $R_f\circ\Meas_f=G_f$ changes. (A density argument on the locus of
pairwise distinct parameters, which is dense in $\Theadm$, would not serve on the slice itself: when
$c_f\ge2$ the slice fixes all component representatives at the same angle, so that locus does not meet
it.)
\end{proof}

\begin{remark}[recovery from the ordinary necklace minors]\label{rem:untwisted}
The twist is needed to apply \eqref{eq:gal512}, not to evaluate $R_f$. For $A$ in the open positroid cell,
$\Delta_{I_r}(A)=1/\Delta_{I_r}(\widetilde\tau(A))$ for every $r$ \cite[proof of Prop.~5.4]{Galashin}, which
cites \cite[proof of Prop.~6.6]{MullerSpeyer}; a change of representative rescales the necklace minors of
$X$ by one common factor, which $D$ annihilates. Read through this reciprocity, the columns of $M_N$ found in the proof of Proposition~\ref{prop:rowdiff} give the ordinary necklace minors of the measured point themselves: up to one common factor, the minor at $I_r$ is the product of the brackets $[\![t_p,t_q]\!]_+$ over the crossings $p\to q$ with $r\in(s_p,s_q]$, which is Galashin's product formula \cite[Prop.~5.4, eq.~(5.3)]{Galashin}, whose proof takes the same step from \cite[Prop.~5.12]{Galashin}. Since $(Dz)_r=z_{r+1}-z_r$ and $(P_fz)_x=z_{s_x}$,
\begin{equation}\label{eq:untwisted}
   R_f(X)=-P_fD\Bigl(\log\bigl\lvert\Delta_{I_r}(X)\bigr\rvert\Bigr)_{r=1}^{n},\qquad
   \bigl(R_f(X)\bigr)_x=\log\biggl\lvert\frac{\Delta_{I_{s_x}}(X)}{\Delta_{I_{s_x+1}}(X)}\biggr\rvert,
\end{equation}
with the necklace position $s_x+1$ read cyclically. So the angles are recovered from ratios of the ordinary
Grassmann-necklace minors of $X$, and the twist need not be computed; Corollary~\ref{cor:necklace-embedding}
records the consequence.
\end{remark}

\section{The potential is convex}\label{sec:convex}

\subsection{Existence of winding-one partitions}
Both proofs of the partition below use one counting fact about advances, which we state once. For
distinct $p,q\in[n]$ put $\operatorname{adv}(p,q)=(q-p)\bmod n\in\{1,\ldots,n-1\}$.

\begin{lemma}[Closed walks of advance $n$ are simple]\label{lem:winding-simple}
Let $v_0\to v_1\to\cdots\to v_{m-1}\to v_0$ be a closed walk of labels in $[n]$ (or in
$\mathbb Z_n$, as in \S\ref{sec:wp-combinatorial-bridge}) with $m\ge2$ and consecutive vertices
distinct. Its total advance $\sum_i\operatorname{adv}(v_i,v_{i+1})$ (indices modulo $m$) is a
positive multiple of $n$. If it equals $n$, the vertices $v_0,\dots,v_{m-1}$ are pairwise distinct.
\end{lemma}

\begin{proof}
Each advance is at least $1$, and modulo $n$ the advances telescope:
$\sum_i\operatorname{adv}(v_i,v_{i+1})\equiv\sum_i(v_{i+1}-v_i)=0$. If $v_i=v_j$ with $0\le i<j\le m-1$,
the walk splits at that vertex into the closed walks $v_i\to\cdots\to v_j$ and
$v_j\to\cdots\to v_{m-1}\to v_0\to\cdots\to v_i$, with $j-i\ge2$ and $m-(j-i)\ge2$ edges, since a closed walk of one edge would have equal consecutive
vertices. Each has a
total advance that is a positive multiple of $n$, so the whole walk has advance at least $2n$.
\end{proof}

\begin{proposition}[W-P]\label{prop:wp}
For every loopless $f$, the directed crossing-edge set $E_f$ of $G_f^{\,x}$ admits a
partition $\mathcal Z$ into edge-disjoint, vertex-simple directed cycles, each of total
exit-advance $n$ (\emph{winding one}) and length $\ge3$.
Every such partition has the same number of cycles:
\begin{equation}\label{eq:wp-cycle-count}
 |\mathcal Z|=\frac1n\sum_{(p,q)\in E_f}\operatorname{adv}(p,q)
 =\#\{(p,q)\in E_f:p>q\},
 \qquad \operatorname{adv}(p,q)=(q-p)\bmod n\in\{1,\ldots,n-1\}.
\end{equation}
The partition itself need not be unique.
\end{proposition}

Proposition~\ref{prop:wp} is proved in Appendix~\ref{app:wp-proof}, by a finite window induction
from the refined endpoint order alone, which \S\ref{sec:wp-sketch} sketches; that is the proof Lean checks.
A second, geometric proof from a reduced alternating strand diagram is in Appendix~\ref{app:wp-strand}.
Nothing later in the paper depends on which of the two is used.

\paragraph{Choice of partition and scope of the combinatorics.}
For example, the loopless window $f=(3,5,6,7,9)$ has directed crossing edges
\[
 E_f=\{(1,2),(2,3),(2,4),(3,5),(4,5),(5,1),(5,2)\}.
\]
Two distinct winding-one partitions are
\[
 \{(1,2,3,5),(2,4,5)\}
 \quad\text{and}\quad
 \{(1,2,4,5),(2,3,5)\},
\]
where each tuple denotes a cyclic vertex list. Each partition has two cycles,
matching the two wrapped edges $(5,1)$ and $(5,2)$. The Hessian decomposition
below may use any fixed winding-one partition.
Figure~\ref{fig:clh-partitions} draws both choices; Appendix~\ref{app:worked-example} gives the necklace rows and matrices for the same window.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_partitions.pdf}
\caption{Two winding-one partitions for $f=(3,5,6,7,9)$. In each panel the blue solid cycle and the ochre dashed cycle together use every directed crossing edge exactly once. Each cycle has total cyclic advance $5$, hence winding $w=5/5=1$. The partitions differ in how the edges through labels $3$ and $4$ are assigned to cycles.}
\label{fig:clh-partitions}
\end{figure}

The refined-endpoint crossing rule depends only on the induced permutation
$\ba$. Every permutation has a
loopless bounded affine lift, obtained by choosing $p<f(p)\le p+n$; a fixed
point then has $f(p)=p+n$. Thus the purely combinatorial partition statement
also holds for every decorated permutation, by applying the proposition to
that lift. Fixed-point decorations do not alter the directed edge set or its
advances. This observation does not extend the critical measurement theorem
to looped cells; its domain remains the one in Theorem~\ref{thm:main}.

\subsection{How the partition is built}\label{sec:wp-sketch}
Appendix~\ref{app:wp-proof} proves Proposition~\ref{prop:wp} by a construction, from the refined endpoint
order alone; this is the proof Lean checks. Here is how it goes.

It works in a slightly larger class. A \emph{decorated bounded window} is an integer tuple
$w=(w_0,\ldots,w_{n-1})$ with $i\le w_i\le i+n$ whose residues modulo $n$ form a permutation; the window of
$f$ is one of them, with the same crossing edges. A position is \emph{fixed} when its residue is itself and \emph{active} otherwise.
A window whose positions are all fixed has no crossing edges at all.

The construction swaps values. A window with an active position has two consecutive positions $a<b$
in the increasing list of active positions with $w_a<w_b$ (Lemma~\ref{lem:wp-adjacent-active-ascent}).
Write $A=w_a$, $B=w_b$, $\alpha=A\bmod n$ and $\beta=B\bmod n$.
Swapping those two values gives a window $g$ with exactly one more inversion
(Lemma~\ref{lem:wp-measure-decrease}). Repeated swaps therefore reach a
window with every position fixed. Read in reverse, from $g$ back to $w$, one swap changes the crossing
graph in one of four ways (Lemma~\ref{lem:wp-local-transition}, Figure~\ref{fig:clh-window}): it changes
nothing; it subdivides one edge into two, $\alpha\to b$ into $\alpha\to\beta\to b$ or $b\to\beta$ into
$b\to\alpha\to\beta$; or it adds a triangle $b\to\alpha\to\beta\to b$. The triangle winds once, and a
subdivision keeps the total advance of the edge it replaces (Lemma~\ref{lem:wp-winding-arithmetic}). So a
winding-one partition of the edges of $g$ gives one for $w$: keep it, subdivide the one cycle that owns the
replaced edge, or add the triangle as a new cycle. A subdivided cycle still has total advance $n$, so by
Lemma~\ref{lem:winding-simple} it is still vertex-simple. Starting from the empty partition of an all-fixed
window and undoing the swaps one at a time builds a winding-one partition of $E_f$.

The written induction runs on the number of non-inversions; the Lean proof of the same statement
terminates on a different measure (Remark~\ref{rem:machine}).

Appendix~\ref{app:wp-strand} gives a second proof, geometric and not formalized. In a reduced alternating
strand diagram, use the black boundary resolution constructed there. Then each black vertex of the plabic
graph carries a directed cycle of winding one through the labels of its clique. Counted with signs, the steps of these cycles over each ordered pair of
labels are exactly the directed crossing edges. Deleting bigons and splicing the owner cycles when cancelling
opposite steps leaves a winding-one partition of $E_f$.
That proof rests on three imported facts, which Remark~\ref{rem:wp-imports} lists; nothing in the paper
depends on which of the two proofs is used.

\subsection{The cotangent cycle inequality}
\begin{lemma}\label{lem:cot}
Let $\alpha_1,\dots,\alpha_m$ be positive angles with $m\ge3$ and $\sum\alpha_i=\pi$, and let
$d_1,\dots,d_m\in\R$ with $\sum d_i=0$. Then $\sum_i\cot(\alpha_i)\,d_i^2\ge0$, with equality iff all $d_i=0$.
\end{lemma}

\begin{proof}
At most one $\alpha_i$ exceeds $\pi/2$ (two would sum to $>\pi$). Suppose first that all
$\alpha_i\le\pi/2$. At most one of them equals $\pi/2$: two such angles would already sum to $\pi$,
leaving the remaining $m-2\ge1$ positive angles a sum of $0$. Every other cotangent is positive, so the
form is $\ge0$, and it vanishes only if $d_i=0$ whenever $\alpha_i<\pi/2$; the condition $\sum d_i=0$
then forces the remaining $d_i$, if there is one, to vanish as well. Otherwise let $\alpha_m>\pi/2$ and
$S=\pi-\alpha_m=\sum_{i<m}\alpha_i<\pi/2$. Weighted Cauchy--Schwarz gives
$\sum_{i<m}\cot(\alpha_i)d_i^2\ge(\sum_{i<m}d_i)^2/\sum_{i<m}\tan(\alpha_i)$, and strict superadditivity of
$\tan$ on $(0,\pi/2)$ (with all partial sums $\le S<\pi/2$) gives $\sum_{i<m}\tan\alpha_i<\tan S$. Using
$\sum_{i<m}d_i=-d_m$ and $\cot\alpha_m=-\cot S$,
\[
   \sum_i\cot(\alpha_i)d_i^2 > \frac{d_m^2}{\tan S}+\cot(\alpha_m)d_m^2 = \cot(S)d_m^2-\cot(S)d_m^2 = 0
\]
when $d_m\ne0$; if $d_m=0$ the positive terms force all $d_i=0$.
\end{proof}
Without its equality case the lemma is not new: under $\lambda_i=\cot\alpha_i$ it is the convexity of a
critical-phase level set of the special Lagrangian equation, proved by Yuan \cite[Lem.~2.1]{Yuan} by the argument
above (Appendix~\ref{app:volume} gives the substitution).

\subsection{Positive semidefiniteness}
Figure~\ref{fig:clh-winding} sketches the argument of this subsection.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/clh_winding_cycle_hessian.pdf}
\caption{The directed crossing edges partition into edge-disjoint winding-one cycles. Individual cotangent weights may be negative, but each cycle quadratic form is positive semidefinite; their sum has exactly the crossing-component shifts as its kernel.}
\label{fig:clh-winding}
\end{figure}
\begin{proposition}\label{prop:psd}
For every $\theta\in\Theadm$, $H_f(\theta)\succeq0$ and
\[
\ker H_f(\theta)=\Span\{\mathbf1_C:C\text{ a component of }G_f^{\,x}\}.
\]
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:wp} the edge set partitions into winding-one cycles; each edge appears in exactly
one, so \eqref{eq:hessian} gives, for every $h$,
\[
   h^{\mathsf T}H_f h=\sum_{\text{cycles }Z}\ \sum_{e=(p,q)\in Z}\cot(\delta_e(\theta))\,(h_q-h_p)^2.
\]
The angles $\delta_e$ are the lifted ones of \eqref{eq:delta-def}, positive on $\Theadm$ by
\eqref{eq:adm-delta}, and around each winding-one cycle they sum to $\pi$ by \eqref{eq:cycle-sum}.
The $h_q-h_p$ also sum to $0$ around the cycle. Thus Lemma~\ref{lem:cot} makes each inner sum $\ge0$, with equality
iff $h$ is constant along every edge of $Z$. Hence $H_f\succeq0$, and $h\in\ker H_f$ iff $h$ is constant along every crossing
edge, i.e.\ constant on each connected component.
\end{proof}

\paragraph{Convexity from the cycle simplices.}
The proof can be read geometrically. Fix a winding-one partition $\mathcal Z$. On the gauge slice the map
$\theta\mapsto\bigl((\delta_e(\theta))_{e\in Z}\bigr)_{Z\in\mathcal Z}$ is affine, by \eqref{eq:delta-increment}, and
injective, since the partition covers every crossing edge and $\delta(\theta)=\delta(\theta')$ makes $\theta-\theta'$ constant on each component and the slice fixes
one angle in each. By \eqref{eq:adm-delta} and \eqref{eq:cycle-sum} it takes $\Thef$ into the product over
$Z\in\mathcal Z$ of the open simplices $\{\alpha\in(0,\pi)^Z:\sum_{e\in Z}\alpha_e=\pi\}$. On each simplex
$\sum_{e\in Z}L(\alpha_e)$ is strictly convex: its Hessian $\operatorname{diag}(\cot\alpha_e)$ is positive definite on
the directions $\sum_e d_e=0$, by Lemma~\ref{lem:cot}. The potential $\Psi_f$ is the sum of these functions pulled back
along that injective affine map. So $\Psi_f$ need not be convex edge by edge, but it is convex on the cycle simplices,
and the gauge slice inherits strict convexity from them.
Figure~\ref{fig:clh-lean-hessian} shows, at the worked example, the form $h^{\mathsf T}H_fh$ on a plane tangent to the gauge slice and $\Psi_f$ along a segment of the slice.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_hessian.pdf}
\caption{Worked example $\ba=(3,5,1,2,4)$, $\theta/\pi=(0,0.1,0.7,0.3,0.8)$. (a)~The curve $h^{\mathsf T}H_f(\theta)h=1$ for $h=x\,e_3+y\,e_2$, an ellipse: $H_f(\theta)$ is positive definite on directions with $h_1=0$ (Proposition~\ref{prop:psd}). (b)~$\Psi_f$, with $L(u)=\int_{\pi/2}^{u}\log\sin t\,dt$, along $\theta+\pi s\,e_3$ with its chord from $\theta$ to $\theta'=\theta+0.02\pi\,e_3$, and below it $\Psi_f$ minus the chord. Numerical values, in floating point.}
\label{fig:clh-lean-hessian}
\end{figure}

\section{The homeomorphism}\label{sec:homeo}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $f$ be loopless; no fixed-point-free hypothesis is needed, since
Propositions~\ref{prop:rowdiff}, \ref{prop:grad}, \ref{prop:wp} and \ref{prop:psd} are proved for every
loopless $f$ (Remark~\ref{rem:no-fpf}). Readers who prefer the component route may instead invoke
Lemma~\ref{lem:reduction}, whose commuting square \eqref{eq:reduction-square} reduces the statement to
the fixed-point-free factors; the argument below does not use it.

By \eqref{eq:adm-delta} the ambient admissible chamber is $\Theadm=\{0<\delta_e<\pi\}$, an open convex
polyhedron (each $\delta_e$ is an \emph{affine} function of $\theta$ by \eqref{eq:delta-def}, with
gradient \eqref{eq:delta-increment}); it is unbounded, being invariant under the global shift. The gauge
slice $\Thef\subseteq\Theadm$ (one angle fixed per crossing component) is an open convex polytope of
dimension $d_f=n-c_f$: within a component any two labels are joined by a path of crossing edges, and on
each winding-one cycle the $\delta_e$ are positive and sum to $\pi$ by \eqref{eq:cycle-sum}, which bounds
them; the angles of a singleton component are fixed outright by the gauge. Openness is meant in the
affine hull, and it is what the inverse-function step below needs: $\Theadm$ is
open in $\R^n$, being cut out by finitely many strict affine inequalities, so
$\Thef=\Theadm\cap V$, with $V=\{\theta:\theta_{p_1}=\cdots=\theta_{p_{c_f}}=0\}$ an affine subspace of
dimension $n-c_f$, is open in $V$; and $\Thef$ is nonempty, because $\theta_j=\pi j/n$ satisfies every
inequality $\theta_p<\theta_q<\theta_p+\pi$ with $p<q$ and component shifts move it into the slice. So
$V$ is the affine hull of $\Thef$ (Galashin records the same fact after \cite[eq.~(4.3)]{Galashin},
identifying $\Thef$ with the interior of a $d_f$-dimensional polytope). By Proposition~\ref{prop:psd},
$\ker H_f=\Span\{\mathbf1_C\}$ is exactly the gauge directions, so $H_f\big|_{\Thef}\succ0$ everywhere on
$\Thef$: $\Psi_f\big|_{\Thef}$ is strictly convex.

\emph{Surjectivity.} By \eqref{eq:gauge-surjectivity}, $\Meas_f(\Thef)=\Meas_f(\Theadm)=\Critf$: every
admissible $\theta$ is carried into the slice by component shifts, which change neither the $\delta_e$
(both labels of a crossing lie in one component of $G_f^{\,x}$, so no crossing joins distinct components
and $\Theadm$ is shift-invariant) nor the value of $\Meas_f$
\cite[Prop.~4.2 and the paragraph following it]{Galashin}. Hence $\Meas_f\big|_{\Thef}$ is onto $\Critf$.
This is the one place where the theorem uses an input beyond the machinery of
\S\ref{sec:gradient}--\S\ref{sec:convex}: the present paper's coordinates give gauge-invariance of $G_f$,
which does not by itself give gauge-invariance of $\Meas_f$, because $R_f$ is not claimed injective.

\emph{Injectivity.} For $\theta,\theta'\in\Thef$ with $h=\theta'-\theta$,
$h^{\mathsf T}(G_f(\theta')-G_f(\theta))=\int_0^1 h^{\mathsf T}H_f(\theta+th)h\,dt>0$ unless $h=0$; so
$G_f\big|_{\Thef}$ is injective. Since $R_f\circ\Meas_f=G_f$, equal measurements have equal $G_f$, hence
equal $\theta$ in $\Thef$: $\Meas_f$ is injective on $\Thef$.

\emph{Homeomorphism.} $\Psi_f\big|_{\Thef}$ strictly convex with nonsingular Hessian makes
$G_f\big|_{\Thef}$ a local diffeomorphism (inverse function theorem) between the Euclidean spaces $\Thef$
and $\im(B)$ ($\dim\Thef=\dim\im(B)=d_f$, and $\im H_f=\im(B)$ because $\ker H_f=\ker B^{\mathsf T}$);
being globally injective, it is a homeomorphism onto its
open image, with continuous inverse $G_f^{-1}$. The inverse function theorem is applied \emph{only}
between the known Euclidean spaces $\Thef$ and $\im(B)$, never to the critical image. Now $R_f$ is
continuous on $\Critf$ and $R_f(\Critf)=\im(G_f\big|_{\Thef})\subseteq\operatorname{dom}(G_f^{-1})$, so
\[
   \Meas_f^{-1}=G_f^{-1}\circ R_f
\]
is a continuous inverse to $\Meas_f\big|_{\Thef}$, which is a continuous bijection onto $\Critf$ by the
injectivity and surjectivity steps. Hence $\Meas_f\colon\Thef\to\Critf$ is a homeomorphism, and the
inverse is the displayed explicit composition.

Figure~\ref{fig:clh-lean-slice-map} shows $G_f$ on one plane of the gauge slice at the worked example.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_slice_map.pdf}
\caption{The plane $\theta+\pi(s\,e_3+t\,e_2)$ of the gauge slice and its image under $G_f$, drawn in the components $(G_3,G_2)$, which is the gradient of the restriction of $\Psi_f$ to the plane, for $\ba=(3,5,1,2,4)$ and $\theta/\pi=(0,0.1,0.7,0.3,0.8)$. (a)~A grid near $\theta$ and the points $\theta$, $\theta'=\theta+0.02\pi\,e_3$ with their images; the image grid does not fold. (b)~Lines across the whole admissible part of the plane; their images run off where a gap $\delta_e$ reaches $0$ or $\pi$. Numerical values, in floating point.}
\label{fig:clh-lean-slice-map}
\end{figure}

\emph{Variational inverse.} Write $T$ for the vector space parallel to the gauge slice,
and fix $X\in\Critf$ and $y=R_f(X)$. The preimage $\theta_*\in\Thef$ just obtained
satisfies $G_f(\theta_*)=y$, so it is a stationary point of
$F_y(\theta)=\Psi_f(\theta)-\langle y,\theta\rangle$ on the slice. Strict convexity
makes it the unique global minimizer. Conversely, at a minimizer the first variation
gives $G_f(\theta)-y\in T^\perp$. This vector also belongs to $\im B$, and
$T^\perp\cap\im B=\{0\}$: a vector normal to the slice is supported on the one
fixed label of each component, whereas a vector in $\im B$ has sum zero on each
component. Thus $G_f(\theta)=y$, proving~\eqref{eq:variational-inverse}.
Existence here uses $y=R_f(X)$ with $X\in\Critf$; no existence claim for arbitrary
$y\in\im B$, or convergence guarantee for a numerical minimization algorithm, is needed.
By~\eqref{eq:lobachevsky}, the same minimizer uniquely maximizes
$\sum_e\Lambda(\delta_e(\theta))+\langle y,\theta\rangle$, the total cycle volume
plus the linear term.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_inverse.pdf}
\caption{Level sets of $F_y=\Psi_f-\langle y,\cdot\rangle$ on the plane $\theta_*+\pi(s\,e_3+t\,e_2)$, for $\ba=(3,5,1,2,4)$, $\theta_*/\pi=(0,0.1,0.7,0.3,0.8)$ and $y=G_f(\theta_*)$; here $L(u)=\int_{\pi/2}^{u}\log\sin t\,dt$. Marked: the minimizer $\theta_*$, a competitor $\theta'=\theta_*+0.02\pi\,e_3$ with $F_y(\theta')>F_y(\theta_*)$, and twelve damped Newton steps in the gauge slice from $\theta^{(0)}/\pi=(0,0.2,0.4,0.6,0.8)$, projected to the plane, as an illustration with no convergence claim. Numerical values, in floating point.}
\label{fig:clh-lean-inverse}
\end{figure}

Figure~\ref{fig:clh-lean-inverse} shows the level sets of $F_y$ on one plane of the slice at the worked example.
\end{proof}

\begin{corollary}[inverting $G_f$ is minimizing]\label{cor:gradient-preimage}
For every $y\in G_f(\Thef)$ there is exactly one $\theta\in\Thef$ with $G_f(\theta)=y$, and it is the unique
minimizer of $F_y=\Psi_f-\langle y,\cdot\rangle$ on $\Thef$.
\end{corollary}

\begin{proof}
Write $y=G_f(\theta_0)$ with $\theta_0\in\Thef$. As in the paragraph \emph{Variational inverse} above, $\theta_0$
is a stationary point of $F_y$ on the gauge slice, so by strict convexity it is the unique minimizer of $F_y$ on
$\Thef$. Any $\theta\in\Thef$ with $G_f(\theta)=y$ equals $\theta_0$, because $G_f$ is injective on the gauge
slice, and any minimizer equals $\theta_0$ by uniqueness.
\end{proof}

The corollary restates the proof of Theorem~\ref{thm:main} from the side of $G_f$: computing the inverse of the
gradient at a point of its image is the same as minimizing $F_y$.

\begin{corollary}[the necklace coordinates determine the critical point]\label{cor:necklace-embedding}
For every loopless $f$ the map
\[
   N_f\colon\Critf\to\mathbb P^{n-1}_{>0},\qquad X\mapsto\bigl[\Delta_{I_1}(X):\cdots:\Delta_{I_n}(X)\bigr],
\]
is a topological embedding, with inverse $N\mapsto\Meas_f\bigl(G_f^{-1}(-P_fD\log N)\bigr)$ on its image,
where $\log$ is taken coordinatewise on any positive representative.
\end{corollary}

\begin{proof}
The necklace minors are continuous and positive on $\Critf\subseteq\Pi_f^{>0}$, so $N_f$ is continuous,
and $-P_fD\log N_f(X)=R_f(X)$ by \eqref{eq:untwisted}, independently of the representative. If
$N_f(X)=N_f(X')$, then $R_f(X)=R_f(X')$, and $X=X'$ because $\Meas_f^{-1}=G_f^{-1}\circ R_f$ by
Theorem~\ref{thm:main}. On the image of $N_f$ the displayed inverse is the composition of continuous maps
$-P_fD\log$, $G_f^{-1}$ (continuous on the open image of the slice, as in the proof of
Theorem~\ref{thm:main}) and $\Meas_f$.
\end{proof}

\begin{corollary}[Real-analytic critical coordinates]\label{cor:analytic-critical}
For every loopless bounded affine permutation $f$, including those with coloops,
the critical cell $\Critf$ is a real-analytic embedded submanifold of
$\Pi_f^\circ(\mathbb R)$, and hence of $\Gr(k,n)(\mathbb R)$, of dimension
$d_f=n-c_f$. The measurement map
\[
  \Meas_f:\Thef\longrightarrow\Critf
\]
is a real-analytic diffeomorphism, with inverse $G_f^{-1}\circ R_f$.
Its differential is injective on the tangent space
$T=\{h:h_{p_1}=\cdots=h_{p_{c_f}}=0\}$ at every point of $\Thef$.
The ordinary necklace map $N_f$ of Corollary~\ref{cor:necklace-embedding}
is also a real-analytic embedding into $\mathbb P^{n-1}_{>0}$.
All these assertions include admissible collisions of noncrossing labels.
\end{corollary}

The proof of Corollary~\ref{cor:analytic-critical} is in Appendix~\ref{app:analytic-proofs}.

\begin{remark}[Independent measurement controls]\label{rem:top-cell-control}
Two finite numerical cross-checks of $R_f\circ\Meas_f=B\ell$ --- one against Galashin's independent
top-cell reconstruction \cite[\S9]{Galashin}, and one on every non-top loopless cell with $2\le n\le7$
--- are recorded in Appendix~\ref{app:lean-interface} (\emph{Finite checks}).
\end{remark}

\section{Quantitative convexity away from the angular walls}
\label{sec:sharp-convexity}

Theorem~\ref{thm:main} inverts the measurement map by minimizing a strictly convex function. In the
explicit logarithmic necklace-gradient coordinates, Corollary~\ref{cor:sharp-laplacian-sandwich} bounds the
gradient inverse modulo component shifts on convex regions where every crossing angle is at least
$\eta>0$. Theorem~\ref{thm:sharp-cot} supplies the sharp constant for a single cycle; the graph bound uses
one chosen winding-one partition. Lemma~\ref{lem:sharp-localization} and the proof of
Theorem~\ref{thm:sharp-cot} are in Appendix~\ref{app:analytic-proofs}.

The kernel theorem admits a sharp quantitative strengthening.  For $m\geq3$
and $0<\eta\leq\pi/m$, define
\begin{equation}\label{eq:sharp-kappa}
 \kappa_m^\star(\eta)
 :=\frac{\cot\eta-(m-1)\cot((m-1)\eta)}{m}.
\end{equation}
This number is positive.  Indeed, if $(m-1)\eta\geq\pi/2$, the second
cotangent is nonpositive; otherwise strict superadditivity of tangent gives
$(m-1)\tan\eta<\tan((m-1)\eta)$.

\begin{theorem}[Sharp cotangent cycle inequality]
\label{thm:sharp-cot}
Let $m\geq3$, $0<\eta\leq\pi/m$, and
$\alpha_1,\ldots,\alpha_m\geq\eta$ with $\sum_i\alpha_i=\pi$.  If
$\sum_i d_i=0$, then
\begin{equation}\label{eq:sharp-cycle-bound}
 \sum_i\cot(\alpha_i)d_i^2
 \geq\kappa_m^\star(\eta)\sum_i d_i^2.
\end{equation}
The constant is best possible: the angle--velocity pair
\begin{equation}\label{eq:sharp-extremizer}
 \begin{aligned}
  (\alpha_1,\ldots,\alpha_m)
  &=(\eta,\ldots,\eta,\pi-(m-1)\eta),\\
  (d_1,\ldots,d_m)&=(1,\ldots,1,-(m-1))
 \end{aligned}
\end{equation}
attains equality, as do simultaneous permutations and nonzero scalar
multiples of the displayed velocity.
\end{theorem}

Figure~\ref{fig:clh-lean-sharp} shows the extremal pair~\eqref{eq:sharp-extremizer} for two choices of $(\eta,m)$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_sharp.pdf}
\caption{The extremal pair~\eqref{eq:sharp-extremizer} of Theorem~\ref{thm:sharp-cot} for $(\eta/\pi,m)=(0.05,4)$ (left) and $(0.02,7)$ (right). Above, the angles $\alpha_i$ stacked to $\pi$; below, the terms $\cot(\alpha_i)\,d_i^{2}$ and their sum $Q$, which equals $\kappa_m^\star(\eta)\sum_i d_i^2$ (the line on the last bar). Numerical values, in floating point.}
\label{fig:clh-lean-sharp}
\end{figure}

Fix a winding-one partition $\mathcal Z_f$ and set
\[
 \kappa_{f,\mathcal Z}^\star(\eta)
 :=\min_{Z\in\mathcal Z_f}\kappa_{|Z|}^\star(\eta),
 \qquad L_f^{\rm graph}:=BB^{\mathsf T}.
\]

\begin{corollary}[Sharp cyclewise Laplacian sandwich]
\label{cor:sharp-laplacian-sandwich}
Suppose $E_f\neq\varnothing$. If $\delta_e(\theta)\geq\eta$ for every crossing edge and
$\eta\leq\pi/|Z|$ for every $Z\in\mathcal Z_f$, then
\begin{equation}\label{eq:sharp-laplacian-sandwich}
 \kappa_{f,\mathcal Z}^\star(\eta)L_f^{\rm graph}
 \preceq H_f(\theta)
 \preceq\cot(\eta)L_f^{\rm graph}.
\end{equation}
If $\lambda_f^+$ is the smallest positive eigenvalue of
$L_f^{\rm graph}$, then on any convex set of admissible angles on which
every crossing angle is at least $\eta$ the
inverse of the component-shift quotient of $G_f$ satisfies
\begin{equation}\label{eq:sharp-inverse-lipschitz}
 \|[\theta]-[\theta']\|_{\rm quot}
 \leq
 \frac{\|G_f(\theta)-G_f(\theta')\|_2}
 {\kappa_{f,\mathcal Z}^\star(\eta)\lambda_f^+}.
\end{equation}
Here the target norm is the Euclidean norm in the explicit logarithmic
necklace-gradient coordinates, and $\|[x]\|_{\rm quot}$ is the Euclidean
distance from $x$ to the space of component shifts.
\end{corollary}

\begin{proof}
On each winding-one cycle the lifted angles sum to $\pi$ and the edge
differences sum to zero.  Sum Theorem~\ref{thm:sharp-cot} over the
edge-disjoint partition.  The upper bound follows from
\[
 \cot(\eta)L_f^{\rm graph}-H_f
 =B\operatorname{diag}(\cot\eta-\cot\delta_e)B^{\mathsf T}\succeq0.
\]
For the inverse estimate, choose the minimum-norm representative of
$[\theta']-[\theta]$, integrate the Hessian lower bound along the joining
segment, and apply Cauchy--Schwarz.  This gives strong monotonicity with
constant $\kappa_{f,\mathcal Z}^\star(\eta)\lambda_f^+$ and hence
\eqref{eq:sharp-inverse-lipschitz}.
\end{proof}

\begin{remark}[Meaning of sharpness]
\label{rem:sharp-cycle-scope}
Theorem~\ref{thm:sharp-cot} is sharp for a single cycle of fixed length.
The corollary takes the minimum over the cycles in one chosen winding-one
partition.  It does not claim that this minimum is the optimal coercivity
constant of the full Hessian when cycles share vertices or when a different
winding-one partition is chosen.  The metric statement remains confined to
the explicit logarithmic necklace-gradient coordinates; it is not a
raw-Pl\"ucker or intrinsic-Grassmannian bi-Lipschitz theorem.
\end{remark}

The constant of Corollary~\ref{cor:sharp-laplacian-sandwich} depends on the chosen partition only through
its shortest cycle, because the sharp constant improves with the length of the cycle.

\begin{proposition}[The sharp constant grows with the cycle]\label{prop:kappa-monotone}
Let $m\geq3$ and $0<\eta\leq\pi/(m+1)$. Then $\kappa_{m+1}^\star(\eta)>\kappa_m^\star(\eta)$. Consequently
$\kappa_m^\star(\eta)\geq\kappa_3^\star(\eta)=\tfrac13\tan\eta$ whenever $m\geq3$ and $0<\eta\leq\pi/m$.
\end{proposition}

\begin{proof}
Put $h(x)=x\cot x$, an even real-analytic function on $(-\pi,\pi)$ with $h(0)=1$. For $0<|x|<\pi$,
$h''(x)=2\csc^2 x\,(x\cot x-1)<0$, since $x\cot x<1$ there, and $h''(0)=-2/3$; so $h$ is strictly concave on
$(-\pi,\pi)$. By~\eqref{eq:sharp-kappa}, $\kappa_m^\star(\eta)=F((m-1)\eta)$ with
\[
 F(x)=\frac{h(\eta)-h(x)}{x+\eta},\qquad 0<x<\pi .
\]
The numerator of $F'(x)$ is $h(x)+h'(x)(-\eta-x)-h(\eta)$: the tangent line of $h$ at $x$, evaluated at
$-\eta\neq x$, minus $h(-\eta)=h(\eta)$. It is positive by strict concavity, so $F$ is strictly increasing,
and $\kappa_{m+1}^\star(\eta)=F(m\eta)>F((m-1)\eta)=\kappa_m^\star(\eta)$ because $m\eta<\pi$. For the
consequence, apply this from $3$ up to $m$; every step has $\eta\leq\pi/m$. Finally
$\kappa_3^\star(\eta)=\tfrac13(\cot\eta-2\cot2\eta)=\tfrac13\tan\eta$ by the double-angle formula.
\end{proof}

\begin{corollary}[A sandwich independent of the partition]\label{cor:universal-sandwich}
Suppose $E_f\neq\varnothing$ and $\delta_e(\theta)\geq\eta>0$ for every crossing edge. Then $\eta\leq\pi/3$ and
\begin{equation}\label{eq:universal-sandwich}
 \tfrac13\tan(\eta)\,L_f^{\rm graph}\preceq H_f(\theta)\preceq\cot(\eta)\,L_f^{\rm graph}.
\end{equation}
So on the orthogonal complement of the component-constant vectors, the common kernel of $H_f(\theta)$ and
$L_f^{\rm graph}$, every generalized eigenvalue of the pencil $(H_f(\theta),L_f^{\rm graph})$ lies in
$[\tfrac13\tan\eta,\cot\eta]$; the Laplacian-preconditioned Hessian has condition number at most
$3\cot^2\eta$ there, whatever $n$, $k$ and the crossing graph. In~\eqref{eq:sharp-inverse-lipschitz},
$\kappa_{f,\mathcal Z}^\star(\eta)$ may be replaced by $\tfrac13\tan\eta$. Both constants, and hence the bound on the
condition number, are attained: for the directed triangle of Figure~\ref{fig:clh-matrix-small}, at $\theta=(0,\eta,2\eta)$
with $\eta<\pi/3$.
\end{corollary}

\begin{proof}
Let $Z$ be a cycle of a winding-one partition. Its crossing angles are at least $\eta$ and sum to $\pi$, so
$|Z|\,\eta\leq\pi$, and $|Z|\geq3$, because a cycle of two edges would need both $p\to q$ and $q\to p$, which
the antisymmetry of the crossing relation excludes. So the hypotheses of
Corollary~\ref{cor:sharp-laplacian-sandwich} hold for every partition, and
Proposition~\ref{prop:kappa-monotone} gives $\kappa_{f,\mathcal Z}^\star(\eta)\geq\tfrac13\tan\eta$; this
gives~\eqref{eq:universal-sandwich} and the replacement in~\eqref{eq:sharp-inverse-lipschitz}. The kernels
agree by Proposition~\ref{prop:psd}, and the eigenvalue statement is~\eqref{eq:universal-sandwich} restricted
to their complement. For the triangle, $\theta=(0,\eta,2\eta)$ has crossing angles $(\eta,\eta,\pi-2\eta)$
(Appendix~\ref{app:volume}), and every $d$ with $\sum_i d_i=0$ is $B^{\mathsf T}x$ for some $x$, so the
extremal pair~\eqref{eq:sharp-extremizer} with $m=3$ gives equality in the lower bound. For the upper bound take
$x=(0,1,0)$: then $d=B^{\mathsf T}x=(1,-1,0)$ and $\sum_e\cot(\delta_e)d_e^2=2\cot\eta=\cot(\eta)\sum_e d_e^2$. Both ends of
the interval $[\tfrac13\tan\eta,\cot\eta]$ are therefore generalized eigenvalues, and the condition number equals
$3\cot^2\eta$.
\end{proof}

The factor $1/\eta$ that the inverse bound loses at the walls cannot be removed, already for the triangle.

\begin{proposition}[The order of the inverse bound]\label{prop:inverse-order}
For the directed triangle of Figure~\ref{fig:clh-matrix-small} and $0<\varepsilon\leq\pi/6$, put
$\theta=(0,\varepsilon,\pi/3+\varepsilon)$ and $\theta'=(0,\varepsilon,2\pi/3+\varepsilon)$. Every crossing
angle on the segment joining them is at least $\varepsilon$, and
\[
 \lVert[\theta]-[\theta']\rVert_{\rm quot}=\frac\pi3\sqrt{\frac23},
 \qquad
 \lVert G_f(\theta)-G_f(\theta')\rVert_2
 =\sqrt2\,\log\frac{\sin(\pi/3+\varepsilon)}{\sin(\pi/3-\varepsilon)}
 =2\sqrt{\tfrac23}\,\varepsilon+O(\varepsilon^3).
\]
So the inverse of the quotient gradient is not uniformly continuous on the gradient image of the chamber. On the
gradient image of the region where every crossing angle is at least $\varepsilon$, its Lipschitz constant is at least $\pi/(6\varepsilon)+O(\varepsilon)$, against
the upper bound $\cot\varepsilon$ that Corollary~\ref{cor:universal-sandwich} gives with $\lambda_f^+=3$.
\end{proposition}

\begin{proof}
On the segment, $\theta_t=(0,\varepsilon,t+\varepsilon)$ with $\pi/3\leq t\leq2\pi/3$ has crossing angles
$(\varepsilon,t,\pi-t-\varepsilon)$, each at least $\varepsilon$ since $\pi-t-\varepsilon\geq\pi/3-\varepsilon\geq\varepsilon$.
At the two ends, $\ell=\log\sin\delta$ differs only on the edge $3\to1$, where $\sin(2\pi/3-\varepsilon)=\sin(\pi/3+\varepsilon)$
replaces $\sin(\pi/3-\varepsilon)$; the column of $B$ for one edge has entries $\pm1$ at its two ends, which gives
the gradient distance, and its expansion follows from $\frac{d}{ds}\log\sin s=\cot s$. The crossing graph is
connected, so the component shifts are the constant vectors, and $\theta'-\theta=(0,0,\pi/3)$ is at distance
$\lVert(-\pi/9,-\pi/9,2\pi/9)\rVert_2=\tfrac\pi3\sqrt{2/3}$ from them. The region where every crossing angle is at least $\varepsilon$ is convex, since each $\delta_e$ is affine
in $\theta$ by~\eqref{eq:delta-increment}, and it lies in $\Theadm$, since the three angles sum to $\pi$ and so each
is at most $\pi-2\varepsilon$; so Corollary~\ref{cor:universal-sandwich} applies on it. The triangle's graph
Laplacian has $\lambda_f^+=3$, and $\tfrac13\tan(\varepsilon)\cdot3=\tan\varepsilon$.
\end{proof}

\begin{remark}[The inverse bound is attained]\label{rem:inverse-exact}
For the directed triangle and $0<\eta<\pi/3$, the inverse of the quotient gradient, on the gradient image of the region
where every crossing angle is at least $\eta$, has Lipschitz constant exactly $\cot\eta$: the bound that
Corollary~\ref{cor:universal-sandwich} gives with $\lambda_f^+=3$. Indeed $\theta(t)=(0,t,2t)$ has crossing angles
$(t,t,\pi-2t)$, so it lies in that region for $\eta\leq t\leq(\pi-\eta)/2$, and
$G_f(\theta(t))=(\log(2\cos t),0,-\log(2\cos t))$ (Appendix~\ref{app:volume}). For $\eta\leq s<t\leq(\pi-\eta)/2$,
$\theta(t)-\theta(s)$ is at quotient distance $\sqrt2\,(t-s)$, its component orthogonal to the constants being
$(t-s)(-1,0,1)$, while the gradients are at distance $\sqrt2\,\log(\cos s/\cos t)$. With $s=\eta$ the ratio tends to
$\cot\eta$ as $t\downarrow\eta$. Proposition~\ref{prop:inverse-order} says more about the gradient image of the whole
chamber: there the inverse is not uniformly continuous.
\end{remark}

\section{The all-rank critical Gr--OG shift}\label{sec:shift}

\begin{corollary}[All-rank critical Gr--OG shift]\label{cor:shift}
Let $f\in\mathcal B(k,n)$ be loopless, and let $f^\downarrow$ be Galashin's shift,
$f^\downarrow(p)=f(p-1)$. It is looplessness of $f$ that puts $f^\downarrow$ in $\mathcal B(k-1,n)$:
$f^\downarrow(p)\ge p$ says exactly that $f(p-1)\ne p-1$, and the rank drops by one because
$\sum_p\bigl(f(p-1)-p\bigr)=\sum_q\bigl(f(q)-q\bigr)-n$.
There is a constructive homeomorphism
\[
 \Phi_f:\Crit_f^{>0}\xrightarrow{\ \sim\ }
 \widehat{\Crit}_{f^\downarrow}^{>0},\qquad
 \Phi_f(X)=\widehat{\Meas}_{f^\downarrow}
       \bigl(G_f^{-1}(R_f(X))\bigr).
\]
If $\tau$ is any matching on $[2N]$, then
$(f_\tau^{\mathrm{elec}})^\downarrow=f_\tau^{\mathrm{Ising}}$, and for every
$\tau$-admissible tuple $\theta$,
\[
 \Phi_{f_\tau^{\mathrm{elec}}}
 \bigl(\phi^{\mathrm{elec}}(\Lambda_{\mathrm{elec}}^{(\tau,\theta)})\bigr)
 =\phi^{\mathrm{Ising}}(M_{\mathrm{Ising}}^{(\tau,\theta)}).
\]
Equivalently, $\Phi_{f_\tau^{\mathrm{elec}}}$ restricts to a homeomorphism
between the images of the $\tau$-admissible tuples in the electrical and
Ising critical loci, uniformly in $N$ and $\tau$; here the dual measurement
in the definition of $\Phi$ is the regular projective map, including at
common zeros of graph coordinates \cite[Remark~5.3]{Galashin}.
Here $\widehat{\Crit}_{f^\downarrow}^{>0}$ and $\widehat{\Meas}_{f^\downarrow}$ are Galashin's dual
critical cell and dual measurement map \cite[\S8]{Galashin}, and $f_\tau^{\mathrm{elec}}$,
$f_\tau^{\mathrm{Ising}}$ his electrical and Ising permutations \cite[\S7]{Galashin}; \S\ref{sec:shift}
recalls them.
\end{corollary}

For $f=(3,5,6,7,9)$, Figure~\ref{fig:clh-lean-shift} shows $f$ beside its shift $f^\downarrow(p)=f(p-1)$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_shift.pdf}
\caption{The shift of the bounded affine permutation $f=(3,5,6,7,9)$, $\ba=(3,5,1,2,4)$, $n=5$. Top: $p\mapsto f(p)$. Bottom: $p\mapsto f^\downarrow(p)=f(p-1)$, where $f(0)=f(5)-5=4$. The displacement sums are $15=5\cdot3$ and $10=5\cdot2$, so the rank drops from $3$ to $2$. Evaluated by the formal definitions of Appendix~\ref{app:lean-interface}.}
\label{fig:clh-lean-shift}
\end{figure}

\begin{proof}[Proof of Corollary~\ref{cor:shift}]
Galashin observes that the reduced strand diagram of a loopless $f$ is the dual reduced strand diagram of
$f^\downarrow$; hence the $f$-admissible and dual $f^\downarrow$-admissible angle chambers are identified
by $\theta\mapsto\theta$ \cite[\S8.4]{Galashin}. Proposition~8.9 of \cite{Galashin} says that, if
Conjecture~4.3 holds for $f$, the dashed arrow in its Figure~24(b) is the composition of the three
homeomorphisms
\[
 \Crit_f^{>0}\xrightarrow{\ \Meas_f^{-1}\ }\Theta_f^{>0}
 \xrightarrow{\ \mathrm{id}\ }\widehat\Theta_{f^\downarrow}^{>0}
 \xrightarrow{\ \widehat\Meas_{f^\downarrow}\ }
 \widehat\Crit_{f^\downarrow}^{>0}.
\]
Theorem~\ref{thm:main} supplies the hypothesis for every loopless $f$ and gives
$\Meas_f^{-1}=G_f^{-1}\circ R_f$, proving the first assertion and its displayed constructive formula.
For $k=1$ the statement is degenerate but true: $f^\downarrow\in\mathcal B(0,n)$ and
$\Gr(0,n)$ is a point, so both sides are points and $\Phi_f$ is the unique map between them.

Now let $\tau$ be a matching on $[2N]$, and put
$f=f_\tau^{\mathrm{elec}}$ and $g=f_\tau^{\mathrm{Ising}}$.
The residue of $f^\downarrow(p)=f(p-1)$ is $\tau(p)$
\cite[\S7]{Galashin}. Moreover,
\[
 p\le f^\downarrow(p)=f(p-1)\le p+2N-1,
\]
so the shift is coloopless; it is also loopless because $\tau(p)\ne p$.
Uniqueness of the loopless bounded lift gives $f^\downarrow=g$.

We use the regular dual measurement of \cite[Remark~5.3]{Galashin}:
raw graph coordinates from (3.6) may have a common vanishing factor.
This map is invariant under translations on dual crossing components.
Indeed, put $h=\hat g$ and, for a dual $g$-admissible tuple $\varphi$,
set $\widetilde\psi=\widetilde\varphi\circ h^{-1}$, using affine
angle extensions. Proposition~3.4 of \cite{Galashin} gives
\[
 \widehat{\Meas}_g(\varphi)
 =\operatorname{alt}^{\perp}\bigl(\Meas_h(\psi)\bigr).
\]
The relabeling in that proposition sends a dual $g$-crossing component
$C$ to the ordinary $h$-crossing component $\bar h(C)$.
Translating $\varphi$ on $C$ therefore translates $\psi$ on $\bar h(C)$,
which preserves $\Meas_h$ by \cite[Proposition~4.2]{Galashin}.
The identity holds for the regular maps also where a raw graph vector
vanishes.

Let $\theta$ be $\tau$-admissible and let $\theta^0$ be its normalization
in the chosen gauge slice $\Theta_f^{>0}$. Proposition~7.2 of
\cite{Galashin} makes $\theta$ both $f$- and $g$-admissible, and
\S8.4 identifies the ordinary $f$-crossing components with the dual
$g$-crossing components. Thus ordinary gauge invariance and the dual
invariance just established give
\[
 \Phi_f\bigl(\Meas_f(\theta)\bigr)
 =\widehat{\Meas}_g(\theta^0)
 =\widehat{\Meas}_g(\theta)
 =\Meas_g(\theta).
\]
For the last equality, a boundary edge at $b_p$ of a black-boundary
representative of $g$ has strand label $\{p,\tau(p)\}$.
Its dual weight is $\sin(\pi/2)=1$ by $\tau$-isotropy, so (3.6)
and (1.2) agree on every edge. Theorem~7.3 of \cite{Galashin}
identifies the two ordinary measurements with the displayed embedded
response and correlation matrices. Consequently the restriction is
to the image of the $\tau$-admissible tuples in $\Crit_f^{>0}$;
the gauge representative $\theta^0$ need not itself be isotropic.
\end{proof}

\begin{remark}\label{rem:shift-scope}
Corollary~\ref{cor:shift} is a statement about \emph{critical} loci only. It is not an answer to
Question~9.2 of \cite{GalashinPylyavskyy}, which asks for a homeomorphism between the full electrical and
Ising spaces: for the top matching with $N\ge3$ the open electrical network cell has dimension
$\binom N2$, while the connected critical family has dimension $N-1$, and Proposition~8.9 of
\cite{Galashin} supplies nothing in the missing noncritical directions.
\end{remark}

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems.
The proofs, text, software, atlases, and other artifacts of this program were primarily
generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating
adversarially: results produced by one system were frozen, independently rederived,
and hostilely audited by the other before internal acceptance, with machine-checked
Lean~4/Mathlib components where noted. The author designed and directed the research
program --- the choice of problems, the harness and adversarial-audit architecture, and
the cross-domain references that shaped it. \par Each paper has a \emph{reading edition}, which
sets every formal statement beside what checks it (a frozen Lean statement or a pinned exact
certificate) and every step without one beside its source. The author checks the paper's main
statements, and the definitions they use, against the edition, and the paper's page says where
that check stands. External review is pending, and
reviews received will be noted with the paper's public reading
edition.
\par The decision to circulate
this document, and the judgment that the process behind it makes the results worth a
referee's time, are the author's; the mathematics itself awaits external verification,
which is exactly what this document requests. Accordingly, the headline results are
offered as \emph{proof candidates pending external review}, and no claim in this document
should be treated as established until that review has occurred. This external-review
preprint is prepared for public circulation; it is not yet an arXiv version.

\appendix
\section{Formal statements and their geometric interface}\label{app:lean-interface}

The combinatorial and analytic steps of the argument are machine-checked; its geometric inputs are not, so the formal
main theorem is conditional. The formal source described below gives proofs of 133 frozen statements.
They include the row-difference identity (Proposition~\ref{prop:rowdiff}), the winding-one
partition (Proposition~\ref{prop:wp}, by the window induction of \S\ref{sec:wp-combinatorial-bridge}), the cotangent
cycle inequality (Lemma~\ref{lem:cot}), the hinge identity (Lemma~\ref{lem:hinge}), the positivity and kernel of the
Hessian (Proposition~\ref{prop:psd}), the gradient, strict convexity and variational inverse of the potential
(Corollary~\ref{cor:gradient-preimage}), the sharp modulus (Theorem~\ref{thm:sharp-cot} and
Corollary~\ref{cor:sharp-laplacian-sandwich}), the partition-free sandwich and its sharpness on the triangle
(Proposition~\ref{prop:kappa-monotone}, Corollary~\ref{cor:universal-sandwich}, Proposition~\ref{prop:inverse-order}
and Remark~\ref{rem:inverse-exact}), the combinatorial half of Corollary~\ref{cor:shift}, the lemmas of
the window induction as stated (Lemmas~\ref{lem:winding-simple} and
\ref{lem:wp-active-set}--\ref{lem:wp-winding-arithmetic}) and the combinatorial and slice parts of the component
reduction (Lemma~\ref{lem:reduction}). Lean also
transcribes the definitions of \cite{Galashin} and proves that the encoding used here agrees with them. Lean
constructs neither the critical measurement map nor the Muller--Speyer twist, so it formalizes Theorem~\ref{thm:main}
in a \emph{conditional} form: four hypotheses stand for \cite[Props.~5.1, 4.2 and~5.12 and Lem.~5.13]{Galashin}
and the twist of \cite{MullerSpeyer}. Corollary~\ref{cor:necklace-embedding} is formalized in the same conditional
form, with hypotheses on the ordinary necklace minors that do not mention the twist, and so is the measurement half
of Lemma~\ref{lem:reduction}, from \cite[Prop.~4.10]{Galashin}. Whether those hypotheses and the transcribed
definitions say what the sources say is for the reader to check; this appendix states both in
mathematical notation. Not formalized are Corollary~\ref{cor:analytic-critical}, the homeomorphism of Corollary~\ref{cor:shift} and
the strand-diagram proof of \S\ref{sec:wp-strand}; their written proofs are the only ones.

The formal source for this paper is written in Lean~\texttt{4.36.0} with Mathlib and, for the companion
modules, the PaperLib library; the exact revisions are recorded in its dependency lockfile,
\texttt{lake-manifest.json}. The coloop-inclusive
source supplement (\SourceSupplementRef, version of 15 December 2026; its archive
\texttt{conj43\_source\_supplement\_2026-12-15.tar.gz} has SHA-256 \SourceSupplementSHA) includes a source manifest, that lockfile, the exact
declarations and their proof modules. Every theorem named in this appendix, except the auxiliary lemmas
marked as such, is also stated, without its proof, in one of twenty frozen
statement files kept apart from the proofs: eighteen for the \texttt{Conj43.} statements, and two for the
\texttt{TP.} statements on loops and on decorated permutations. Those on loops come from a companion
formal library for totally positive combinatorics, and those on decorated permutations from a second
companion library, for the dimer route; both are included in the supplement. The proofs are checked
against those frozen statements by
the Comparator tool for Lean, which compares each proved statement with its frozen copy, replays the
proofs in the Lean kernel and in independent checkers bundled with the Comparator, and admits only the axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The displays below render the formal statements in mathematical notation. Lean does
not construct the measurement map: the conditional theorem at the end of this appendix takes the
properties of the measurement map that the proof of Theorem~\ref{thm:main} uses as hypotheses, and the
paragraph after it says what each hypothesis stands for.

\subsection*{The formal status of each result}
Table~\ref{tab:formal-map} lists the numbered results, with the frozen statements
that formalize them; the paragraphs below state those statements in mathematical notation. \emph{Formalized}
means that the frozen statements prove the result as stated, or the parts specified in the status column; \emph{conditional}, that they prove it from
hypotheses that stand for published results: $(\mathrm H_1)$--$(\mathrm H_4)$ of the conditional theorem below, or
the variants stated below with Lemma~\ref{lem:reduction} and Corollary~\ref{cor:necklace-embedding};
\emph{not formalized}, that the written proof is the only one. Lemma~\ref{lem:winding-simple} and
Lemmas~\ref{lem:wp-active-set}--\ref{lem:wp-winding-arithmetic} are frozen as stated, beside the formal proof of
Proposition~\ref{prop:wp}, which terminates on a different measure (\emph{Two differences between the text and the
formal source}, below).
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.2\linewidth}>{\raggedright\arraybackslash}p{0.2\linewidth}>{\raggedright\arraybackslash}p{0.54\linewidth}@{}}
\caption{The formal status of each numbered result.}\label{tab:formal-map}\\
\hline Result & Status & Lean statements \\ \hline
\endfirsthead
\hline Result & Status & Lean statements \\ \hline
\endhead
Theorem~\ref{thm:main} & conditional & \texttt{Conj43.\allowbreak gal512\_\allowbreak measurement\_\allowbreak homeomorphism}, \texttt{Conj43.\allowbreak potential\_\allowbreak variational\_\allowbreak inverse}, \texttt{Conj43.\allowbreak variational\_\allowbreak image\_\allowbreak minimizer} \\
Corollary~\ref{cor:shift} & combinatorial half & \texttt{Conj43.\allowbreak shift\_\allowbreak bounds}, \texttt{Conj43.\allowbreak shift\_\allowbreak periodic}, \texttt{Conj43.\allowbreak shift\_\allowbreak bijective}, \texttt{Conj43.\allowbreak shift\_\allowbreak rank}, \texttt{Conj43.\allowbreak shift\_\allowbreak self\_\allowbreak le\_\allowbreak iff}, \texttt{Conj43.\allowbreak elec\_\allowbreak shift\_\allowbreak eq\_\allowbreak ising} \\
Lemma~\ref{lem:hinge} & formalized & \texttt{Conj43.\allowbreak hinge\_\allowbreak identity} \\
Remark~\ref{rem:loops} & combinatorial facts & \texttt{TP.\allowbreak deleteLoop\_\allowbreak bdd}, \texttt{TP.\allowbreak affRank\_\allowbreak deleteLoop}, \texttt{TP.\allowbreak affLength\_\allowbreak deleteLoop} \\
Lemma~\ref{lem:reduction}: in (1) the permutation and crossings, in (3) the crossing condition and the slice, (4), and the slice half of (2) & formalized & \texttt{Conj43.\allowbreak restrictEntry\_\allowbreak bijective}, \texttt{Conj43.\allowbreak restrictBAP\_\allowbreak inv}, \texttt{Conj43.\allowbreak restrict\_\allowbreak crossEdge}, \texttt{Conj43.\allowbreak restrict\_\allowbreak connected}, \texttt{Conj43.\allowbreak component\_\allowbreak card\_\allowbreak eq\_\allowbreak one\_\allowbreak iff}, \texttt{Conj43.\allowbreak restrict\_\allowbreak fixedPointFree}, \texttt{Conj43.\allowbreak admissible\_\allowbreak iff\_\allowbreak components}, \texttt{Conj43.\allowbreak slice\_\allowbreak homeomorph\_\allowbreak components}, \texttt{Conj43.\allowbreak singleton\_\allowbreak slice} \\
Lemma~\ref{lem:reduction}, the measurement half of (2) & conditional on \cite[Prop.~4.10]{Galashin} & \texttt{Conj43.\allowbreak reduction\_\allowbreak homeomorphism\_\allowbreak iff} \\
Lemma~\ref{lem:halfopen} & on Galashin's boundary & \texttt{Conj43.\allowbreak halfopen\_\allowbreak a}, \texttt{Conj43.\allowbreak halfopen\_\allowbreak b}, \texttt{Conj43.\allowbreak halfopen\_\allowbreak L1}, \texttt{Conj43.\allowbreak halfopen\_\allowbreak L2}, \texttt{Conj43.\allowbreak halfopen\_\allowbreak L3} \\
Proposition~\ref{prop:rowdiff} & formalized & \texttt{Conj43.\allowbreak rowdiff\_\allowbreak full\_\allowbreak pairs}, \texttt{Conj43.\allowbreak rowdiff}, \texttt{Conj43.\allowbreak pairExponent\_\allowbreak nonCross}, \texttt{Conj43.\allowbreak full\_\allowbreak pair\_\allowbreak columns\_\allowbreak zero} \\
Proposition~\ref{prop:grad} & conditional on $(\mathrm H_3)$, $(\mathrm H_4)$ & \texttt{Conj43.\allowbreak potential\_\allowbreak gradient}, \texttt{Conj43.\allowbreak gradient\_\allowbreak hessian}, \texttt{Conj43.\allowbreak necklace\_\allowbreak log\_\allowbreak gradient}, \texttt{Conj43.\allowbreak gal512\_\allowbreak gradient} \\
Lemma~\ref{lem:winding-simple} & formalized & \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak walk\_\allowbreak advance\_\allowbreak multiple}, \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak walk\_\allowbreak simple\_\allowbreak of\_\allowbreak advance} \\
Proposition~\ref{prop:wp} & formalized & \texttt{Conj43.\allowbreak winding\_\allowbreak one\_\allowbreak partition}, \texttt{Conj43.\allowbreak partition\_\allowbreak card}, \texttt{Conj43.\allowbreak partition\_\allowbreak advance}, \texttt{TP.\allowbreak dec\_\allowbreak winding\_\allowbreak one\_\allowbreak partition} \\
Proposition~\ref{prop:wp-direct-balance} & formalized & \texttt{Conj43.\allowbreak incidence\_\allowbreak degree\_\allowbreak balance} \\
Lemma~\ref{lem:wp-active-set} & formalized & \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak active\_\allowbreak set\_\allowbreak restriction} \\
Lemma~\ref{lem:wp-adjacent-active-ascent} & formalized & \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak adjacent\_\allowbreak active\_\allowbreak ascent}, \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak adjacent\_\allowbreak ascent\_\allowbreak bounds} \\
Lemma~\ref{lem:wp-measure-decrease} & formalized & \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak swap\_\allowbreak measure\_\allowbreak drop} \\
Lemma~\ref{lem:wp-local-transition} & formalized & \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak local\_\allowbreak transition\_\allowbreak identity}, \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak local\_\allowbreak transition} \\
Lemma~\ref{lem:wp-winding-arithmetic} & formalized & \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak winding\_\allowbreak arithmetic} \\
Lemma~\ref{lem:cot} & formalized & \texttt{Conj43.\allowbreak cot\_\allowbreak cycle\_\allowbreak inequality} \\
Proposition~\ref{prop:psd} & formalized & \texttt{Conj43.\allowbreak hessian\_\allowbreak matrix\_\allowbreak form}, \texttt{Conj43.\allowbreak hessian\_\allowbreak psd}, \texttt{Conj43.\allowbreak hessian\_\allowbreak kernel\_\allowbreak components}, \texttt{Conj43.\allowbreak hessian\_\allowbreak matrix\_\allowbreak kernel} \\
Lemma~\ref{lem:sharp-localization} & formalized & \texttt{Conj43.\allowbreak kappaStar\_\allowbreak pos}, \texttt{Conj43.\allowbreak kappaStar\_\allowbreak lt\_\allowbreak tan} \\
Theorem~\ref{thm:sharp-cot} & formalized & \texttt{Conj43.\allowbreak sharp\_\allowbreak cot\_\allowbreak cycle}, \texttt{Conj43.\allowbreak sharp\_\allowbreak cot\_\allowbreak extremizer} \\
Corollary~\ref{cor:sharp-laplacian-sandwich} & formalized & \texttt{Conj43.\allowbreak sharp\_\allowbreak laplacian\_\allowbreak sandwich}, \texttt{Conj43.\allowbreak sharp\_\allowbreak strong\_\allowbreak monotone}, \texttt{Conj43.\allowbreak sharp\_\allowbreak inverse\_\allowbreak lipschitz} \\
Proposition~\ref{prop:kappa-monotone} & formalized & \texttt{Conj43.\allowbreak kappaStar\_\allowbreak lt\_\allowbreak succ}, \texttt{Conj43.\allowbreak kappaStar\_\allowbreak three}, \texttt{Conj43.\allowbreak tan\_\allowbreak div\_\allowbreak three\_\allowbreak le\_\allowbreak kappaStar} \\
Corollary~\ref{cor:universal-sandwich} & formalized (sandwich, attainment and inverse bound) & \texttt{Conj43.\allowbreak universal\_\allowbreak laplacian\_\allowbreak sandwich}, \texttt{Conj43.\allowbreak universal\_\allowbreak inverse\_\allowbreak lipschitz}, \texttt{Conj43.\allowbreak triangle\_\allowbreak lam}, \texttt{Conj43.\allowbreak triangle\_\allowbreak sandwich\_\allowbreak attained} \\
Proposition~\ref{prop:inverse-order} & formalized (exact pair and failure of uniform continuity) & \texttt{Conj43.\allowbreak triangle\_\allowbreak inverse\_\allowbreak order\_\allowbreak pair}, \texttt{Conj43.\allowbreak triangle\_\allowbreak not\_\allowbreak uniformly\_\allowbreak continuous} \\
Remark~\ref{rem:inverse-exact} & formalized & \texttt{Conj43.\allowbreak triangle\_\allowbreak inverse\_\allowbreak lipschitz\_\allowbreak exact} \\
Corollary~\ref{cor:gradient-preimage} & formalized & \texttt{Conj43.\allowbreak variational\_\allowbreak gradient\_\allowbreak preimage} \\
Corollary~\ref{cor:necklace-embedding} & conditional, without the twist & \texttt{Conj43.\allowbreak necklace\_\allowbreak conditional\_\allowbreak embedding}, \texttt{Conj43.\allowbreak untwisted\_\allowbreak measurement\_\allowbreak homeomorphism}, \texttt{Conj43.\allowbreak untwisted\_\allowbreak recovery\_\allowbreak ratio} \\
Corollary~\ref{cor:analytic-critical} & not formalized & --- \\
\hline
\end{longtable}

\paragraph{Domain and crossing convention.}
\texttt{Conj43.\allowbreak LooplessBAP n} contains a permutation $\sigma$ of
$\{0,\ldots,n-1\}$. For $n>0$, its bounded lift is
$f(i)=i+1+((\sigma(\bar i)-i-1)\bmod n)$, with the periodic extension understood.
Thus a fixed point of $\sigma$ represents a coloop $f(i)=i+n$; it never
represents a loop. Add one to the Lean labels to obtain the paper's labels.
Writing $s_p=\sigma^{-1}(p)$, the resolved circle has modulus $5n$, entry
position $5s_p+4$ and exit position $5p+1$. The predicate
\texttt{Conj43.\allowbreak CrossEdge F p q} requires strict clockwise order
\[
 (5s_p+4,\;5s_q+4,\;5p+1,\;5q+1)\pmod{5n}.
\]
Here clockwise means that the four positive cyclic increments sum to $5n$.
This is the endpoint order $s_p^+,s_q^+,p^-,q^-$ used in \S\ref{sec:setup},
including the exit-before-entry convention at a shared label
(Lemma~\ref{lem:halfopen}(b)). The two Mis classes are read from the same positions, clockwise and
counterclockwise.
The crossing list enumerates this predicate on all ordered pairs, without
duplicates. The first necklace term is $\{x:x\le\sigma^{-1}(x)\}$; subsequent
terms remove the current label and insert its image. In particular a coloop
belongs to every necklace term. Lean row $r$ is the paper's row $I_{r+1}$.

\paragraph{The interface with Galashin's definitions.}
Lean also transcribes the definitions of \cite{Galashin}; the transcriptions read his affine permutation in his labels $1,\ldots,n$ and name labels, as Lean does, from $0$: loopless bounded
affine permutations, the affine necklace formula $I_r=\{f(a)\bmod n: a<r\le f(a)\}$, the refined
boundary with its exit and entry points $x^-,x^+$ \cite[Def.~1.5]{Galashin}, affine $f$-crossings and
alignments, the classes $\mathrm{Mis}^{\uparrow\downarrow}$ and $\mathrm{Mis}^{\downarrow\uparrow}$
\cite[\S5.4]{Galashin}, and the exponent of \eqref{eq:gal512}. The affine $f$-crossing is transcribed
with $t=f^{-1}(q)$; the definition before \cite[eq.~(3.2)]{Galashin} prints $t:=f^{-1}(p)$, repeating the
first argument. Against these transcriptions:
\begin{itemize}
\item the bounded lift, with labels shifted by one, is a loopless bounded affine permutation of rank
between $1$ and $n$ whose residues are $\sigma$ shifted by one (\texttt{Conj43.\allowbreak galashin\_\allowbreak isLooplessBAP}, \texttt{Conj43.\allowbreak galashin\_\allowbreak rank\_\allowbreak range}, \texttt{Conj43.\allowbreak galashin\_\allowbreak residues}); the
encoding is injective and onto the loopless bounded affine permutations of every rank
(\texttt{Conj43.\allowbreak galashin\_\allowbreak injective}, \texttt{Conj43.\allowbreak galashin\_\allowbreak surjective}), never has a loop
(\texttt{Conj43.\allowbreak galashin\_\allowbreak no\_\allowbreak loops}), and makes a fixed point of $\sigma$ exactly a coloop
(\texttt{Conj43.\allowbreak galashin\_\allowbreak coloop});
\item Lean's necklace row $r$ is his $I_{r+1}$, each label one lower (\texttt{Conj43.\allowbreak galashin\_\allowbreak necklace});
\item {\sloppy the positions $5s_p+4$ and $5p+1$ order any four refined points as his boundary does
(\texttt{Conj43.\allowbreak encode\_\allowbreak clockwise4}), parts (a) and (c) of Lemma~\ref{lem:halfopen} hold on his refined boundary, as does the fact part (b) rests on, that no refined point lies strictly between $j^-$ and $j^+$
(\texttt{Conj43.\allowbreak halfopen\_\allowbreak a}, \texttt{Conj43.\allowbreak halfopen\_\allowbreak b}, \texttt{Conj43.\allowbreak halfopen\_\allowbreak L1}, \texttt{Conj43.\allowbreak halfopen\_\allowbreak L2}, \texttt{Conj43.\allowbreak halfopen\_\allowbreak L3}), and so does
\eqref{eq:arc} (\texttt{Conj43.\allowbreak necklace\_\allowbreak iff\_\allowbreak refinedArc});\par}
\item \texttt{Conj43.\allowbreak CrossEdge F p q} holds exactly when representatives of $p+1$ and $q+1$ form
his affine $f$-crossing (\texttt{Conj43.\allowbreak crossEdge\_\allowbreak iff\_\allowbreak affine}); two distinct labels are aligned in his sense
exactly when they are in no crossing and in neither Mis class (\texttt{Conj43.\allowbreak alignment\_\allowbreak iff\_\allowbreak affine}); the two
Mis predicates are his classes (\texttt{Conj43.\allowbreak misUD\_\allowbreak iff\_\allowbreak galashin}, \texttt{Conj43.\allowbreak misDU\_\allowbreak iff\_\allowbreak galashin}); two
strands cross in some direction exactly when their chords interleave on the circle
(\texttt{Conj43.\allowbreak crossEdge\_\allowbreak iff\_\allowbreak interleave}); and no label crosses itself, while two distinct
labels have four distinct refined endpoints (\texttt{Conj43.\allowbreak crossEdge\_\allowbreak irrefl},
\texttt{Conj43.\allowbreak chord\_\allowbreak endpoints\_\allowbreak distinct});
\item \texttt{Conj43.\allowbreak pairExponent} is the exponent of the pair in \eqref{eq:gal512} on the face label that his
necklace formula gives (\texttt{Conj43.\allowbreak pairExponent\_\allowbreak eq\_\allowbreak galashin}).
\end{itemize}

\paragraph{Cotangent inequality.}
\texttt{Conj43.\allowbreak cot\_\allowbreak cycle\_\allowbreak inequality} states, for $m\ge3$ and
$\alpha,d:\{0,\ldots,m-1\}\to\R$,
\[
 \left(\forall i,\ \alpha_i>0\right),\quad
 \sum_i\alpha_i=\pi,\quad\sum_i d_i=0
 \quad\Longrightarrow\quad
 \begin{cases}
  \sum_i\cot(\alpha_i)d_i^2\ge0,\\
  \sum_i\cot(\alpha_i)d_i^2=0\ \Longleftrightarrow\ \forall i,\ d_i=0.
 \end{cases}
\]

\paragraph{Row difference.}
\texttt{Conj43.\allowbreak rowdiff} states, for $n>0$ and $F:\texttt{LooplessBAP n}$,
\[
 \texttt{Pmat}\,F\;\texttt{Dmat}\,n\;\texttt{Mmat}\,F=\texttt{Bmat}\,F,
\]
an identity of integer matrices whose columns are the directed crossing edges, with
$B_{x,(p,q)}=\mathbf1_{x=q}-\mathbf1_{x=p}$, $(Dz)_r=z_{r+1}-z_r$ and $(Pz)_x=z_{s_x}$. The full form is
stated separately, with columns indexed, as in \S\ref{sec:mn}, by the unordered pairs $p<q$. There
$(M_N)_{r,\{p,q\}}$ is the exponent of the pair on necklace row $r$ read from \eqref{eq:gal512}
(\texttt{Conj43.\allowbreak pairExponent}: $+1$ for a $\mathrm{Mis}^{\uparrow\downarrow}$ pair on a row containing
both labels, $+1$ for a $\mathrm{Mis}^{\downarrow\uparrow}$ pair on a row containing neither, $-1$ for a
crossing $p\to q$ on a row containing $p$ but not $q$, and $0$ otherwise), and the column of $B$ is
$e_q-e_p$ if $p\to q$, $e_p-e_q$ if $q\to p$, and $0$ if the pair carries no crossing. For such a pair,
\texttt{Conj43.\allowbreak pairExponent\_\allowbreak nonCross} states that its exponent is $0$ on every necklace row and
\texttt{Conj43.\allowbreak full\_\allowbreak pair\_\allowbreak columns\_\allowbreak zero} that its column vanishes in $M_N$, in $P_fDM_N$ and in $B$;
\texttt{Conj43.\allowbreak rowdiff\_\allowbreak full\_\allowbreak pairs} states
\[
 P_f\,D\,M_N=B
\]
over all unordered pairs, which is Proposition~\ref{prop:rowdiff} as stated. The coloop facts of its
proof (a coloop is the tail of no crossing edge, lies in every necklace row, and has zero rows in $B$ and in $P_fDM_N$)
are \texttt{Conj43.\allowbreak not\_\allowbreak crossEdge\_\allowbreak of\_\allowbreak coloop\_\allowbreak fst}, \texttt{Conj43.\allowbreak coloop\_\allowbreak mem\_\allowbreak necklace},
\texttt{Conj43.\allowbreak Bmat\_\allowbreak coloop\_\allowbreak row} and \texttt{Conj43.\allowbreak PDM\_\allowbreak coloop\_\allowbreak row}. In the encoding of the previous
paragraph, part (c) of Lemma~\ref{lem:halfopen} for labels that are not coloops is proved as the
auxiliary Lean lemmas \texttt{Conj43.\allowbreak arc\_\allowbreak L1}, \texttt{Conj43.\allowbreak arc\_\allowbreak L2} and \texttt{Conj43.\allowbreak arc\_\allowbreak L3}, and
equation~\eqref{eq:arc} by induction along the necklace recursion. The proof of
\texttt{Conj43.\allowbreak rowdiff} uses \texttt{Conj43.\allowbreak arc\_\allowbreak L3} and
equation~\eqref{eq:arc} for the crossing columns and \texttt{Conj43.\allowbreak inArcN\_\allowbreak indicator\_\allowbreak diff}, the boundary of a
half-open arc, for their row differences; the vanishing of the Mis columns uses
\texttt{Conj43.\allowbreak arc\_\allowbreak L1} and \texttt{Conj43.\allowbreak arc\_\allowbreak L2}. None of these auxiliary lemmas is among
the frozen statements.

\paragraph{Existence of a winding-one partition.}
\texttt{Conj43.\allowbreak winding\_\allowbreak one\_\allowbreak partition} states, for $F:\texttt{LooplessBAP n}$,
that there is a list of vertex lists $\mathcal C$ such that
\[
 \begin{gathered}
  \forall c\in\mathcal C,\quad |c|\ge3,\quad c\text{ has no repeated vertex},
       \quad\operatorname{winding}(c)=n,\\
  \mathop{\mathrm{concat}}_{c\in\mathcal C}\operatorname{cycleEdges}(c)
       \text{ is a permutation of }\operatorname{crossEdges}(F).
 \end{gathered}
\]
Here $\operatorname{cycleEdges}(c)$ pairs consecutive entries, including the
last with the first, and winding is the sum of $(q-p)\bmod n$ over those edges.
The permutation assertion gives both edge exhaustion and disjointness.
The auxiliary theorem \texttt{Conj43.\allowbreak crossEdges\_\allowbreak subset\_\allowbreak cover} supplies the
cover inclusion used in its proof. \texttt{Conj43.\allowbreak partition\_\allowbreak card} states that every such list $\mathcal C$ has as
many entries as there are wrapped crossing edges $(p,q)$, those with $q<p$, which is the second form of
\eqref{eq:wp-cycle-count}; it rests on \texttt{Conj43.\allowbreak winding\_\allowbreak eq\_\allowbreak wrapped}: a vertex list with no repeated
vertex winds $n$ times its number of wrapped edges. For the first form,
\texttt{Conj43.\allowbreak partition\_\allowbreak advance} states that $n|\mathcal C|$ is the total advance
$\sum_{(p,q)\in E_f}\operatorname{adv}(p,q)$ of the crossing edges, and
\texttt{Conj43.\allowbreak crossEdges\_\allowbreak advance} that this total is $n$ times the number of wrapped edges. For a decorated permutation, loops allowed,
\texttt{TP.\allowbreak decCrossEdge\_\allowbreak iff} and \texttt{TP.\allowbreak decCrossEdges\_\allowbreak eq} state that its crossing relation and its
crossing edges are those of the loopless lift of its
underlying permutation, and \texttt{TP.\allowbreak dec\_\allowbreak winding\_\allowbreak one\_\allowbreak partition} gives it the same
partition.

\paragraph{Notation for the analytic statements.}
Write $E_f$ for the directed crossing edges, $\delta_{pq}(\theta)=\theta_q-\theta_p+\pi\,\mathbf1[q<p]$
for $(p,q)\in E_f$ (equation~\eqref{eq:delta-def}), $\Theadm=\{\theta\in\R^n:0<\delta_e(\theta)<\pi
\text{ for all }e\in E_f\}$, $B$ the real incidence matrix with a column for each $e\in E_f$,
$\ell_e=\log\sin\delta_e$, $G=B\ell$,
\[
 Q_\theta(h)=\sum_{(p,q)\in E_f}\cot\delta_{pq}(\theta)\,(h_q-h_p)^2,\qquad
 \Psi(\theta)=\sum_{e\in E_f}\int_{\pi/2}^{\delta_e(\theta)}\log\sin t\,dt ;
\]
this $\Psi$ satisfies \eqref{eq:potential} and differs from any other antiderivative choice, such as
the normalization $L(0)=0$ of Appendix~\ref{app:volume}, by a constant. Two labels lie in the same component when a path of crossing edges, taken in either
direction, joins them. For $a\in\R^n$ the formal gauge slice is
\[
 S_a=\{\theta\in\Theadm:\ \theta_p=a_p\ \text{whenever $p$ is the least label of its component}\}.
\]
With $a=0$ this is Galashin's slice $\Thef$ \cite[eq.~(4.3)]{Galashin} for the representatives
$p_C=\min C$; another choice of representatives gives a slice carried onto this one by component
shifts, which change neither $\Meas_f$ nor $G_f$.

\paragraph{Cycle sums, the assembled Hessian and the hinge.}
For a vertex list $c$ of length at least $3$ with $\operatorname{winding}(c)=n$,
\texttt{Conj43.\allowbreak cycle\_\allowbreak wrap\_\allowbreak sum} states that exactly one edge of $c$ is wrapped, and, if $c$ has no
repeated vertex, \texttt{Conj43.\allowbreak delta\_\allowbreak cycle\_\allowbreak sum} states $\sum_{e\in c}\delta_e(\theta)=\pi$ for every
$\theta\in\R^n$, which is \eqref{eq:cycle-sum}. \texttt{Conj43.\allowbreak hessian\_\allowbreak matrix\_\allowbreak form} states
$h^{\mathsf T}B\operatorname{diag}(\cot\delta_e)B^{\mathsf T}h=Q_\theta(h)$, and for
$\theta\in\Theadm$, \texttt{Conj43.\allowbreak hessian\_\allowbreak psd}, \texttt{Conj43.\allowbreak hessian\_\allowbreak kernel\_\allowbreak components} and
\texttt{Conj43.\allowbreak hessian\_\allowbreak matrix\_\allowbreak kernel} state
\[
 Q_\theta(h)\ge0,\qquad
 Q_\theta(h)=0\iff B\operatorname{diag}(\cot\delta_e)B^{\mathsf T}h=0
 \iff h\text{ is constant on every component},
\]
which is Proposition~\ref{prop:psd}. For $\theta\in\Theadm$, $(p,q)\in E_f$ and $t_j=e^{i\theta_j}$,
\texttt{Conj43.\allowbreak hinge\_\allowbreak identity} states $\lvert[\![t_q,t_p]\!]_+\rvert=2\sin\delta_{pq}(\theta)$, with the
bracket of \eqref{eq:bracket-plus}, which is Lemma~\ref{lem:hinge}.

\paragraph{The potential, its gradient, and convexity on the slice.}
\texttt{Conj43.\allowbreak logSinPrimitive\_\allowbreak derivative} states
$\frac{d}{du}\int_{\pi/2}^{u}\log\sin t\,dt=\log\sin u$ for $0<u<\pi$, and
\texttt{Conj43.\allowbreak admissible\_\allowbreak isOpen} that $\Theadm$ is open in $\R^n$. At every $\theta\in\Theadm$,
\texttt{Conj43.\allowbreak potential\_\allowbreak gradient} states that $\Psi$ is differentiable with gradient $G(\theta)$, and
\texttt{Conj43.\allowbreak gradient\_\allowbreak hessian} that $G$ is differentiable with derivative
$B\operatorname{diag}(\cot\delta_e(\theta))B^{\mathsf T}$, both also as strict derivatives; this is the
calculus of Proposition~\ref{prop:grad}. \texttt{Conj43.\allowbreak incidence\_\allowbreak degree\_\allowbreak balance} states $B\mathbf1=0$,
\texttt{Conj43.\allowbreak gradient\_\allowbreak edge\_\allowbreak constant} states $B(\ell+c\mathbf1)=B\ell$, and
\texttt{Conj43.\allowbreak gradient\_\allowbreak component\_\allowbreak shifts} states $G(\theta+s)=G(\theta)$ for every $s$ constant on
components. For $\theta\in\Theadm$ and $h\ne0$ vanishing at the least label of every component,
\texttt{Conj43.\allowbreak hessian\_\allowbreak gauge\_\allowbreak positive} states $Q_\theta(h)>0$. For every $a\in\R^n$: $\Psi$ is strictly
convex on $S_a$ (\texttt{Conj43.\allowbreak potential\_\allowbreak slice\_\allowbreak strictConvex}); $\langle G(y)-G(x),y-x\rangle>0$ for
distinct $x,y\in S_a$ (\texttt{Conj43.\allowbreak gradient\_\allowbreak slice\_\allowbreak strictMonotone}), so $G$ is injective on $S_a$
(\texttt{Conj43.\allowbreak gradient\_\allowbreak slice\_\allowbreak injective}); $G|_{S_a}$ is a topological embedding into $\R^n$
(\texttt{Conj43.\allowbreak gradient\_\allowbreak slice\_\allowbreak embedding}) and an open embedding into $\im B$ with its subspace
topology (\texttt{Conj43.\allowbreak gradient\_\allowbreak incidence\_\allowbreak openEmbedding}); each $x\in S_a$ is the unique minimizer on
$S_a$ of $z\mapsto\Psi(z)-\langle G(x),z\rangle$ (\texttt{Conj43.\allowbreak potential\_\allowbreak variational\_\allowbreak inverse}); and
for every $y\in G(S_a)$ the function $z\mapsto\Psi(z)-\langle y,z\rangle$ has exactly one minimizer on
$S_a$ (\texttt{Conj43.\allowbreak variational\_\allowbreak image\_\allowbreak minimizer}); and that minimizer is the
gradient preimage: $y$ has exactly one preimage in $S_a$, and it is the minimizer
(\texttt{Conj43.\allowbreak variational\_\allowbreak gradient\_\allowbreak preimage}, a corollary of the two;
with $a=0$ it is Corollary~\ref{cor:gradient-preimage}). These are the convexity, injectivity,
homeomorphism and variational steps of the proof of Theorem~\ref{thm:main}. An earlier composition
theorem, \texttt{Conj43.\allowbreak measurement\_\allowbreak conditional\_\allowbreak homeomorphism}, assumes the assembled identity
$R\circ\mathrm{Meas}=G$; the theorem below derives that identity instead.

\paragraph{Necklace logarithms.}
Put $\lambda_{pq}(\theta)=\log\lvert[\![t_q,t_p]\!]_+\rvert$ for $p<q$, $t_j=e^{i\theta_j}$ (Lean's
logarithm is $0$ at $0$; every pair whose bracket can vanish on $\Theadm$ has coefficient $0$ below).
For every $\theta\in\R^n$, \texttt{Conj43.\allowbreak necklace\_\allowbreak log\_\allowbreak crossing} states that $M_N\lambda(\theta)$, summed
over all unordered pairs, equals the same sum over the crossing edges alone, so the Mis columns vanish on
necklace rows; \texttt{Conj43.\allowbreak necklace\_\allowbreak recovery\_\allowbreak constant} states $P_fD(z+c\mathbf1)=P_fDz$. For
$\theta\in\Theadm$, \texttt{Conj43.\allowbreak necklace\_\allowbreak log\_\allowbreak hinge} states $\lambda_e(\theta)=\ell_e(\theta)+\log2$
on crossing edges, and \texttt{Conj43.\allowbreak necklace\_\allowbreak log\_\allowbreak gradient} states $P_fD\,M_N\lambda(\theta)=G(\theta)$.
This is the computation in the proof of Proposition~\ref{prop:grad}, from the logarithm of
\eqref{eq:gal512} to $G_f$.

\paragraph{The conditional theorem.}
\texttt{Conj43.\allowbreak gal512\_\allowbreak measurement\_\allowbreak homeomorphism} states the following. Let $n\ge1$ and $a\in\R^n$, let
$X$ be a topological space and $\mathrm{Crit}\subseteq X$, and let $\mathrm{Meas}\colon S_a\to\mathrm{Crit}$
and $N\colon\mathrm{Crit}\to\R^n$ be maps such that
\begin{align*}
 &(\mathrm H_1)\ \ \mathrm{Meas}\text{ is continuous};\qquad
  (\mathrm H_2)\ \ \mathrm{Meas}\text{ is surjective};\qquad
  (\mathrm H_3)\ \ N\text{ is continuous};\\
 &(\mathrm H_4)\ \ \text{for every }\theta\in S_a\text{ there is }c(\theta)\in\R\text{ such that, for every
 row }r,\\
 &\qquad\qquad N(\mathrm{Meas}\,\theta)_r=\sum_{1\le p<q\le n}(M_N)_{r,\{p,q\}}\,\lambda_{pq}(\theta)+c(\theta).
\end{align*}
Put $R=P_fD\circ N$. Then $G|_{S_a}$ is a homeomorphism onto $G(S_a)$, $\mathrm{Meas}$ is a homeomorphism
$S_a\to\mathrm{Crit}$, $R$ maps $\mathrm{Crit}$ into $G(S_a)$, and
\[
 \mathrm{Meas}^{-1}=\bigl(G|_{S_a}\bigr)^{-1}\circ R .
\]
On the way, \texttt{Conj43.\allowbreak gal512\_\allowbreak gradient} derives $R\circ\mathrm{Meas}=G$ on $S_a$ from
$(\mathrm H_4)$ alone, and \texttt{Conj43.\allowbreak gal512\_\allowbreak recovery\_\allowbreak incidence} derives $R(\mathrm{Crit})\subseteq
\im B$ from $(\mathrm H_2)$ and $(\mathrm H_4)$. \texttt{Conj43.\allowbreak gauge\_\allowbreak slice\_\allowbreak nonempty} states
$S_a\ne\varnothing$ for every $a$, and \texttt{Conj43.\allowbreak gal512\_\allowbreak hypotheses\_\allowbreak nonvacuous} exhibits, for every
$f$ and $a$, a nonempty $\mathrm{Crit}$ with maps satisfying $(\mathrm H_1)$--$(\mathrm H_4)$ (the image
of the logarithmic necklace map, with $N$ the inclusion). So the hypotheses are consistent; that
Galashin's objects satisfy them is what they stand for, not something Lean shows.

\paragraph{What the hypotheses stand for.}
Take $X=\Gr(k,n)$, $\mathrm{Crit}=\Critf$, $a=0$, so that $S_0=\Thef$, $\mathrm{Meas}=\Meas_f|_{\Thef}$,
and $N(X)=\bigl(\log\lvert\Delta_{I_r}(\widetilde\tau(X))\rvert-\log\lvert\Delta_{I_1}(\widetilde\tau(X))
\rvert\bigr)_r$; dividing by the first necklace coordinate is one continuous choice of the projective
scale, which $D$ removes, so $R=P_fD\circ N$ is the map $R_f$ of Proposition~\ref{prop:grad}.
\begin{itemize}
\item $(\mathrm H_1)$, continuity of the measurement map on the slice:
\cite[Prop.~5.1]{Galashin} makes $\Meas_f$ a regular map on the complex slice $\Theta_f^\circ$ of
\eqref{eq:theta-circ}, and by \cite[Lem.~5.13]{Galashin} its value at $t=e^{i\theta}$, $\theta\in\Thef$,
is $\Meas_f(\theta)$.
\item $(\mathrm H_2)$, surjectivity onto the critical cell: equation~\eqref{eq:gauge-surjectivity},
from \cite[Prop.~4.2 and the paragraph following it]{Galashin} and the sentence after
\cite[eq.~(4.3)]{Galashin}.
\item $(\mathrm H_3)$, continuity of the logarithmic twisted-necklace coordinates on $\Critf$: the left
twist is a regular automorphism of $\Pi_f^\circ$ (\cite{MullerSpeyer}; \cite[\S5.4]{Galashin});
$\Critf\subseteq\Pi_f^{>0}\subseteq\Pi_f^\circ$, because every interior edge weight is positive at an
admissible tuple \cite[Prop.~4.2, Def.~1.8 and eq.~(2.6)]{Galashin}; and the necklace Pl\"ucker
coordinates do not vanish on $\Pi_f^\circ$ \cite[eq.~(2.4)]{Galashin}.
\item $(\mathrm H_4)$, Proposition~5.12 of \cite{Galashin}: equation~\eqref{eq:gal512} at the necklace
face labels $I=I_r$, at $t=e^{i\theta}$ for $\theta$ in the slice (so $t\in\Theta_f^\circ$), after
taking $\log\lvert\cdot\rvert$, the common scalar becoming $c(\theta)$. It is assumed on the whole
slice, including admissible collisions of noncrossing labels; the proof of
Proposition~\ref{prop:grad} explains why the identity holds there. The exponent table $M_N$ is the
transcription of \eqref{eq:gal512} in the proof of Proposition~\ref{prop:rowdiff}.
\end{itemize}

\paragraph{The sharp modulus and the shift.}
\texttt{Conj43.\allowbreak kappaStar} is $\kappa_m^\star(\eta)$ of \eqref{eq:sharp-kappa}. For $m\ge3$ and
$0<\eta\le\pi/m$, \texttt{Conj43.\allowbreak kappaStar\_\allowbreak pos} states $\kappa_m^\star(\eta)>0$; for
$0<\eta<\pi/m$, \texttt{Conj43.\allowbreak kappaStar\_\allowbreak lt\_\allowbreak tan} states
$\kappa_m^\star(\eta)<\tan((m-2)\eta/2)$, as in Lemma~\ref{lem:sharp-localization}; and
\texttt{Conj43.\allowbreak sharp\_\allowbreak cot\_\allowbreak cycle} states, for $\alpha,d:\{0,\ldots,m-1\}\to\R$,
\[
 \left(\forall i,\ \alpha_i\ge\eta\right),\quad
 \sum_i\alpha_i=\pi,\quad\sum_i d_i=0
 \quad\Longrightarrow\quad
 \sum_i\cot(\alpha_i)d_i^2\ge\kappa_m^\star(\eta)\sum_i d_i^2,
\]
which is Theorem~\ref{thm:sharp-cot}; \texttt{Conj43.\allowbreak sharp\_\allowbreak cot\_\allowbreak extremizer} states that the
pair \eqref{eq:sharp-extremizer} satisfies these hypotheses with equality. For a list $\mathcal C$ as in
the partition paragraph and $\theta$ with $\delta_e(\theta)\ge\eta>0$ on every crossing edge and
$\eta\le\pi/|c|$ for every $c\in\mathcal C$, \texttt{Conj43.\allowbreak sharp\_\allowbreak laplacian\_\allowbreak sandwich} states
\eqref{eq:sharp-laplacian-sandwich} as inequalities of quadratic forms, with $L_f^{\rm graph}=BB^{\mathsf T}$.
Under the same hypotheses on $\mathcal C$ and $\eta$, let $C$ be a convex set on which every crossing angle is at
least $\eta$, and let $\lambda>0$ be the least positive element of the spectrum of $L_f^{\rm graph}$. Write
$\lVert\cdot\rVert_2$ for the Euclidean norm and $\lVert[x]\rVert_{\rm quot}$ for the infimum of $\lVert x-c\rVert_2$
over the component shifts $c$. Then for $\theta,\theta'\in C$,
\texttt{Conj43.\allowbreak sharp\_\allowbreak strong\_\allowbreak monotone} states
$\kappa_{f,\mathcal Z}^\star(\eta)\lambda\lVert[\theta-\theta']\rVert_{\rm quot}^2\le
\langle G_f(\theta)-G_f(\theta'),\theta-\theta'\rangle$, and
\texttt{Conj43.\allowbreak sharp\_\allowbreak inverse\_\allowbreak lipschitz} states
\eqref{eq:sharp-inverse-lipschitz} with $\lambda_f^+=\lambda$.
For the shift, let $f$ be the affine lift of $F:\texttt{LooplessBAP n}$ and $k$ its rank.
\texttt{Conj43.\allowbreak rank\_\allowbreak sum} states $\sum_{i<n}(f(i)-i)=kn$. With $f^\downarrow(p)=f(p-1)$,
\texttt{Conj43.\allowbreak shift\_\allowbreak bounds}, \texttt{Conj43.\allowbreak shift\_\allowbreak periodic},
\texttt{Conj43.\allowbreak shift\_\allowbreak bijective} and \texttt{Conj43.\allowbreak shift\_\allowbreak rank} state that
$p\le f^\downarrow(p)\le p+n$ (for $n>0$), that $f^\downarrow(p+n)=f^\downarrow(p)+n$, that $f^\downarrow$ is a
bijection of $\Z$, and that $\sum_{i<n}(f^\downarrow(i)-i)=(k-1)n$.
\texttt{Conj43.\allowbreak shift\_\allowbreak self\_\allowbreak le\_\allowbreak iff} states that for $g:\Z\to\Z$ with $g\ge\mathrm{id}$,
$g(p-1)\ge p$ for every $p$ exactly when $g$ has no fixed point. For a matching $\tau$ on $2N\ge2$ labels,
\texttt{Conj43.\allowbreak elec\_\allowbreak shift\_\allowbreak eq\_\allowbreak ising} states $(f_\tau^{\mathrm{elec}})^\downarrow=f_\tau^{\mathrm{Ising}}$,
the two permutations having residues $p\mapsto\tau(p+1)$ and $p\mapsto\tau(p)$ as in \S\ref{sec:shift}.

\paragraph{The partition-free sandwich and its sharpness.}
For $m\ge3$ and $0<\eta\le\pi/(m+1)$, \texttt{Conj43.\allowbreak kappaStar\_\allowbreak lt\_\allowbreak succ} states
$\kappa_m^\star(\eta)<\kappa_{m+1}^\star(\eta)$; using the formula in~\eqref{eq:sharp-kappa} also for $\pi/3<\eta<\pi/2$ when $m=3$,
\texttt{Conj43.\allowbreak kappaStar\_\allowbreak three} for $0<\eta<\pi/2$
states $\kappa_3^\star(\eta)=\tfrac13\tan\eta$; and for $m\ge3$ and $0<\eta\le\pi/m$,
\texttt{Conj43.\allowbreak tan\_\allowbreak div\_\allowbreak three\_\allowbreak le\_\allowbreak kappaStar} states
$\kappa_m^\star(\eta)\ge\tfrac13\tan\eta$ (Proposition~\ref{prop:kappa-monotone}). Write $M_\eta$ for the set of
$\theta$ with $\delta_e(\theta)\ge\eta$ on every crossing edge. For $\eta>0$ and $\theta\in M_\eta$, with no partition
named, \texttt{Conj43.\allowbreak universal\_\allowbreak laplacian\_\allowbreak sandwich} states~\eqref{eq:universal-sandwich} as
inequalities of quadratic forms; for a convex set $C\subseteq M_\eta$ and $\lambda$ as in the previous paragraph,
\texttt{Conj43.\allowbreak universal\_\allowbreak inverse\_\allowbreak lipschitz} states
$\lVert[\theta-\theta']\rVert_{\rm quot}\le3\lVert G_f(\theta)-G_f(\theta')\rVert_2/(\lambda\tan\eta)$ for
$\theta,\theta'\in C$ (Corollary~\ref{cor:universal-sandwich}). For the directed triangle, the top cell of
$\Gr(2,3)$ with residue permutation $p\mapsto p-1$ in Lean's labels, \texttt{Conj43.\allowbreak triangle\_\allowbreak lam}
states that the least positive element of the spectrum of $L_f^{\rm graph}$ is $3$; for $0<\eta<\pi/3$,
\texttt{Conj43.\allowbreak triangle\_\allowbreak sandwich\_\allowbreak attained} states that both constants
of~\eqref{eq:universal-sandwich} are attained at one point of $M_\eta$, and
\texttt{Conj43.\allowbreak triangle\_\allowbreak inverse\_\allowbreak lipschitz\_\allowbreak exact} that for every $c<\cot\eta$
some $\theta,\theta'\in M_\eta$ have $c\lVert G_f(\theta)-G_f(\theta')\rVert_2<\lVert[\theta-\theta']\rVert_{\rm quot}$
(Remark~\ref{rem:inverse-exact}). For $0<\varepsilon\le\pi/6$,
\texttt{Conj43.\allowbreak triangle\_\allowbreak inverse\_\allowbreak order\_\allowbreak pair} states that the two points of
Proposition~\ref{prop:inverse-order} lie in $M_\varepsilon$, with the quotient distance and the gradient distance (in
its logarithmic form) stated there; and
\texttt{Conj43.\allowbreak triangle\_\allowbreak not\_\allowbreak uniformly\_\allowbreak continuous} that some $D>0$ has, for
every $\varepsilon>0$, admissible $\theta,\theta'$ with $\lVert G_f(\theta)-G_f(\theta')\rVert_2<\varepsilon$ and
$\lVert[\theta-\theta']\rVert_{\rm quot}\ge D$.

\paragraph{The component reduction.}
For $F:\texttt{LooplessBAP n}$ and a label $p$, \texttt{Conj43.\allowbreak component F p} is the set $C$ of labels
joined to $p$ by a path of crossing edges taken in either direction (\texttt{Conj43.\allowbreak mem\_\allowbreak component\_\allowbreak iff}), and
$\iota_C\colon\{0,\ldots,|C|-1\}\to C$ is its increasing enumeration. Erasing the strands outside $C$ and relabeling
the survivors through $\iota_C$ is the construction of Lemma~\ref{lem:reduction}(1): the entry of the surviving strand
$j$, at position $\sigma^{-1}(\iota_C(j))$, goes to the new vertex of the last surviving exit at or before it, read
cyclically. This entry map is a bijection (\texttt{Conj43.\allowbreak restrictEntry\_\allowbreak bijective}), because the surviving endpoints alternate,
and the inverse of the restricted permutation $\sigma^{(C)}$ is that map (\texttt{Conj43.\allowbreak restrictBAP\_\allowbreak inv}). Two labels of $C$ cross
after the relabeling exactly when they crossed before (\texttt{Conj43.\allowbreak restrict\_\allowbreak crossEdge}), the crossing graph of $\sigma^{(C)}$
is connected (\texttt{Conj43.\allowbreak restrict\_\allowbreak connected}), $|C|=1$ exactly when $p$ crosses nothing (\texttt{Conj43.\allowbreak component\_\allowbreak card\_\allowbreak eq\_\allowbreak one\_\allowbreak iff}), and
$\sigma^{(C)}$ has no fixed point when $|C|\ge2$ (\texttt{Conj43.\allowbreak restrict\_\allowbreak fixedPointFree}): the permutation and crossing data of part (1), the first claim of part (3), and part (4), in the
encoding of the first paragraph. Admissibility splits over the components (\texttt{Conj43.\allowbreak admissible\_\allowbreak iff\_\allowbreak components}), and
$\theta\mapsto(\theta\circ\iota_C)_C$, over the components with their least labels as anchors, is a homeomorphism of
$S_a$ onto the product of the components' slices (\texttt{Conj43.\allowbreak slice\_\allowbreak homeomorph\_\allowbreak components}); the slice of a one-label component
is a point (\texttt{Conj43.\allowbreak singleton\_\allowbreak slice}); its factor of $\mathrm{Crit}$ is then a point, the image of that point. The slice statements are the first half of part (2). For the second half,
\texttt{Conj43.\allowbreak reduction\_\allowbreak homeomorphism\_\allowbreak iff} takes as hypotheses a homeomorphism $\Sigma$ of $\mathrm{Crit}$ onto a product
$\prod_C\mathrm{Crit}_C$ and maps $\mathrm{Meas}_C$ on the components' slices with
$\Sigma(\mathrm{Meas}\,\theta)_C=\mathrm{Meas}_C(\theta\circ\iota_C)$; they stand for \cite[Prop.~4.10]{Galashin} and
the square \eqref{eq:reduction-square}. Given them, $\mathrm{Meas}$ is a homeomorphism exactly when every
$\mathrm{Meas}_C$ is; no continuity of either is assumed. Three controls show what the statements need: a component
need not be carried to itself by $\sigma$ (\texttt{Conj43.\allowbreak component\_\allowbreak not\_\allowbreak sigma\_\allowbreak stable}, Remark~\ref{rem:not-restriction}); for a
set of strands that is not a union of components the entry map can fail to be a bijection
(\texttt{Conj43.\allowbreak entryMapOn\_\allowbreak not\_\allowbreak bijective}); and a one-label component can be a fixed point (\texttt{Conj43.\allowbreak restrict\_\allowbreak coloop\_\allowbreak fixed}).
\texttt{Conj43.\allowbreak fixture\_\allowbreak two\_\allowbreak components} evaluates the two components of Figure~\ref{fig:clh-lean-reduction}(a). The relabeling
starts at the least label of $C$; \cite[\S4.4]{Galashin} leaves this rotation open, and another choice rotates
$f^{(r)}$ cyclically. The ranks of the components need not add up to $k$, and no statement says they do.

\paragraph{The window lemmas.}
In the notation of \S\ref{sec:wp-combinatorial-bridge}, with labels in $\{0,\ldots,n-1\}$: a decorated bounded window
is a tuple $w$ whose residues form a permutation $\sigma_w$ and with $i\le w_i\le i+n$; $E(\sigma)$ is the edge set of
\eqref{eq:wp-directed-crossing}, read on a circle of $2n$ points with $i^-$ at $2i$ and $i^+$ at $2i+1$, which is the
crossing relation of the earlier paragraphs; and $\operatorname{inv}$ and $\mu$ are as in \eqref{eq:wp-measure}. For a
vertex list $c$ with at least two entries whose consecutive entries, the last and the first included, are distinct,
\texttt{Conj43.\allowbreak WindowLemmas.\allowbreak walk\_\allowbreak advance\_\allowbreak multiple} states that its total advance $\operatorname{winding}(c)$ is a positive multiple of $n$,
and \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak walk\_\allowbreak simple\_\allowbreak of\_\allowbreak advance} that $c$ has no repeated entry if the total is $n$: Lemma~\ref{lem:winding-simple}.
\texttt{Conj43.\allowbreak WindowLemmas.\allowbreak active\_\allowbreak set\_\allowbreak restriction} states that $\sigma_w$ maps the active positions bijectively to themselves
(Lemma~\ref{lem:wp-active-set}). \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak adjacent\_\allowbreak active\_\allowbreak ascent} gives an adjacent active ascent $a<b$ when some position
is active, and \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak adjacent\_\allowbreak ascent\_\allowbreak bounds} gives, for every adjacent active ascent, $b\le A$, $B\le a+n$ and a
decorated bounded window with the two values exchanged (Lemma~\ref{lem:wp-adjacent-active-ascent}; $A<B$ is part of
the definition of the ascent). \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak swap\_\allowbreak measure\_\allowbreak drop} states $\operatorname{inv}(g)=\operatorname{inv}(w)+1$ and
$\mu(g)+1=\mu(w)$ (Lemma~\ref{lem:wp-measure-decrease}, written without subtraction).
\texttt{Conj43.\allowbreak WindowLemmas.\allowbreak local\_\allowbreak transition\_\allowbreak identity} and \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak local\_\allowbreak transition} state Lemma~\ref{lem:wp-local-transition}, with $S$ as in
\eqref{eq:wp-S-lift}, the three regimes as mutually exclusive guards, each with its set equation and its
absent-edge clauses. \texttt{Conj43.\allowbreak WindowLemmas.\allowbreak winding\_\allowbreak arithmetic} states, whenever $A>b$, that $b\to\alpha\to\beta\to b$ has total advance
$n$ and that each two-edge replacement has the advance of the edge it replaces (Lemma~\ref{lem:wp-winding-arithmetic},
which states each identity in its own regime; the arithmetic does not use the regime). Two controls: the walk
$0\to1\to0\to1\to0$ in $\{0,1,2\}$ has distinct consecutive labels and total advance $2\cdot3$ and repeats its labels
(\texttt{Conj43.\allowbreak WindowLemmas.\allowbreak control\_\allowbreak two\_\allowbreak laps}); and in the window $(2,3,4,5)$ with $n=4$, exchanging positions $0$ and $2$, which have an
active position between them, gives a window with three more inversions (\texttt{Conj43.\allowbreak WindowLemmas.\allowbreak control\_\allowbreak nonadjacent\_\allowbreak swap}).

\paragraph{The ordinary necklace minors.}
Two statements replace $N$, $(\mathrm H_3)$ and $(\mathrm H_4)$ of the conditional theorem by a map
$\Delta\colon\mathrm{Crit}\to\R^n$ and
\begin{align*}
 &(\mathrm H_3')\ \ \Delta\text{ is continuous and }\Delta(z)_r>0\text{ for all }z,r;\\
 &(\mathrm H_4')\ \ \text{for every }\theta\in S_a\text{ there is }c(\theta)\in\R\text{ such that, for every row }r,\\
 &\qquad\qquad -\log\Delta(\mathrm{Meas}\,\theta)_r=\sum_{1\le p<q\le n}(M_N)_{r,\{p,q\}}\,\lambda_{pq}(\theta)+c(\theta).
\end{align*}
With $(\mathrm H_1)$, $(\mathrm H_2)$, $(\mathrm H_3')$ and $(\mathrm H_4')$, and $R(z)=-P_fD\log\Delta(z)$,
\texttt{Conj43.\allowbreak untwisted\_\allowbreak measurement\_\allowbreak homeomorphism} states that $\mathrm{Meas}$ is a homeomorphism $S_a\to\mathrm{Crit}$ with
$\mathrm{Meas}^{-1}=(G|_{S_a})^{-1}\circ R$, which is Theorem~\ref{thm:main} with $R_f$ read as in
\eqref{eq:untwisted}. \texttt{Conj43.\allowbreak necklace\_\allowbreak conditional\_\allowbreak embedding} states, with $\mathbb P^{n-1}_{>0}$ the positive vectors modulo positive rescaling
with the quotient topology, that $z\mapsto[\Delta(z)]$ is a topological embedding of $\mathrm{Crit}$, and that for
every positive $v$ with $[v]=[\Delta(z)]$ the vector $-P_fD\log v$ lies in $G(S_a)$ and
$\mathrm{Meas}\bigl((G|_{S_a})^{-1}(-P_fD\log v)\bigr)=z$: Corollary~\ref{cor:necklace-embedding}.
\texttt{Conj43.\allowbreak untwisted\_\allowbreak recovery\_\allowbreak ratio} is the ratio form of \eqref{eq:untwisted}, $(-P_fD\log v)_x=\log(v_{s_x}/v_{s_x+1})$ with
$s_x+1$ read cyclically, and \texttt{Conj43.\allowbreak untwisted\_\allowbreak recovery\_\allowbreak rescale} its independence of the representative.
\texttt{Conj43.\allowbreak necklace\_\allowbreak hypotheses\_\allowbreak nonvacuous} exhibits $\mathrm{Crit}$, $\mathrm{Meas}$ and $\Delta$ satisfying all four
hypotheses for every $f$ and $a$, and \texttt{Conj43.\allowbreak necklace\_\allowbreak log\_\allowbreak needed} shows that $(\mathrm H_4')$ cannot be dropped: on the
slice of $\sigma=(2,0,1)$, with $\mathrm{Meas}$ the identity and $\Delta$ constant, the other hypotheses hold and the
necklace map is not injective. They stand for the following, with $X=\Gr(k,n)$, $\mathrm{Crit}=\Critf$, $a=0$,
$\mathrm{Meas}=\Meas_f|_{\Thef}$ and $\Delta(X)_r=\lvert\Delta_{I_{r+1}}(X)/\Delta_{I_1}(X)\rvert$:
$(\mathrm H_3')$ is continuity of Pl\"ucker ratios on $\Pi_f^\circ$, which contains $\Critf$ and on which the
necklace minors do not vanish, as for $(\mathrm H_3)$; and $(\mathrm H_4')$ is \eqref{eq:untwisted}, that is,
\cite[Prop.~5.12]{Galashin} at the twisted minors with $\Delta_I(A)\Delta_I(\widetilde\tau(A))=1$
\cite[proof of Prop.~5.4]{Galashin}. No hypothesis mentions the twist; it enters only through the identity that
$(\mathrm H_4')$ stands for.

\paragraph{What is not formalized.}
Lean does not construct the critical measurement map, Galashin's curve, the boundary-measurement graphs,
the left twist or the Grassmannian; Propositions~4.2, 5.1 and~5.12 and Lemma~5.13 of \cite{Galashin} and
the twist of \cite{MullerSpeyer} enter only through hypotheses: $(\mathrm H_1)$--$(\mathrm H_4)$, their variants
for the ordinary necklace minors, and, for the components, \cite[Prop.~4.10]{Galashin}. Also not formalized
are the strand-diagram proof of Proposition~\ref{prop:wp} (only the window induction of
\S\ref{sec:wp-combinatorial-bridge} is),
the homeomorphism $\Phi_f$ of Corollary~\ref{cor:shift}, and the hyperbolic-volume reading
of Appendix~\ref{app:volume}.
Nor is the real-analytic strengthening of Corollary~\ref{cor:analytic-critical}.
In \S\ref{sec:sharp-convexity}, the bound $\eta\le\pi/3$ for a nonempty crossing graph is not a separate
frozen conclusion of Corollary~\ref{cor:universal-sandwich}. Lean uses this bound in the proof of the
inverse estimate. The generalized eigenvalue and condition-number conclusions are written deductions
from the sandwich. In Proposition~\ref{prop:inverse-order}, the segment stays in $M_\varepsilon$ by convexity
from the two endpoint memberships. The expansion of the gradient distance and the resulting asymptotic
lower bound for the Lipschitz constant are written deductions from the exact distances.
The convexity of the region where every crossing angle is at least $\eta$, which Proposition~\ref{prop:inverse-order}
uses for the segment and the comparison with $\cot\varepsilon$, and Remark~\ref{rem:inverse-exact} for its upper
bound, is a written step.

\paragraph{Artifact scope, and what remains for the reader.}
The historical archive \CertDOI\ uses Lean~\texttt{4.33.0-rc1} and an earlier Mathlib,
but its \texttt{LooplessBAP} additionally requires
$\sigma(i)\ne i$ for every label. Its combinatorial statements therefore have
fixed-point-free scope, and it contains none of the statements added after it: the full-pair row
difference, the analytic statements, the conditional theorem and the interface. Its DOI identifies
that archive, not the newer source.
The source supplement above admits
coloops; it is the snapshot of the formal source that contains every statement named in this
appendix. Its retained cross-validation report compares the definitions with an exact-integer mirror on
$5{,}912$ loopless cells with $2\le n\le7$, including $3{,}737$ with coloops. This is finite interface
corroboration, not a proof of the geometric imports or of the composed theorem. Given the formal statements, what remains for the reader is a reading of definitions and
hypotheses, not of proofs. The encodings --- the positions $5s_p+4$ and $5p+1$, the necklace recursion
and \texttt{Conj43.\allowbreak pairExponent} --- are proved equal to Galashin's definitions as Lean transcribes
them, so what the reader checks is that the transcriptions listed in the interface paragraph say what
\cite{Galashin} defines. The half-open reading (Lemma~\ref{lem:halfopen}), on which the whole gradient
identity rests, is proved three times: in the encoding, inside the formal proofs of
\texttt{Conj43.\allowbreak rowdiff} and \texttt{Conj43.\allowbreak rowdiff\_\allowbreak full\_\allowbreak pairs}; on Galashin's refined boundary, by the
interface statements; and by hand in Appendix~\ref{app:rowdiff-proof}. The hypotheses: that
$(\mathrm H_1)$--$(\mathrm H_4)$, and those stated with the component reduction and the ordinary necklace minors,
say what the cited results say, as listed above. And the statements that
are not formalized, whose proofs are the written ones.

\paragraph{Finite checks.}
These checks are cited in the main text in Remarks~\ref{rem:finite-corroboration}
and~\ref{rem:top-cell-control}. None is a premise.

\emph{The row-difference identity.} An independent pure-integer reimplementation, sharing no code with
the earlier checks or with their half-open-arc routine, reconstructed the necklace rows and all three pair classes directly from the source definitions. It
checked all $458{,}733$ unordered-pair exponent columns ($169{,}490$ directed-crossing columns) on all
$17{,}007$ fixed-point-free cells with $3\le n\le8$ and found zero row-difference mismatches. Two later
reimplementations, sharing no code with that one or with each other, reproduced both counts and verified
$P_fDM_N=B$ on all $3{,}737$ loopless cells with at least one coloop and $n\le7$, again with zero
mismatches. An exhaustive run over those same cells, and one of those two
reimplementations independently, confirm the step's four assertions --- a coloop lies
in every necklace row, is in no crossing, admits no $\mathrm{Mis}^{\uparrow\downarrow}$ partner in either
orientation, and has identically zero $M_N$ columns --- with no exceptions. Separately,
the Lean definitions of the window, rank, crossing edges, necklace, and the matrices
$B,M_N,P_fDM_N$ were bit-identical to an exact rational computation on all twelve fixed-point-free
cells with $n\le4$; those cells include fifteen crossing edges with the coincidence $s_p=q$. These counts are corroboration, not premises.

\emph{Measurement controls.} On top-cell measurements, the historical archive includes a two-route check against Galashin's
independent reconstruction in \cite[\S9]{Galashin}. Starting from the Fourier representative of
$\Meas_{k,n}(\theta)$, it reads $R_f$ from the left twist and inverts $G_f$ from a regular-polygon
initial point. Separately, it extracts the bridge ratios of \cite[eq.~(9.4)]{Galashin} from raw Pl\"ucker
coordinates and the square cross-ratios of \cite[eq.~(9.3)]{Galashin} from left-twist Pl\"ucker coordinates,
then applies \cite[Lem.~9.3]{Galashin} and the remainder of the proof of \cite[Thm.~4.4]{Galashin}. On eighteen deterministic
points with $3\le k\le n-2$ and $n\le8$, every Pl\"ucker-to-ratio identity holds exactly and the two
reconstructed angle tuples agree to at most \(6.0\times10^{-15}\); a one-percent corrupted bridge
ratio is detected. This is a finite numerical cross-check, not a premise or a proof for general $f$.

The source supplement accompanying this revision also contains a check on all $5{,}885$
non-top loopless cells with $2\le n\le7$, at two distinct-parameter configurations per cell.
It evaluates Galashin's curve, solves the left-twist equations, and takes necklace minors,
without constructing the exponent matrix. The resulting $R_f(\Meas_f(\theta))$ agrees with
$B\ell(\theta)$ to at most $2.4\times10^{-13}$ across $11{,}770$ points, including
configurations with coloops, reordered noncrossing labels, and obtuse crossing angles.
Of these points, $10{,}546$ have crossing edges: at each, reversing one wrapped incidence
column is detected, and omitting its affine lift violates admissibility. The other
$1{,}224$ points have no crossing edges and supply no orientation test. The declared
numerical tolerance is $10^{-8}$. This finite convention check does not test collisions
or prove the identity beyond its sampled parameters.

\paragraph{Two differences between the text and the formal source.}
The window lemmas are frozen with the paper's measure $\mu(w)=\binom n2-\operatorname{inv}(w)$
(Lemma~\ref{lem:wp-measure-decrease}). The formal proof of the partition
(\texttt{Conj43.\allowbreak WindowAscent}) instead terminates on the position-weighted lift sum
$\texttt{Window.measure}(w)=\sum_{i=0}^{n-1}i\,w_i$. An $(a,b)$-swap with $a<b$ and $w_a<w_b$ lowers it
by $(b-a)(w_b-w_a)>0$, without counting intermediate inversions; the induction is otherwise the same.
Likewise the formal proof represents a winding-one cycle by its sorted vertex set, with edges
\texttt{consecutiveEdges} (defined in module \texttt{Conj43.\allowbreak Defs} and used in \texttt{Conj43.\allowbreak SeedCover}).
Separately, in the frozen statement file the docstring of
\texttt{Conj43.\allowbreak gal512\_\allowbreak measurement\_\allowbreak homeomorphism} describes its hypothesis
\texttt{hMeas} as ``Galashin Proposition~5.1 and Theorem~6.9''. The
mention of Theorem~6.9 is historical and is not used: $(\mathrm H_1)$ rests on Proposition~5.1 and
Lemma~5.13, as stated above, and the frozen file is left unchanged, as the fixed reference for the
statements. The supplement contains the retained cross-validation report but not the scripts that
produced it, which read an external exact enumeration of cells; it contains its own standalone checks.

\clearpage
\section{A worked example}\label{app:worked-example}

Take the loopless window
\[
 f=(3,5,6,7,9),\qquad \ba=(3,5,1,2,4),\qquad
 (s_1,s_2,s_3,s_4,s_5)=(3,4,1,5,2).
\]
Here $n=5$ and $k=3$. The displayed values were evaluated by the formal definitions of Appendix~\ref{app:lean-interface}.
The strand $S_p$ runs from $b_{s_p}^+$ to $b_p^-$, with each exit $b_j^-$ immediately before
$b_j^+$ in clockwise boundary order (Figure~\ref{fig:clh-boundary-necklace}). The necklace is
\[
 (I_1,I_2,I_3,I_4,I_5)
 =\bigl(\{1,2,4\},\{2,3,4\},\{3,4,5\},\{1,4,5\},\{1,2,5\}\bigr).
\]

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_boundary_necklace.pdf}
\caption{The resolved boundary and necklace of $f=(3,5,6,7,9)$. Chords point from entry to exit; their intersections depict endpoint interlacing. Filled entries and open exits remain distinct when they share an integer label. The necklace rows on the right record membership on the half-open arcs $(s_p,p]$.}
\label{fig:clh-boundary-necklace}
\end{figure}

\paragraph{Pair classes.}
The seven directed crossing edges are
\[
 E_f=\{(1,2),(2,3),(2,4),(3,5),(4,5),(5,1),(5,2)\}.
\]
Exactly $(2,4)$, $(4,5)$ and $(5,2)$ have $s_p=q$.
The remaining unordered pairs are
\[
 \mathrm{Mis}^{\uparrow\downarrow}_f=\{\{1,3\}\},\qquad
 \mathrm{Mis}^{\downarrow\uparrow}_f=\{\{1,4\}\},\qquad
 \text{alignment: }\{3,4\}.
\]
No necklace row contains both $1$ and $3$, and every row contains $1$ or $4$.
Thus both misalignment columns vanish; the alignment is absent from the exponent formula.
Figure~\ref{fig:clh-pair-classes} shows one representative of each class.

\clearpage
\paragraph{Matrices.}
Number the crossing columns in the displayed order of $E_f$, from $1$ to $7$.
Figure~\ref{fig:clh-matrix-worked} gives $M_N$, $P_fDM_N$ and $B$ in that order.
The three other unordered-pair columns are zero in all three matrices and are omitted from the display.
For example, column $2$, the edge $2\to3$, reads
\[
 m=(-1,0,0,0,-1)^{\mathsf T},\qquad
 P_fDm=(0,-1,1,0,0)^{\mathsf T}=e_3-e_2.
\]

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_matrix_worked.pdf}
\caption{The seven crossing columns for $f=(3,5,6,7,9)$, in the order shown above the matrices. Necklace positions index the rows of $M_N$; exit labels index the rows of $P_fDM_N$ and $B$. The two lower matrices agree entry by entry. All three omitted noncrossing columns are zero.}
\label{fig:clh-matrix-worked}
\end{figure}

Figure~\ref{fig:clh-lean-column} follows two columns of Figure~\ref{fig:clh-matrix-worked} through $D$ and $P_f$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_column.pdf}
\caption{Columns $j=2$ (the edge $2\to3$) and $j=7$ (the edge $5\to2$) of Figure~\ref{fig:clh-matrix-worked}, followed from the column $m$ of $M_N$ through $D$ and $P_f$ to the column of $B$, for $\ba=(3,5,1,2,4)$ and $s=(3,4,1,5,2)$. Row $x$ of $P_fDm$ is row $s_x$ of $Dm$; blue marks $-1$ and ochre $+1$. Evaluated by the formal definitions of Appendix~\ref{app:lean-interface}.}
\label{fig:clh-lean-column}
\end{figure}

\clearpage
\paragraph{Half-open columns.}
For a column indexed by $p\to q$, the entry of $M_N$ on row $r$ is
$-\mathbf1_{r\in(s_p,s_q]}$. In column order, the seven arcs are
\[
 (3,4],\ (4,1],\ (4,5],\ (1,2],\ (5,2],\ (2,3],\ (2,4],
\]
and their row sets are, respectively,
\[
 \{4\},\ \{1,5\},\ \{5\},\ \{2\},\ \{1,2\},\ \{3\},\ \{3,4\}.
\]
In particular, the wrapped arc $(4,1]$ contains rows $5$ and $1$, while its initial row $4$ is excluded.
Figure~\ref{fig:clh-column-arcs} draws the seven arcs.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_column_arcs.pdf}
\caption{Every crossing column as a half-open arc of necklace rows. Double solid circles mark rows in the arc; dashed circles mark the other rows. The exponent is $-1$ on the marked rows and $0$ elsewhere. The cyclic order makes $(4,1]=\{5,1\}$ and $(5,2]=\{1,2\}$.}
\label{fig:clh-column-arcs}
\end{figure}

\paragraph{Partitions.}
The two winding-one partitions in Figure~\ref{fig:clh-partitions} are
\[
 \{(1,2,3,5),(2,4,5)\},\qquad
 \{(1,2,4,5),(2,3,5)\}.
\]
Both have two cycles, one containing the wrapped edge $(5,1)$ and the other $(5,2)$.
Each cycle advances a total of $5$ around the labels, so its winding is one.
Either choice therefore gives the cycle decomposition used in the Hessian argument.

Figure~\ref{fig:clh-lean-wp-count} counts the cycles of \eqref{eq:wp-cycle-count} for the two partitions of Figure~\ref{fig:clh-partitions}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_wp_count.pdf}
\caption{The count \eqref{eq:wp-cycle-count} for the two partitions of Figure~\ref{fig:clh-partitions}, $f=(3,5,6,7,9)$. A cycle is a bar of length its total advance $5$, cut into the advances $\operatorname{adv}(p,q)$ of its edges; solid bars are the edges with $p>q$, and the positions run on past label $5$ into the next lap. Both partitions have total advance $10=5\cdot2$ and two edges with $p>q$, $(5,1)$ and $(5,2)$. The advances are counted directly.}
\label{fig:clh-lean-wp-count}
\end{figure}

\section{Proof of the row-difference identity}\label{app:rowdiff-proof}
This appendix proves Proposition~\ref{prop:rowdiff} of \S\ref{sec:gradient}, in the notation of that section.

The proof of that identity rests on one bookkeeping fact about the $\varepsilon$-resolved boundary,
which we isolate first. Split each boundary position $j\in[n]$ into an exit point $j^-$ followed clockwise by an entry
point $j^+$, Galashin's $b^-_j$ and $b^+_j$ \cite[Def.~1.5]{Galashin}, so that the $2n$ refined points
occur clockwise as $1^-,1^+,2^-,2^+,\dots,n^-,n^+$. For an entry point $u^+$ and an exit point $v^-$,
let $J(u^+,v^-)$ be the set of refined points met when moving clockwise from $u^+$, excluding $u^+$
and including $v^-$. For $u,v\in[n]$ write $(u,v]$ for the cyclic half-open integer arc
$\{u+1,u+2,\dots,v\}$, indices modulo $n$, with $(u,u]:=[n]$.

\begin{lemma}[Half-open reading of the resolved boundary]\label{lem:halfopen}
\leavevmode
\begin{enumerate}
\item[\textup{(a)}] For all $u,v\in[n]$, $\{r\in[n]:r^-\in J(u^+,v^-)\}=(u,v]$.
\item[\textup{(b)}] If $j^-$ and $j^+$ both occur in a list of distinct refined points written in
clockwise cyclic order, then $j^+$ immediately follows $j^-$ in that list.
\item[\textup{(c)}] Let $a^+,c^+$ be entry points and $b^-,d^-$ exit points, the four refined points
being distinct. Then
\begin{align}
   a^+,b^-,c^+,d^-\ \text{clockwise} &\ \Longrightarrow\ (a,b]\cap(c,d]=\varnothing;\label{eq:L1}\\
   a^+,b^-,c^+,d^-\ \text{counterclockwise} &\ \Longrightarrow\ (a,b]\cup(c,d]=[n];\label{eq:L2}\\
   a^+,c^+,b^-,d^-\ \text{clockwise} &\ \Longrightarrow\ (a,b]\setminus(c,d]=(a,c].\label{eq:L3}
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Moving clockwise from $u^+$ one meets $(u+1)^-,(u+1)^+,(u+2)^-,\dots$, so the exit points in
$J(u^+,v^-)$ are the $r^-$ with $r=u+1,u+2,\dots,v$, read modulo $n$. If $u=v$, the walk reaches
$u^-$, the last refined point before $u^+$, only after every other exit point.

(b) No refined point lies strictly between $j^-$ and $j^+$ on the clockwise circle, so in any cyclic
list containing both, the successor of $j^-$ is $j^+$.

(c) Write the four points in clockwise order, compare refined arcs, and read rows with (a). In
\eqref{eq:L1} the arcs $J(a^+,b^-)$ and $J(c^+,d^-)$ are the clockwise stretches from $a^+$ to $b^-$
and from $c^+$ to $d^-$ of the order $a^+,b^-,c^+,d^-$; they are disjoint, so no exit point lies in
both. In \eqref{eq:L2} the clockwise order is $a^+,d^-,c^+,b^-$, and the complements of the two arcs
are the stretches from $b^-$ to $a^+$ and from $d^-$ to $c^+$ (each without its first point and with
its last), which are disjoint; so every exit point lies in $J(a^+,b^-)$ or in $J(c^+,d^-)$. In
\eqref{eq:L3} the clockwise order is $a^+,c^+,b^-,d^-$, and $J(a^+,b^-)\setminus J(c^+,d^-)$ is the
stretch from $a^+$ (excluded) to $c^+$ (included). Its exit points are those of $J(a^+,c^-)$, because
$c^-$ is the refined point just before $c^+$ and is not $a^+$; by (a) they are the rows of $(a,c]$.
\end{proof}

Part (b) is the exit-before-entry rule at a shared label, and it decides which integer coincidences
the three patterns of (c) admit. Two of the four points can share an integer only if one is an exit
and the other an entry, and then only where, in the pattern, that exit is immediately followed by
that entry. In \eqref{eq:L1} this allows $b=c$ and $d=a$; in \eqref{eq:L2}, whose clockwise order is
$a^+,d^-,c^+,b^-$, only $c=d$ and $a=b$; in \eqref{eq:L3} only $d=a$, while $c=b$ is excluded because
$c^+$ would be followed by $c^-$. Part (c) needs no other case distinction: it assumes only that the
four refined points are distinct. Figure~\ref{fig:clh-halfopen} draws the reading (a) and the three
patterns, each with a shared label where one is allowed.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/clh_halfopen_arcs.pdf}
\caption{Lemma~\ref{lem:halfopen} on the resolved boundary, cut open for $n=8$; open points are exits $j^-$ and filled points entries $j^+$. A row $r$ is read at its exit point $r^-$, so the refined arc $J(u^+,v^-)$, drawn from its open end $u^+$ to its closed end $v^-$, reads the half-open arc $(u,v]$. In part (c), with $(a,b,c,d)=(s_p,p,s_q,q)$ as in the proof of Proposition~\ref{prop:rowdiff}, the solid arc $J(a^+,b^-)$ reads $A_p$ and the dashed arc $J(c^+,d^-)$ reads $A_q$. In the first and third patterns an integer is shared, and its exit comes immediately before its entry. Schematic; the positions are illustrative.}
\label{fig:clh-halfopen}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{prop:rowdiff}]
The identity is the boundary of a half-open arc, read column by column. We show below that the columns of
$M_N$ are as follows: a pair carrying no directed crossing, in either direction, has a zero column, which
covers every pair meeting a coloop; and for a crossing $p\to q$ the column is
\[
   m_r=-\mathbf 1_{r\in(s_p,s_q]},
\]
minus the indicator of the cyclic half-open arc of rows from $s_p$ to $s_q$. Granting this, a pair carrying no
crossing has a zero column in $P_fDM_N$ and in $B$, which is the incidence matrix of the crossings. For a
crossing $p\to q$ the indicator of $(s_p,s_q]$ changes only from row $s_p$ to $s_p+1$, where it enters the
arc, and from row $s_q$ to $s_q+1$, where it leaves (these differ, $\ba$ being injective), so
\[
   (Dm)_r=m_{r+1}-m_r=\mathbf 1_{r=s_q}-\mathbf 1_{r=s_p},\qquad Dm=e_{s_q}-e_{s_p},
\]
and relabeling by $P_f$ gives $P_fDm=e_q-e_p$, the incidence column $B_{p\to q}$. Hence $P_fDM_N=B$. It
remains to compute the columns.

\emph{The columns of $M_N$.}
By Galashin's affine formula $I_r=\{f(a)\bmod n : a<r\le f(a)\}$, a label $x$ lies in $I_r$ iff, for the
lift $s$ of $s_x$ with the paired lift $x'$ of $x$ obeying $0<x'-s\le n$, one has $s<r\le x'$. Reducing
modulo $n$,
\begin{equation}\label{eq:arc}
   x\in I_r \iff r\in A_x:=(s_x,x]\ \text{(cyclically)}.
\end{equation}
The inequality $x'-s\le n$ is strict exactly when $x$ is not a coloop; for a coloop ($\ba(x)=x$, so
$s_x=x$ and $f(x)=x+n$) one has $x'-s=n$, and $A_x$ is then the whole row set $[n]$ --- $x$ lies in
\emph{every} necklace row. Both readings are used below. In the language of
Lemma~\ref{lem:halfopen}(a), $A_x$ is read off the refined arc $J(s_x^+,x^-)$ swept by the strand $S_x$,
and the three half-open arc facts \eqref{eq:L1}--\eqref{eq:L3} are that lemma's part (c). They hold for
the $\varepsilon$-resolved order with no generic-position assumption, because the four refined
endpoints of two distinct labels are always distinct.

We now recall the exponent formula itself, since the argument turns on exactly which pairs contribute and
with which sign. For $p\ne q$ write $s=s_p$ and $t=s_q$; following \cite[\S5.4]{Galashin}, one says
$\{p,q\}\in\mathrm{Mis}^{\uparrow\downarrow}_f$ when $b^+_{s},b^-_p,b^+_{t},b^-_q$ occur clockwise, and
$\{p,q\}\in\mathrm{Mis}^{\downarrow\uparrow}_f$ when they occur counterclockwise; the two-element sets
$\{s,t\}$ and $\{p,q\}$ are not required to be disjoint, so these definitions explicitly admit
coincidences. Figure~\ref{fig:clh-pair-classes} illustrates these classes together with a crossing and an alignment.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_pair_classes.pdf}
\caption{The four pair classes for $\ba=(3,5,1,2,4)$, with $s=s_p$ and $t=s_q$. Each circle is read clockwise. The blue solid strand runs from $b_s^+$ to $b_p^-$; the ochre dashed strand runs from $b_t^+$ to $b_q^-$. Filled points are entries and open points are exits. The crossing has order $b_s^+,b_t^+,b_p^-,b_q^-$; the alignment has order $b_s^+,b_p^-,b_q^-,b_t^+$. The two misalignments read $b_s^+,b_p^-,b_t^+,b_q^-$ clockwise and counterclockwise, respectively.}
\label{fig:clh-pair-classes}
\end{figure}

With $[\![t_p,t_q]\!]_+=[\![t_q,t_p]\!]_+:=[\![t_q,t_p]\!]$ for $p<q$, Proposition~5.12 of
\cite{Galashin} states that, for $G\in\mathcal G_{\mathrm{red}}(f)$ and $t\in\Theta_f^{\circ}$ at which
$\Meas_G$ is defined, after multiplication by a common scalar
\begin{equation}\label{eq:gal512}
 \Delta_I\bigl(\widetilde\tau(\Meas_G(\mathrm{wt}_t))\bigr)
 =\!\!\prod_{\substack{\{p,q\}\in\mathrm{Mis}^{\uparrow\downarrow}_f\\ p,q\in I}}\!\!
   [\![t_q,t_p]\!]_+
 \cdot\!\!\prod_{\substack{\{p,q\}\in\mathrm{Mis}^{\downarrow\uparrow}_f\\ p,q\notin I}}\!\!
   [\![t_q,t_p]\!]_+
 \cdot\Biggl(\ \prod_{\substack{(p,q)\in E(\vec G^{\,\times}_f)\\ p\in I,\ q\notin I}}\!\!
   [\![t_q,t_p]\!]_+\Biggr)^{\!-1}
\end{equation}
for every face label $I$ of $G$ \cite[eq.~(5.8)]{Galashin}. We use it only at the necklace sets
$I=I_r$, which label the boundary faces of every $G\in\mathcal G_{\mathrm{red}}(f)$ (see the proof of
\cite[Prop.~5.1]{Galashin} in \cite[\S5.5]{Galashin}), so the restriction to face labels costs nothing
here. Three features are all we use. The product is supported on the two Mis classes
and the directed-crossing class: a pair lying in none of them is absent from \eqref{eq:gal512} outright, so
its exponent is zero. Membership in a class is not by itself enough --- a
$\mathrm{Mis}^{\uparrow\downarrow}$ pair contributes only on rows $I$ containing \emph{both} of $p,q$, a
$\mathrm{Mis}^{\downarrow\uparrow}$ pair only on rows containing \emph{neither}, and a directed crossing
$p\to q$ only on rows containing $p$ but not $q$. And the crossing exponent is $-1$, the other two $+1$.

\emph{Coloops.} Suppose first that one of the two labels, say $p$, is a coloop, so $s_p=p$ and
$b^+_{s_p}=b^+_p$. The $\varepsilon$-convention places the exit $b^-_p$ immediately before the entry
$b^+_p$, so \emph{no} refined endpoint lies strictly inside the clockwise arc from $b^-_p$ to
$b^+_{s_p}$. Three of the four patterns are therefore impossible for the pair $\{p,q\}$, whatever $q$ is:
$\mathrm{Mis}^{\uparrow\downarrow}$, whose clockwise order $b^+_{s_p},b^-_p,b^+_{s_q},b^-_q$ returns to
$b^+_{s_p}$ only after $b^+_{s_q}$ and $b^-_q$, would put both of those inside that arc; the crossing
$p\to q$, of clockwise order $b^+_{s_p},b^+_{s_q},b^-_p,b^-_q$, would put $b^-_q$ inside it; and the
crossing $q\to p$, of clockwise order $b^+_{s_q},b^+_{s_p},b^-_q,b^-_p$, would put $b^+_{s_q}$ inside it.
Only $\mathrm{Mis}^{\downarrow\uparrow}$ survives, and it contributes nothing: by \eqref{eq:arc} a coloop
lies in every necklace row, so no necklace row omits both $p$ and $q$, and the second product of
\eqref{eq:gal512} is empty on every row. Hence the $\{p,q\}$ column of $M_N$ is identically zero; and the
matching column of $B$ is zero too, since $p$ lies in no crossing, i.e.\ a coloop is an isolated vertex
of $G_f^{\,x}$. Both sides of the asserted identity vanish on every pair meeting a coloop, so the
identity holds there.

\emph{The generic pair.} Assume from here that neither $p$ nor $q$ is a coloop, so $s_p\ne p$ and
$s_q\ne q$. Taking $I=I_r$ and reading off the $\{p,q\}$ column of $M_N$, the three cases are governed by
the endpoint orders:
\begin{itemize}
\item $\mathrm{Mis}^{\uparrow\downarrow}$: order $s_p^+,p^-,s_q^+,q^-$ clockwise; by \eqref{eq:L1} and
\eqref{eq:arc}, $A_p\cap A_q=\varnothing$, i.e.\ \emph{no} necklace row contains both $p$ and $q$. Since the
first product of \eqref{eq:gal512} contributes only on rows containing both, the $(p,q)$ exponent vanishes
on every necklace row.
\item $\mathrm{Mis}^{\downarrow\uparrow}$: same points counterclockwise; by \eqref{eq:L2},
$A_p\cup A_q$ is the whole row set, so no necklace row omits both. The
second product contributes only on rows containing neither, so the exponent again vanishes.
\item Directed crossing $p\to q$: order $s_p^+,s_q^+,p^-,q^-$ clockwise; by \eqref{eq:L3},
$\{r:p\in I_r,\ q\notin I_r\}=A_p\setminus A_q=(s_p,s_q]$. Proposition~5.12 assigns exponent $-1$ here, so
the column is $m_r=-\mathbf 1_{r\in(s_p,s_q]}$.
\end{itemize}

The coincidence pool is closed: $p\ne q$, $s_p\ne s_q$ ($\ba$ injective), and $s_p\ne p$, $s_q\ne q$
because neither label is a coloop, so the only possible coincidences are $s_p=q$ and $s_q=p$, always
an entry and an exit sharing an integer. The four refined endpoints remain distinct, so
Lemma~\ref{lem:halfopen}(c) applies in every case, and by the paragraph after that lemma a
$\mathrm{Mis}^{\uparrow\downarrow}$ pair admits both coincidences, a $\mathrm{Mis}^{\downarrow\uparrow}$
pair of non-coloops admits neither, and a crossing $p\to q$ admits only $s_p=q$. We write out both
cases for the crossing $p\to q$, whose pattern $s_p^+,s_q^+,p^-,q^-$ is \eqref{eq:L3} with
$(a,b,c,d)=(s_p,p,s_q,q)$.
\begin{itemize}
\item $s_p=q$. The pattern is $q^+,s_q^+,p^-,q^-$; read from $q^-$ it is $q^-,q^+,s_q^+,p^-$, so the exit
$q^-$ is immediately followed by the entry $q^+$, as Lemma~\ref{lem:halfopen}(b) requires. Then
$A_p\setminus A_q=(q,s_q]$, and the shared integer $q$ itself is a row of $A_q=(s_q,q]$, at its closed
end, and not of $A_p=(q,p]$, at its open end, in agreement with the exponent
$-\mathbf 1_{r\in(s_p,s_q]}$. This case is common: for $\ba=(3,1,2)$, the top cell of $\Gr(2,3)$, each
of the three crossings $1\to2\to3\to1$ has $s_p=q$.
\item $s_q=p$. The pattern would be $s_p^+,p^+,p^-,q^-$, in which the entry $p^+$ is immediately
followed by the exit $p^-$. Lemma~\ref{lem:halfopen}(b) excludes this: on the refined circle every point
other than $p^\pm$ lies on the clockwise way from $p^+$ to $p^-$, in particular $s_p^+$ and $q^-$. So
$s_q=p$ never occurs for a crossing $p\to q$. It does occur for the reversed crossing $q\to p$, where
it is the previous case with $p$ and $q$ exchanged, and for $\mathrm{Mis}^{\uparrow\downarrow}$ pairs;
in both, Lemma~\ref{lem:halfopen}(c) applies unchanged.
\end{itemize}
Hence the column $m_r=-\mathbf 1_{r\in(s_p,s_q]}$ of the third bullet is correct for every crossing,
with or without a coincidence.
All non-crossing pair columns are zero, by the coloop step for pairs meeting a coloop and by the first two
bullets otherwise.
\end{proof}

\section{Window induction and partition existence}
\label{app:wp-proof}
\label{sec:wp-combinatorial-bridge}

This appendix proves Proposition~\ref{prop:wp} from the refined endpoint order
alone, by a finite induction. It uses no strand diagram and no plabic-graph citation.
It uses the notation of \S\ref{sec:degree-balance}: the $0$-based permutation $\sigma$ of $\mathbb Z_n$,
its directed edge set $E(\sigma)$, which is the directed crossing-edge set of $G_f^{\,x}$, and the advance
$\operatorname{adv}$. Establishing that \(E(\sigma)\) is an
edge-disjoint union of vertex-simple winding-one cycles, each of length at least
\(3\), therefore proves Proposition~\ref{prop:wp}.

We now enlarge the finite state space used in the induction. A
\emph{decorated bounded window} is an integer tuple
\[
   w=(w_0,\ldots,w_{n-1})
\]
such that the residues
\[
   \bar w_i:=w_i\bmod n\in\mathbb Z_n
\]
form a permutation and
\begin{equation}
   i\le w_i\le i+n
   \qquad(0\le i<n).
   \label{eq:wp-window-bounds}
\end{equation}
A position \(i\) is \emph{fixed} if \(\bar w_i=i\), and \emph{active}
otherwise. At a fixed position one has either \(w_i=i\) or \(w_i=i+n\).
The residue permutation determines an inverse \(s_w\), and we define \(E(w)\)
by the same rule as in \eqref{eq:wp-directed-crossing}, with \(s_w\) in place
of \(s\). The two decorations of a fixed position give the same refined
chord: its endpoints \(i^-,i^+\) are adjacent, so it crosses no other chord.

The original permutation gives the bounded window
\begin{equation}
   w_i^\sigma=
   \begin{cases}
      \sigma(i),&\sigma(i)>i,\\
      \sigma(i)+n,&\sigma(i)\le i,
   \end{cases}
   \label{eq:wp-derangement-lift}
\end{equation}
which is the window of \(f\) in \(0\)-based labels; a coloop \(i\) gets the
decoration \(w_i^\sigma=i+n\). Then \(i<w_i^\sigma\le i+n\), its residue permutation is \(\sigma\), and
\begin{equation}
   E(w^\sigma)=E(\sigma).
   \label{eq:wp-lift-same-edges}
\end{equation}

\begin{lemma}[Active-set restriction]
\label{lem:wp-active-set}
The residue permutation \(i\mapsto\bar w_i\) restricts to a permutation of the
active positions.
\end{lemma}

\begin{proof}
If \(i\) is fixed, then the residue \(i\) already occurs at position \(i\).
Since all residues are distinct, no other position can map to \(i\). Thus the
fixed positions map bijectively to themselves, and their complement does as
well.
\end{proof}

\begin{lemma}[Adjacent active ascent]
\label{lem:wp-adjacent-active-ascent}
If \(w\) has an active position, there are adjacent positions \(a<b\) in the
increasing list of active positions such that
\[
   A:=w_a<B:=w_b.
\]
Every \(r\) with \(a<r<b\) is fixed, and
\begin{equation}
   b\le A<B\le a+n.
   \label{eq:wp-bridge-bounds}
\end{equation}
If \(g\) is obtained by swapping \(A\) and \(B\) at positions \(a,b\), then
\(g\) is again a decorated bounded window.
\end{lemma}

\begin{proof}
Write the active positions as
\[
   i_1<\cdots<i_m.
\]
If \(m>0\), then \(m\ge2\), since a permutation cannot move exactly one
element. By Lemma~\ref{lem:wp-active-set}, the residue at \(i_1\) is another
active position and therefore is strictly larger than \(i_1\); similarly, the
residue at \(i_m\) is strictly smaller than \(i_m\). Boundedness forces
\[
   w_{i_1}=\bar w_{i_1}\le i_m
   <i_1+n\le \bar w_{i_m}+n=w_{i_m}.
\]
Thus the sequence \(w_{i_1},\ldots,w_{i_m}\) cannot be strictly decreasing,
so some adjacent pair in it is an ascent. Choose such a pair and call its
positions \(a<b\). Their adjacency in the active list says precisely that
every \(a<r<b\) is fixed.

Put
\[
   \alpha=A\bmod n,\qquad \beta=B\bmod n.
\]
The label \(\alpha\) is active, so \(\alpha\ne a\). If \(\alpha<a\), boundedness gives
\(A=\alpha+n\ge b\); if \(\alpha>a\), adjacency of \(a,b\) in the active list
gives \(\alpha\ge b\), and boundedness then forces \(A=\alpha\). Thus
\(b\le A\). Similarly, if \(\beta<b\), then \(\beta\le a\) and
\(B=\beta+n\le a+n\); if \(\beta>b\), then \(B=\beta\le n-1<a+n\).
This proves \eqref{eq:wp-bridge-bounds}.

After the swap, the value at \(a\) is \(B\), and
\[
   a<B\le a+n.
\]
The value at \(b\) is \(A\), and
\[
   b\le A<B\le a+n<b+n.
\]
The residues are unchanged as a set, so the swapped tuple is again a decorated
bounded window.
\end{proof}

Define
\begin{equation}
   \operatorname{inv}(w)
   =
   \#\{(i,j):0\le i<j<n,\ w_i>w_j\},
   \qquad
   \mu(w)=\binom n2-\operatorname{inv}(w).
   \label{eq:wp-measure}
\end{equation}

\begin{lemma}[Strict measure decrease]
\label{lem:wp-measure-decrease}
For the swap \(w\mapsto g\) in
Lemma~\ref{lem:wp-adjacent-active-ascent},
\begin{equation}
   \operatorname{inv}(g)=\operatorname{inv}(w)+1,
   \qquad
   \mu(g)=\mu(w)-1.
   \label{eq:wp-measure-drop}
\end{equation}
\end{lemma}

\begin{proof}
For \(a<r<b\), fixedness gives either \(w_r=r\) or \(w_r=r+n\). In the first
case,
\[
   w_r=r<b\le A;
\]
in the second,
\[
   w_r=r+n>a+n\ge B.
\]
Thus no intermediate value belongs to \([A,B]\).

The pair \((a,b)\) changes from the noninversion \(A<B\) to an inversion.
For an intermediate position \(r\), the total inversion contribution of
\((a,r)\) and \((r,b)\) is unchanged: its value lies either below both \(A,B\)
or above both. A position outside \([a,b]\) sees the same two-element multiset
\(\{A,B\}\) on the same side. Hence exactly one inversion is added, proving
\eqref{eq:wp-measure-drop}.
\end{proof}

We next give the exact change in the directed crossing graph. For an integer
lift \(r\), define
\begin{equation}
   \kappa(r^-)=2r,\qquad
   \kappa(r^+)=2r+1.
   \label{eq:wp-kappa}
\end{equation}
Thus
\[
   \kappa((r+n)^\varepsilon)
   =
   \kappa(r^\varepsilon)+2n,
   \qquad \varepsilon\in\{-,+\}.
\]
Write \(x\prec y\) when the chosen integer lifts satisfy
\(\kappa(x)<\kappa(y)\). A chain of four such inequalities contained in one
interval of \(\kappa\)-length \(2n\) records their clockwise cyclic order.

When displaying endpoint orders, the integer before the subscript records the
chosen lift position, while the subscript records the chord label. Thus
\(r_p^+\) denotes the entry point of \(C_p\) represented at integer position
\(r\), so \(r\equiv s_w(p)\pmod n\), and \(r_p^-\) denotes the exit point of
\(C_p\) represented at integer position \(r\), so \(r\equiv p\pmod n\).
The subscript does not enter the order coordinate:
\[
   \kappa(r_p^\varepsilon)=\kappa(r^\varepsilon),
   \qquad \varepsilon\in\{-,+\}.
\]
The label attached to a fixed refined position is always read in the state
\(w\) or \(g\) currently under discussion.

Figure~\ref{fig:clh-window} draws the lemma below. Cut the circle just before
\(a^+\) and lift one turn: the swap moves only the entries of \(\alpha\) and
\(\beta\) between \(a^+\) and \(b^+\), the open swept arc between them holds
\(b^-\) and the isolated chords of fixed positions, and the three regimes are
the three places of the entry \(S^+\) of the chord \(C_b\) relative to the
exits \(A^-\) and \(B^-\).

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/clh_window_transition.pdf}
\caption{The three regimes of Lemma~\ref{lem:wp-local-transition}, on one lifted turn starting at $a^+$. Chords run from entry to exit; two chords cross exactly when their endpoints interlace. In each regime the upper line carries the chords of $w$ and the lower line those of $g$; only the entries of $\alpha$ and $\beta$ differ. The shaded band is the open swept arc from $a^+$ to $b^+$. Schematic; the positions are illustrative.}
\label{fig:clh-window}
\end{figure}

\begin{lemma}[Exact local transition]
\label{lem:wp-local-transition}
Use the notation of Lemma~\ref{lem:wp-adjacent-active-ascent}. If \(A=b\),
then
\begin{equation}
   E(w)=E(g).
   \label{eq:wp-transition-identity}
\end{equation}
Assume \(A>b\). Let \(c=s_w(b)\), and define
\begin{equation}
   S=
   \begin{cases}
      c+n,&c<a,\\
      c,&c>b.
   \end{cases}
   \label{eq:wp-S-lift}
\end{equation}
Then \(b<S<a+n\), and exactly one of the following holds:
\begin{equation}
   S<A:\quad
   E(w)
   =
   \bigl(E(g)\setminus\{\alpha\to b\}\bigr)
   \cup\{\alpha\to\beta,\beta\to b\},
   \label{eq:wp-transition-left}
\end{equation}
\begin{equation}
   A\le S<B:\quad
   E(w)
   =
   E(g)\cup\{b\to\alpha,\alpha\to\beta,\beta\to b\},
   \label{eq:wp-transition-triangle}
\end{equation}
\begin{equation}
   B\le S:\quad
   E(w)
   =
   \bigl(E(g)\setminus\{b\to\beta\}\bigr)
   \cup\{b\to\alpha,\alpha\to\beta\}.
   \label{eq:wp-transition-right}
\end{equation}
Every displayed added edge is absent from \(E(g)\), and every displayed
removed edge is absent from \(E(w)\).
\end{lemma}

\begin{proof}
Only the entries of the labels \(\alpha,\beta\) move:
\begin{equation}
\begin{array}{c|cc}
   &s(\alpha)&s(\beta)\\ \hline
 w&a&b\\
 g&b&a.
\end{array}
\label{eq:wp-entry-swap}
\end{equation}
We first justify that no unlisted label can affect the transition.

The open refined arc from \(a^+\) to \(b^+\) contains \(b^-\), but it does not
contain \(a^-\): at each position the order is \(r^-,r^+\). It also contains
both endpoints \(r^-,r^+\) of every strictly intermediate position
\(a<r<b\). Such a position is fixed, and its adjacent-endpoint chord is
isolated in both \(E(w)\) and \(E(g)\).

Now let \(q\) be active and
\[
   q\notin\{b,\alpha,\beta\}.
\]
By Lemma~\ref{lem:wp-active-set}, the exit label \(q\) is itself an active
position. Since \(a,b\) are adjacent active positions, \(q^-\) is not in the
open arc from \(a^+\) to \(b^+\); the possibility \(q=a\) causes no exception,
because \(a^-\) precedes \(a^+\). Likewise, \(s_w(q)\) is an active position.
It is neither \(a\) nor \(b\), since the entries there belong to
\(\alpha,\beta\), and it cannot lie strictly between them. Thus
\(s_w(q)^+\) is outside the swept arc. The same is true in \(g\), since the
inverse position of \(q\) does not change.

For a pair involving \(\alpha\) and such a \(q\), the three stationary
endpoints are \(\alpha^-,s(q)^+,q^-\). Except when \(\alpha=b\), which is the
separate case \(A=b\), none lies in the swept arc. The analogous assertion
holds for \(\beta\) and \(q\); if \(\beta=a\), its exit is \(a^-\), again
outside the arc. In a finite cyclic order, deleting three stationary points
partitions the remaining points into three cyclic intervals. The points
\(a^+\) and \(b^+\) lie in the same such interval whenever the open arc
between them contains none of the three stationary points. Replacing one by
the other therefore leaves the labeled cyclic order of the four endpoints
unchanged. Hence only pairs contained in
\[
   \{b,\alpha,\beta\}
\]
can change. In particular, the label \(a\) is never an additional special
label: its exit \(a^-\) is outside the swept arc, and if \(a=\beta\) it is
already included in the displayed set.

Suppose first that \(A=b\), so \(\alpha=b\). The pairs \(\{b,q\}\) with \(q\) as above, set
aside there, are noncrossing in both windows. In \(w\) the endpoints of \(b\) are \(a^+\) and
\(b^-\), since \(w_a=A=b\); the open arc between them contains only endpoints of the fixed positions
strictly between \(a\) and \(b\), and the endpoints \(s_w(q)^+\) and \(q^-\) lie outside the swept arc,
as shown above. So the two endpoints of \(b\) are consecutive among the four. In \(g\) the position
\(b\) is fixed, since \(g_b=A=b\), so its endpoints are adjacent and its chord crosses no other
chord. Since \(A<B\le a+n\), the four
endpoints of the only special pair \(\{b,\beta\}\) occur in \(w\) as
\begin{equation}
   a_b^+
   \prec
   b_b^-
   \prec
   b_\beta^+
   \prec
   B_\beta^-.
   \label{eq:wp-Aeqb-w}
\end{equation}
The two endpoints of \(b\) are consecutive in this four-point order, as are
the two endpoints of \(\beta\), so the pair is noncrossing. In \(g\), their
order is
\begin{equation}
   a_\beta^+
   \prec
   b_b^-
   \prec
   b_b^+
   \prec
   B_\beta^-.
   \label{eq:wp-Aeqb-g}
\end{equation}
which is again noncrossing. This proves
\eqref{eq:wp-transition-identity}.

Assume henceforth that \(A>b\). Then \(\alpha,\beta,b\) are distinct. The
entry position \(c=s_w(b)\) is active. It is not \(a\), because
\(\alpha\ne b\), and it is not \(b\), because \(b\) is active. It cannot lie
strictly between \(a,b\), so \eqref{eq:wp-S-lift} is well defined and gives
\begin{equation}
   b<S<a+n.
   \label{eq:wp-S-bounds}
\end{equation}
The relevant exit lifts satisfy
\begin{equation}
   b<A<B<b+n.
   \label{eq:wp-special-exit-order}
\end{equation}

For the pair \(\{\alpha,\beta\}\), independently of the position of \(S\),
the order in \(w\) is
\begin{equation}
   a_\alpha^+
   \prec
   b_\beta^+
   \prec
   A_\alpha^-
   \prec
   B_\beta^-.
   \label{eq:wp-alphabeta-w}
\end{equation}
This is exactly the defining order for \(\alpha\to\beta\). In \(g\), the
order is
\begin{equation}
   a_\beta^+
   \prec
   b_\alpha^+
   \prec
   A_\alpha^-
   \prec
   B_\beta^-.
   \label{eq:wp-alphabeta-g}
\end{equation}
The two \(\alpha\)-endpoints are consecutive in this four-point order, so the
pair is noncrossing. Thus \(\alpha\to\beta\) belongs to
\(E(w)\setminus E(g)\) in all three regimes.

We now inspect the two remaining pairs in each regime.

\smallskip
\noindent\emph{Case \(S<A\).}
For \(\{\alpha,b\}\), the endpoint order in \(w\) is
\begin{equation}
   b_b^-
   \prec
   S_b^+
   \prec
   A_\alpha^-
   \prec
   (a+n)_\alpha^+.
   \label{eq:wp-left-alphab-w}
\end{equation}
The two \(b\)-endpoints and the two \(\alpha\)-endpoints are each consecutive,
so the pair is noncrossing. In \(g\), the order is
\begin{equation}
   b_\alpha^+
   \prec
   S_b^+
   \prec
   A_\alpha^-
   \prec
   (b+n)_b^-.
   \label{eq:wp-left-alphab-g}
\end{equation}
which is the defining order for \(\alpha\to b\).

For \(\{\beta,b\}\), the order in \(w\) is
\begin{equation}
   b_\beta^+
   \prec
   S_b^+
   \prec
   B_\beta^-
   \prec
   (b+n)_b^-.
   \label{eq:wp-left-betab-w}
\end{equation}
so \(\beta\to b\). In \(g\), the order is
\begin{equation}
   S_b^+
   \prec
   B_\beta^-
   \prec
   (a+n)_\beta^+
   \prec
   (b+n)_b^-.
   \label{eq:wp-left-betab-g}
\end{equation}
Here the two \(\beta\)-endpoints are consecutive, so the pair is noncrossing.
Together with \eqref{eq:wp-alphabeta-w}--\eqref{eq:wp-alphabeta-g}, these
orders prove \eqref{eq:wp-transition-left}.

\smallskip
\noindent\emph{Case \(A\le S<B\).}
For \(\{\alpha,b\}\), the endpoint order in \(w\) is
\begin{equation}
   S_b^+
   \prec
   (a+n)_\alpha^+
   \prec
   (b+n)_b^-
   \prec
   (A+n)_\alpha^-.
   \label{eq:wp-middle-alphab-w}
\end{equation}
which is the defining order for \(b\to\alpha\). In \(g\), the order is
\begin{equation}
   b_\alpha^+
   \prec
   A_\alpha^-
   \prec
   S_b^+
   \prec
   (b+n)_b^-.
   \label{eq:wp-middle-alphab-g}
\end{equation}
The two \(\alpha\)-endpoints are consecutive, so the pair is noncrossing.
When \(S=A\), the strict middle inequality in
\eqref{eq:wp-middle-alphab-g} is still valid because
\(A^-\prec A^+\).

For \(\{\beta,b\}\), the endpoint order in \(w\) is
\begin{equation}
   b_\beta^+
   \prec
   S_b^+
   \prec
   B_\beta^-
   \prec
   (b+n)_b^-.
   \label{eq:wp-middle-betab-w}
\end{equation}
so \(\beta\to b\). In \(g\), the order is
\begin{equation}
   S_b^+
   \prec
   B_\beta^-
   \prec
   (a+n)_\beta^+
   \prec
   (b+n)_b^-.
   \label{eq:wp-middle-betab-g}
\end{equation}
which is noncrossing because the two \(\beta\)-endpoints are consecutive.
Together with \eqref{eq:wp-alphabeta-w}--\eqref{eq:wp-alphabeta-g}, these
orders prove \eqref{eq:wp-transition-triangle}.

\smallskip
\noindent\emph{Case \(B\le S\).}
For \(\{\alpha,b\}\), the endpoint order in \(w\) is again
\begin{equation}
   S_b^+
   \prec
   (a+n)_\alpha^+
   \prec
   (b+n)_b^-
   \prec
   (A+n)_\alpha^-.
   \label{eq:wp-right-alphab-w}
\end{equation}
so \(b\to\alpha\). In \(g\), the order is
\begin{equation}
   b_\alpha^+
   \prec
   A_\alpha^-
   \prec
   S_b^+
   \prec
   (b+n)_b^-.
   \label{eq:wp-right-alphab-g}
\end{equation}
so the pair is noncrossing.

For \(\{\beta,b\}\), the endpoint order in \(w\) is
\begin{equation}
   b_\beta^+
   \prec
   B_\beta^-
   \prec
   S_b^+
   \prec
   (b+n)_b^-.
   \label{eq:wp-right-betab-w}
\end{equation}
The two \(\beta\)-endpoints are consecutive, so the pair is noncrossing. In
\(g\), the order is
\begin{equation}
   S_b^+
   \prec
   (a+n)_\beta^+
   \prec
   (b+n)_b^-
   \prec
   (B+n)_\beta^-.
   \label{eq:wp-right-betab-g}
\end{equation}
which is the defining order for \(b\to\beta\). When \(S=B\), the exit
\(B^-\) precedes the entry \(B^+\), so the first \(\beta\)-exit encountered
after \(S_b^+=B_b^+\) is \((B+n)_\beta^-\); this is why equality belongs to
the third regime. Together with
\eqref{eq:wp-alphabeta-w}--\eqref{eq:wp-alphabeta-g}, these orders prove
\eqref{eq:wp-transition-right}.
\end{proof}

\begin{lemma}[Winding arithmetic]
\label{lem:wp-winding-arithmetic}
In the triangle case \eqref{eq:wp-transition-triangle},
\[
   b\to\alpha\to\beta\to b
\]
has winding one. In each subdivision case, the two-edge replacement has the
same total advance as the removed edge.
\end{lemma}

\begin{proof}
By \eqref{eq:wp-special-exit-order},
\[
\begin{aligned}
   \operatorname{adv}(b,\alpha)&=A-b,\\
   \operatorname{adv}(\alpha,\beta)&=B-A,\\
   \operatorname{adv}(\beta,b)&=b+n-B.
\end{aligned}
\]
Their sum is \(n\), proving the triangle assertion. In the left subdivision,
\[
\begin{aligned}
   \operatorname{adv}(\alpha,b)
   &=b+n-A\\
   &=(B-A)+(b+n-B)\\
   &=\operatorname{adv}(\alpha,\beta)
     +\operatorname{adv}(\beta,b).
\end{aligned}
\]
In the right subdivision,
\[
\begin{aligned}
   \operatorname{adv}(b,\beta)
   &=B-b\\
   &=(A-b)+(B-A)\\
   &=\operatorname{adv}(b,\alpha)
     +\operatorname{adv}(\alpha,\beta).
\end{aligned}
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:wp}]
The induction establishes the stronger statement for every decorated bounded
window \(w\): \(E(w)\) is an edge-disjoint union of winding-one directed
cycles. It is a strong induction on the nonnegative integer \(\mu(w)\) from
\eqref{eq:wp-measure}.

If \(w\) has no active position, its residue permutation is the identity.
Thus each \(w_i\) is either \(i\) or \(i+n\), every chord has adjacent
endpoints \(i^-,i^+\), and
\[
   E(w)=\varnothing.
\]
Conversely, a state with an active position cannot be terminal:
Lemma~\ref{lem:wp-adjacent-active-ascent} supplies an adjacent active ascent.
Thus the all-fixed windows are exactly the terminal states of the reduction.

Suppose \(w\) is not terminal. Choose \(a,b\) as in
Lemma~\ref{lem:wp-adjacent-active-ascent}, and let \(g\) be the swapped
window. Lemma~\ref{lem:wp-measure-decrease} gives \(\mu(g)<\mu(w)\), so the
induction hypothesis supplies an edge-disjoint partition of \(E(g)\) into
winding-one directed cycles.

In the identity case \eqref{eq:wp-transition-identity}, retain this partition.
In the triangle case \eqref{eq:wp-transition-triangle}, add
\[
   b\to\alpha\to\beta\to b
\]
as a new part; it winds once by Lemma~\ref{lem:wp-winding-arithmetic}.

Consider the left subdivision \eqref{eq:wp-transition-left}. The edge
\(\alpha\to b\) has a unique owner cycle in the partition of \(E(g)\).
Replace that occurrence by
\[
   \alpha\to\beta\to b.
\]
The new edges belong to \(E(w)\setminus E(g)\), so they occur nowhere else in
the old partition, and Lemma~\ref{lem:wp-winding-arithmetic} preserves the
total advance. The labels \(\alpha,\beta,b\) are distinct. The substituted
closed walk has total advance \(n\), so it is vertex-simple by
Lemma~\ref{lem:winding-simple}; in particular the inserted vertex \(\beta\)
does not already occur elsewhere in the owner cycle.

The right subdivision \eqref{eq:wp-transition-right} is identical: replace
the uniquely owned edge \(b\to\beta\) by
\[
   b\to\alpha\to\beta.
\]
The inserted label \(\alpha\) is distinct from \(b,\beta\), the two new edges
are absent from \(E(g)\), the advance is preserved, and
Lemma~\ref{lem:winding-simple} again shows that the new owner cycle is
vertex-simple.

In every case the resulting cycles are edge-disjoint and exhaust \(E(w)\).
This completes the induction. Applying it to \(w^\sigma\) and using
\eqref{eq:wp-lift-same-edges} proves the required decomposition of
\(E(\sigma)\).

Next, a vertex-simple directed cycle of winding one is a rotation of the
increasing order of its support. Indeed, for representatives
\(v_i\in\{0,\ldots,n-1\}\),
\[
   \sum_i\operatorname{adv}(v_i,v_{i+1})
   =
   n\cdot
   \#\{i:v_{i+1}<v_i\},
\]
because the ordinary differences telescope. Winding one therefore means
that the cycle has exactly one descent; rotating to begin immediately after
that descent makes its labels strictly increasing. No resulting cycle has
length \(1\), since the crossing graph is irreflexive, or length \(2\), since
it is antisymmetric: for distinct \(p,q\) the four refined points
\(s(p)^+,s(q)^+,p^-,q^-\) are all distinct, and the clockwise pattern
witnessing \(q\to p\) is not a cyclic rotation of the one witnessing
\(p\to q\), so the two cannot hold at once. Thus every support has
cardinality at least \(3\).
Finally, summing $\operatorname{adv}(p,q)=q-p+n\mathbf1_{p>q}$ around each
cycle gives exactly one wrapped edge per cycle, proving the count in
\eqref{eq:wp-cycle-count} as well.
\end{proof}

\begin{remark}[Machine verification]\label{rem:machine}
Lean formalizes the window induction of this appendix as the proof of
\texttt{Conj43.\allowbreak winding\_\allowbreak one\_\allowbreak partition}, with both forms of the cycle count \eqref{eq:wp-cycle-count} and the
extension to decorated permutations. Lemma~\ref{lem:winding-simple} and
Lemmas~\ref{lem:wp-active-set}--\ref{lem:wp-winding-arithmetic} are also frozen statements of their own, with
Lemma~\ref{lem:wp-measure-decrease} in the measure \eqref{eq:wp-measure}; the formal proof of the partition
terminates on a different measure (Appendix~\ref{app:lean-interface}). The strand-diagram proof of
\S\ref{sec:wp-strand} is not formalized. Table~\ref{tab:formal-map} lists every numbered result with its Lean
statements.
\end{remark}

\section{A second proof, from strand diagrams}\label{app:wp-strand}\label{sec:wp-strand}
The following proof of Proposition~\ref{prop:wp} is geometric and independent of
\S\ref{sec:wp-combinatorial-bridge}; it is not formalized, and Remark~\ref{rem:wp-imports} lists what it
imports.

\begin{proof}[Second proof of Proposition~\ref{prop:wp}]
Suppress fixed strands, which are isolated in the crossing graph, and split each
boundary position into distinct points $i^-,i^+$ in clockwise order.  A nonfixed
strand $S_p$ runs from the entry $s_p^+$ to the exit $p^-$.  Write
$\operatorname{adv}(p,q)=(q-p)\bmod n\in\{1,\ldots,n-1\}$.

\emph{Black-clique cycles.}  Choose a reduced alternating strand diagram with
strand permutation $f$, which exists by Postnikov's monotone triple-diagram
construction \cite[Lem.~14.6, Cor.~14.7 with Cor.~14.2]{Postnikov}.  At a boundary vertex merged
from the pair $b_i,b_i'$ in the passage from triple diagrams to alternating strand diagrams
\cite[the map $T\mapsto D$ after Def.~14.3, and Lem.~14.4]{Postnikov}, use the black boundary
resolution, constructed in the boundary collars below. It is not the order the merge itself gives, which
puts each entry before its exit (Figure~\ref{fig:clh-strand-corner}(d), not used):
a black boundary corner becomes one small transverse crossing, while the other germ order becomes none.  Every transverse intersection is then a corner of exactly
one counterclockwise strand face, hence of the corresponding black vertex of
the reduced plabic graph.

Read the exit labels at that black vertex in clockwise order.  They form a black
clique
\[
   L\setminus\{b_1\},\ldots,L\setminus\{b_m\},
\]
with $b_1,\ldots,b_m$ in cyclic order.  This clockwise orientation is the one
fixed in \cite[Rem.~9.6, with Thm.~9.12 and the two remarks after it]{OPS}: the plabic-tiling boundary
vectors are clockwise,
and the black-clique vertices $v_L-v_{b_i}$ retain that orientation.  Thus the
black vertex supplies the directed cycle
\[
   C_F:b_1\longrightarrow b_2\longrightarrow\cdots
       \longrightarrow b_m\longrightarrow b_1.
\]
Its advances telescope to $n$, so it winds once.  Bivalent black vertices give
honest winding-one bigons.  Taking all black vertices gives a multiset of
winding-one cycles, possibly with both orientations of the same unordered edge.

\emph{Signed excess, including the boundary.}
Use target labels: $S_p$ ends at $p$, and an ordinary graph face contains $p$
in its label precisely when it lies to the left of $S_p$.
Contract same-color interior edges before taking the strand diagram; the two
strand segments along such an edge are parallel, and contraction preserves
the face labels \cite[\S6]{OPS}.
The correspondence between the graph's cyclic face order and the plabic
tiling is supplied by \cite[Thm.~9.12 and the following two remarks]{OPS};
Remark~9.6 there fixes its clockwise orientation. Degree-two vertices are
treated as two-corner cycles, even though their two-element cliques are
represented by single edges in the tiling.

Let $m(p,q)$ be the multiplicity of $p\to q$ among the clockwise black-clique
cycles. In an ordinary Cartesian chart, define the local clockwise
intersection sign by
\[
  \varepsilon_c(p,q)=-\operatorname{sgn}\det(t_p,t_q),
\]
where $t_p,t_q$ are the oriented strand tangents. Put the black vertex west
of an interior crossing and its white neighbor east. Label the rays, in
clockwise order starting northwest, as
\[
  p_{\rm out},\quad q_{\rm out},\quad
  p_{\rm in},\quad q_{\rm in}.
\]
We may take $t_p=(-1,1)$ and $t_q=(1,1)$, so
$\varepsilon_c(p,q)=+1$. The black, counterclockwise strand face occupies
the west sector: its directed boundary enters on $S_q$ and leaves on $S_p$.
The ordinary graph faces north and south of the crossing have labels
\[
  K\cup\{q\}=L\setminus\{p\},
  \qquad
  K\cup\{p\}=L\setminus\{q\},
  \qquad L=K\cup\{p,q\}.
\]
Indeed, the north face is left of $S_q$ and right of $S_p$, and the south
face has the opposite memberships. Clockwise around the black vertex,
north precedes south. The corresponding clique step is therefore $p\to q$:
its contribution to $m(p,q)-m(q,p)$ is $+1$, exactly the intersection sign.
For $(q,p)$ both contributions are $-1$; for every other pair they are zero.
Orientation-preserving changes of chart give all interior corners.

Here is the boundary construction explicitly (Figure~\ref{fig:clh-strand-corner}). Write $r=\bar f(i)\ne i$;
$S_i$ exits at $i$ and $S_r$ enters there. In a small collar with the disk
to the west, clockwise along the boundary is downward. Place the exit
$i^-$ above the entry $i^+$. At a black neighbor, the exit germ approaches
from southwest and the entry germ returns northwest. Joining these to the
upper exit and lower entry makes one transverse crossing with the ray
configuration just described, with $(p,q)=(r,i)$. It contributes the
black-clique step $r\to i$ and sign $+1$. At a white neighbor, the exit germ
is northwest and the entry germ is southwest; the two connections to the
same ordered endpoints are disjoint. Disjoint collars implement these
choices simultaneously, without meeting any other strand. Fixed strands
have already been suppressed.
This specifies the refinement after Postnikov's boundary merge; it is an
additional local construction, not a statement of the merge itself
\cite[Def.~14.3 and the following map; cf. the construction preceding
Cor.~14.2]{Postnikov}.

Every black corner is now counted once, and every transverse crossing has
exactly one black owner. A bivalent black vertex has clique steps $p\to q$
and $q\to p$, so its two local signs cancel. Summing over all corners gives
\begin{equation}\label{eq:signed-excess}
  m(p,q)-m(q,p)
  =\sum_c\varepsilon_c(p,q)
  =I_{\rm cw}(S_p,S_q).
\end{equation}
The four refined endpoints of two distinct strands are distinct. Homotoping
the two strands to chords through proper arcs with these endpoints fixed
preserves algebraic intersection: generic interior tangencies create or
delete opposite signs, and no intersection can cross the boundary.
The homotopy need not remain alternating. In the clockwise endpoint order
$s_p^+,s_q^+,p^-,q^-$ the ordered chord tangents have negative Cartesian
determinant. Thus
\[
 I_{\rm cw}(S_p,S_q)=
 \begin{cases}
  1,&s_p^+,s_q^+,p^-,q^-\text{ occur clockwise},\\
 -1,&s_q^+,s_p^+,q^-,p^-\text{ occur clockwise},\\
  0,&\text{otherwise}.
 \end{cases}
\]
Consequently the signed excess is exactly the directed crossing-edge vector
of $G_f^{\,x}$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_strand_corner.pdf}
\caption{The local sign count behind \eqref{eq:signed-excess}. (a)~An interior crossing at a black corner, with the
black, counterclockwise strand face to the west: the rays in clockwise order are $p_{\rm out},q_{\rm out},p_{\rm in},
q_{\rm in}$, the faces north and south are labelled $L\setminus\{p\}$ and $L\setminus\{q\}$, and the clique step
$p\to q$ has sign $\varepsilon_c(p,q)=+1$. (b)~The black resolution at a boundary position $i$ next to a black
vertex, with the exit $i^-$ before the entry $i^+$ clockwise: one crossing, the step $r\to i$, $r=\ba(i)$. (c)~Next
to a white vertex: no crossing. (d)~The other refinement, which is not used: it puts the entry first and gives the
white-clique step $i\to r$ with the opposite sign. Schematic.}
\label{fig:clh-strand-corner}
\end{figure}

\emph{Integral cancellation.}  First delete every bigon, cancelling its two
opposite occurrences.  Suppose occurrences of $p\to q$ and $q\to p$ remain.
They have distinct owner cycles: a winding-one cycle is vertex-simple by
Lemma~\ref{lem:winding-simple}, and a vertex-simple cycle containing both
orientations is precisely the already deleted bigon.

Remove $p\to q$ from its owner $C_1$ and $q\to p$ from its owner $C_2$.  The
remainders are paths
\[
   P_1:q\rightsquigarrow p,
   \qquad P_2:p\rightsquigarrow q.
\]
If $d=\operatorname{adv}(p,q)$, their advances are $n-d$ and $d$.
Consequently $P_1P_2$ is a closed walk of total advance $n$, hence a
vertex-simple winding-one cycle by Lemma~\ref{lem:winding-simple}.  Replace $C_1,C_2$ by
this cycle.  Each operation removes two edge occurrences, preserves every
signed multiplicity in \eqref{eq:signed-excess}, and therefore terminates.

At termination only one orientation of each unordered pair remains.
Equation~\eqref{eq:signed-excess} then forces exactly one occurrence of every
positive crossing edge and no occurrence of a noncrossing edge.  The surviving
winding-one cycles are edge-disjoint and exhaust $G_f^{\,x}$.  No bigon survives,
so every cycle has length at least three.
For the count, $\operatorname{adv}(p,q)=q-p+n\mathbf1_{p>q}$.
Summing around a winding-one cycle cancels the raw differences, so that cycle
contains exactly one wrapped edge. Summing over the partition gives
\eqref{eq:wp-cycle-count}.
\end{proof}

\begin{remark}[what the strand-diagram proof imports, and why nothing depends on it]\label{rem:wp-imports}
The proof just given rests on three imported facts --- the existence of a reduced alternating strand
diagram with prescribed strand permutation and the merge of the boundary vertex pairs
\cite[Lem.~14.6, Cor.~14.7 with Cor.~14.2; the map $T\mapsto D$ following Def.~14.3, and Lem.~14.4]{Postnikov},
and the clockwise orientation of the black-clique
vertices \cite[Rem.~9.6, with Thm.~9.12 and the two remarks after it]{OPS} --- and on the local sign
bookkeeping \eqref{eq:signed-excess}, which is derived above ray by ray, at interior corners and in the
boundary collars. The pointers into
\cite{Postnikov} have been checked against arXiv:math/0609764 (single version, no journal counterpart);
the black boundary resolution used above is not stated by that merge, whose map puts each entry before its
exit; it is the additional local construction given in the boundary collars of the proof. The \cite{OPS}
pointers have been checked. A reader who prefers not
to take those on trust can rely on the proof in \S\ref{sec:wp-combinatorial-bridge}: it proves the same
statement from the refined endpoint order alone, uses none of these citations, and is the version that is
machine checked (Remark~\ref{rem:machine}). Nothing later in the paper depends on which of the two proofs is
used.
\end{remark}

\section{Analytic and quantitative proofs}\label{app:analytic-proofs}
This appendix holds the proofs of the sharp cotangent cycle inequality (Theorem~\ref{thm:sharp-cot}) of
\S\ref{sec:sharp-convexity} and of the real-analytic statements of Corollary~\ref{cor:analytic-critical}.

\subsection{The sharp cotangent cycle inequality}
We first record a diagonal-form criterion.  If real numbers
$a_1,\ldots,a_m$ have at most one nonpositive entry, then
\begin{equation}\label{eq:diag-criterion}
 \sum_i a_i d_i^2\geq0\qquad\text{whenever }\sum_i d_i=0
\end{equation}
if and only if either every $a_i\geq0$, or exactly one entry, say $a_m$, is
negative, the others are positive, and
\begin{equation}\label{eq:reciprocal-criterion}
 \sum_i\frac1{a_i}\leq0.
\end{equation}
For in the latter case, putting $T=\sum_{i<m}a_i^{-1}$, weighted
Cauchy--Schwarz gives
\[
 \sum_{i<m}a_i d_i^2\geq\frac{d_m^2}{T}.
\]
Condition \eqref{eq:reciprocal-criterion} says $T\leq-1/a_m$, so
$1/T+a_m\geq0$.  Conversely, if
\eqref{eq:reciprocal-criterion} fails, take $d_m=-1$ and
$d_i=(1/a_i)/T$ for $i<m$.  Then $\sum_i d_i=0$ and the form equals
$1/T+a_m<0$.

\begin{lemma}[Localization of the shifted sign change]
\label{lem:sharp-localization}
Let $m\geq3$ and $0<\eta<\pi/m$, and put $c=\kappa_m^\star(\eta)$.  Then
\begin{equation}\label{eq:sharp-localization}
 0<c<\tan\!\left(\frac{(m-2)\eta}{2}\right).
\end{equation}
The upper bound fails at the excluded endpoint: $\kappa_m^\star(\pi/m)=\cot(\pi/m)
=\tan\bigl((m-2)(\pi/m)/2\bigr)$, so there the inequality is an equality.  This is harmless, because
Theorem~\ref{thm:sharp-cot} disposes of $\eta=\pi/m$ in its first sentence and invokes the lemma only for
$\eta<\pi/m$.
\end{lemma}

\begin{proof}
Only the upper bound remains after the positivity observation above.  Put
\[
 a=\frac{m\eta}{2},\qquad u=\frac{(m-2)\eta}{2},
 \qquad g(t)=t\cot t.
\]
Then $0<u<a<\pi/2$, $\eta=a-u$, $(m-1)\eta=a+u$, and
\begin{equation}\label{eq:g-difference}
 c=\frac{g(a-u)-g(a+u)}{2a}.
\end{equation}
Product-to-sum gives
\[
 g(a-u)-g(a+u)
 =\frac{a\sin(2u)-u\sin(2a)}{\sin^2a-\sin^2u}.
\]
The function $\tan t/t$ is strictly increasing on $(0,\pi/2)$, since its
derivative has the sign of $t-\sin t\cos t$, whose derivative is
$2\sin^2t$.  Hence
$u\sin a\cos u-a\sin u\cos a>0$, and a common-denominator calculation yields
\begin{align*}
 2a\tan u-[g(a-u)-g(a+u)]
 ={}&\frac{2\cos a}{\cos u(\sin^2a-\sin^2u)}\\
 &\qquad\cdot
 (u\sin a\cos u-a\sin u\cos a)>0.
\end{align*}
Now use \eqref{eq:g-difference}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp-cot}]
If $\eta=\pi/m$, the angle constraints force every $\alpha_i=\eta$, while
\eqref{eq:sharp-kappa} reduces to
$\kappa_m^\star(\eta)=\cot\eta$; the assertion and sharpness are immediate.
Assume henceforth that $0<\eta<\pi/m$.

Put $c=\kappa_m^\star(\eta)$, $\phi=\arctan c$, and
$\vartheta=\pi/2-\phi$, so that $\cot\vartheta=c$.  By
Lemma~\ref{lem:sharp-localization},
\begin{equation}\label{eq:phi-bound}
 0<\phi<\frac{(m-2)\eta}{2},
 \qquad
 \vartheta>\frac{\pi-(m-2)\eta}{2}.
\end{equation}
The shifted coefficient $A_i:=\cot\alpha_i-c$ is nonpositive exactly when
$\alpha_i\geq\vartheta$.  There cannot be two such angles, since then
\[
 \sum_i\alpha_i\geq2\vartheta+(m-2)\eta>\pi.
\]
If every $A_i\geq0$, the result follows; this includes the case in which
an angle equals $\vartheta$ (there is at most one with $\alpha_i\geq\vartheta$), so
that its $A_i=0$.  Suppose therefore that, after relabeling, $A_m<0$ and $A_i>0$
for $i<m$.  Then $\alpha_m>\vartheta$, hence $\cot\alpha_m-c\neq0$ and
$h(\pi-S)$ below is defined throughout the region considered.

Write $r=m-1$, $\beta_i=\alpha_i$ for $i<m$,
$S=\sum_{i<m}\beta_i$, and define
\[
 h(t)=\frac1{\cot t-c},\qquad
 F(\beta_1,\ldots,\beta_r)
 =\sum_{i<m}h(\beta_i)+h(\pi-S).
\]
Thus $F=\sum_iA_i^{-1}$.  We show that $F$ is nonincreasing in each
$\beta_i$ throughout the one-negative region.  Since
\[
 h'(t)=\frac1{(\cos t-c\sin t)^2}
 =\frac{\sec^2(t+\phi)}{1+c^2},
\]
one has
\begin{equation}\label{eq:F-sharp-derivative}
 \frac{\partial F}{\partial\beta_i}
 =h'(\beta_i)-h'(\alpha_m).
\end{equation}
Both $\beta_i+\phi$ and
$S-\phi=\pi-(\alpha_m+\phi)$ lie in $(0,\pi/2)$.  Moreover,
\[
 (S-\phi)-(\beta_i+\phi)
 =\sum_{j\neq i,m}\beta_j-2\phi
 \geq(m-2)\eta-2\phi>0.
\]
Since $\sec^2$ increases on $(0,\pi/2)$ and
$\sec^2(\alpha_m+\phi)=\sec^2(S-\phi)$,
\eqref{eq:F-sharp-derivative} is negative.

Set $P=\cot\eta$ and $Q=\cot((m-1)\eta)$.  At the boundary
configuration,
\[
 c=\frac{P-(m-1)Q}{m},\qquad
 P-c=\frac{(m-1)(P+Q)}m,\qquad
 -Q-c=-\frac{P+Q}{m}.
\]
Here
\[
 P+Q=\frac{\sin(m\eta)}{\sin\eta\sin((m-1)\eta)}>0,
\]
so the boundary point indeed lies in the one-negative region, and
\[
 F(\eta,\ldots,\eta)
 =\frac{m}{P+Q}-\frac{m}{P+Q}=0.
\]
Starting at this boundary point and increasing the coordinates one at a time
stays in the same one-negative region, with no change of the distinguished
index \(m\). At every intermediate point,
\(\eta\leq\beta_i\leq\beta_i^{\rm final}<\vartheta\), while
\(\alpha_m=\pi-\sum_{i<m}\beta_i\) decreases monotonically but remains at
least its final value \(\alpha_m^{\rm final}>\vartheta\). Thus \(A_m<0\)
and every \(A_i>0\) for \(i<m\) throughout the path. Therefore
\begin{equation}\label{eq:F-boundary-max}
 F(\beta_1,\ldots,\beta_r)\leq F(\eta,\ldots,\eta)=0.
\end{equation}
Thus \eqref{eq:reciprocal-criterion} holds.  Applying the diagonal criterion
to $A_i=\cot\alpha_i-c$ proves \eqref{eq:sharp-cycle-bound}.

For the data \eqref{eq:sharp-extremizer}, the shifted quadratic form equals
\[
 (m-1)\frac{(m-1)(P+Q)}m
 +(m-1)^2\left(-\frac{P+Q}{m}\right)=0.
\]
Hence the Rayleigh quotient is exactly $c$, proving sharpness.
\end{proof}

\subsection{Real-analytic critical coordinates}
\begin{proof}[Proof of Corollary~\ref{cor:analytic-critical}]
We use the standard real-analytic structure on the real Grassmannian: on the
chart where a $k$-column minor is nonzero, a plane is represented uniquely by
a matrix whose corresponding columns form the identity matrix, and the
remaining entries are coordinates. Its transition maps are rational with
nonzero denominators. The open positroid variety is a smooth locally closed
algebraic subvariety defined over $\mathbb R$
\cite[Thm.~5.9]{KnutsonLamSpeyer}; its real locus has the induced
real-analytic submanifold structure. We do not assert smoothness of its
closure or of the complex critical variety.

The gauge slice is open in $T$, and has dimension $d_f$, as in the proof of
Theorem~\ref{thm:main}. The analytic map $\theta\mapsto(e^{i\theta_p})_p$
of \eqref{eq:t-of-theta} takes the whole slice into $\Theta_f^\circ$ of
\eqref{eq:theta-circ}. Composing with the regular map of
\cite[Prop.~5.1]{Galashin} is real-analytic, and
\cite[Lem.~5.13]{Galashin} and \eqref{eq:meas-identification} identify
this composition with $\Meas_f$. Its values are real. In the Grassmannian
charts just described, its coordinate functions are therefore real-valued
real-analytic functions, giving analyticity into the real Grassmannian.
Since the values lie in the smooth real locus of $\Pi_f^\circ$, the
same assertion holds with that target.

The left twist is regular on $\Pi_f^\circ$
\cite[\S5.4]{Galashin}, and its necklace minors do not vanish there
\cite[eq.~(2.4)]{Galashin}. After fixing projective scale locally,
$\log|\Delta_{I_r}(\widetilde\tau(X))|$ is real-analytic on the real
locus. Applying $P_fD$ removes the common scale. This gives a real-analytic
$\mathbb R^n$-valued extension of $R_f$ to a neighbourhood of $\Critf$.
Equivalently, use the ordinary-minor formula of Remark~\ref{rem:untwisted}.
Only its restriction to $\Critf$ needs to take values in $W:=\im(B)$.

By Proposition~\ref{prop:grad}, $G_f=B\log\sin\delta$ is real-analytic
on the admissible chamber, and the identity $R_f\circ\Meas_f=G_f$
holds on the whole slice. Thus, for $h\in T$,
\[
 dR_f|_{\Meas_f(\theta)}\,d\Meas_f|_\theta(h)=H_f(\theta)h.
\]
Here the differential of $R_f$ can be taken using the ambient extension.
Proposition~\ref{prop:psd} says that the kernel of $H_f$ consists exactly
of component shifts. Its intersection with $T$ is zero, so
$d\Meas_f|_\theta$ is injective on $T$. Theorem~\ref{thm:main} gives
that $\Meas_f$ is a homeomorphism onto its image with the subspace
topology. The analytic immersion theorem now makes this image an embedded
real-analytic submanifold of dimension $d_f$.

For the inverse, $H_f(\theta)$ has image $W$, and $H_f(\theta)|_T:T\to W$
is an isomorphism: it is injective and both spaces have dimension $d_f$.
This is an isomorphism between two possibly different subspaces of
$\mathbb R^n$, not an assertion that $H_f$ preserves $T$.
The analytic inverse function theorem therefore applies to
$G_f:\Thef\to W$. Its injectivity, established in the proof of
Theorem~\ref{thm:main}, makes the local analytic inverses agree on overlaps.
Consequently $G_f^{-1}$ is analytic on the open set $G_f(\Thef)\subset W$.
The restriction of $R_f$ to the embedded critical cell is analytic as a
$W$-valued map: one may compose its ambient extension with any linear
projection $\mathbb R^n\to W$. Its values belong to $G_f(\Thef)$, so
$\Meas_f^{-1}=G_f^{-1}\circ R_f$ is real-analytic.

Finally, $N_f$ is analytic into positive projective space. The well-defined
analytic map $\mathcal R([z])=-P_fD\log z$, for any positive representative $z$,
satisfies $\mathcal R\circ N_f\circ\Meas_f=G_f$. Differentiating shows that
$N_f\circ\Meas_f$ has injective differential, and therefore so does
$N_f$ on $\Critf$. Its topological embedding is
Corollary~\ref{cor:necklace-embedding}, so it is a real-analytic embedding.
Its inverse on its image is the analytic map
$N\mapsto\Meas_f(G_f^{-1}(-P_fD\log N))$.

There is no deleted collision locus in this argument. Equation~(5.2) of
\cite{Galashin} excludes $t_p=\pm t_q$ only for crossing pairs;
\cite[Prop.~5.1 and Lem.~5.13]{Galashin} apply at every admissible
specialization. The last paragraph of Proposition~\ref{prop:grad}
establishes the identity there directly. Noncrossing collisions are
interior points of the slice; crossing collisions are inadmissible and
are outside the statement. If $d_f=0$, the slice and critical cell are
single points, and the conclusions have their usual zero-dimensional
meaning.
\end{proof}

\section{Scope: the companion manuscript, and cells with loops}\label{app:scope}
Everything in this paper is a symbolic proof: no step depends on a finite computation or a numerical
certificate. Three further developments of the same machinery are correspondingly separated into the
companion paper \cite{GuetzBoundary}.
It treats the boundary
compactification of the shift, where descent on the open strata of non-top cells is left as a conjecture; the exact finite cross-stratum theorems at
$n=5$ and on the $n=6$ one-skeleton, which are computer-assisted; and the partition-independent sharp
full-Hessian modulus for the dense cyclic five-cell, which is an exact computer-assisted certificate.
None of the three is used here. Decorated and looped cells lie outside the loopless scope of
Theorem~\ref{thm:main}, as does Problem~5.2 of \cite{Galashin}; see Remark~\ref{rem:loops} and \S\ref{app:loops} for what a
looped extension would involve, which we do not claim.

\subsection{Cells with loops}\label{app:loops}
Galashin states Conjecture~4.3 for loopless $f$ only, and Theorem~\ref{thm:main} is stated on exactly that
domain. Reading \cite[Def.~1.8]{Galashin} verbatim for an arbitrary $f\in\mathcal B(k,n)$ --- a reading
that is ours, not Galashin's, since his Section~4 fixes $f$ loopless --- a loop label $p$ (that is,
$f(p)=p$) is a lollipop in every reduced graph \cite[\S2.2]{Galashin}: its boundary vertex is white and
adjacent to a black interior leaf, so the pendant edge lies in every almost perfect matching, carries
weight $1$, and forces $p$ out of the index set of every nonvanishing minor. Hence the $p$-th column
of $\Meas_f(\theta)$ vanishes, $p$ is an isolated vertex of $G_f^{\,x}$, $\Theadm=\Theta_{f'}^{\mathrm{adm}}\times\R$,
and deleting the lollipop leaves a graph with strand permutation $f'=f\setminus\{p\}$,
a bounded affine permutation of period $n-1$ and rank $k$. That graph is again reduced: deleting a pendant
edge with a free end keeps the $k(n-k)+1-\ell(f)$ faces of a reduced graph \cite[\S2.2]{Galashin},
and $\ell(f)=\ell(f')+k$ (stated in the proof of \cite[Thm.~7.12]{LamGrassmann}) makes this the count
$k(n-1-k)+1-\ell(f')$ that characterizes the reduced graphs for $f'$; independently, the four conditions
of \cite[Thm.~13.2]{Postnikov} pass to the deleted graph, the lollipop's edge lying on no other trip.
The combinatorial facts are Lean theorems (\texttt{TP.\allowbreak deleteLoop\_\allowbreak bdd}, \texttt{TP.\allowbreak affRank\_\allowbreak deleteLoop}, \texttt{TP.\allowbreak affLength\_\allowbreak deleteLoop}). So $\Meas_f(\theta)$ is the image of
$\Meas_{f'}(\theta')$, $\theta'$ the other angles, under the zero-column embedding $\Gr(k,n-1)\hookrightarrow\Gr(k,n)$,
and the looped statement, that $\Meas_f$ is a homeomorphism from the gauge slice onto
$\Critf$, follows from Theorem~\ref{thm:main} for $f$ with its loops deleted. This is a proof candidate
under the reading above; \emph{none of it is claimed in this paper}, whose scope remains loopless.

\subsection{The component reduction}\label{app:reduction}
This subsection states and proves the component reduction of \S\ref{sec:reduction}, with two remarks on it.

\begin{lemma}[Component reduction]\label{lem:reduction}
Let $f$ be loopless and let $[n]=C^{(1)}\sqcup\dots\sqcup C^{(c_f)}$ be the connected components of
$G_f^{\,x}$. Then:
\begin{enumerate}
\item for each $r$, erasing from the strand diagram $D_f$ every strand $S_p$ with $p\notin C^{(r)}$ and
relabeling the surviving strands and boundary vertices by $[n_r]$, $n_r=|C^{(r)}|$, yields a strand diagram
in the sense of \cite[Def.~4.5]{Galashin}; its strand permutation is a loopless bounded affine permutation
$f^{(r)}:=f|_{C^{(r)}}\in\mathcal B(k_r,n_r)$ \textup{\cite[\S4.4]{Galashin}};
\item the restriction map $\rho:\theta\mapsto(\theta|_{C^{(1)}},\dots,\theta|_{C^{(c_f)}})$ is a
homeomorphism $\Thef\to\Theta_{f^{(1)}}^{>0}\times\cdots\times\Theta_{f^{(c_f)}}^{>0}$, and there is a
homeomorphism $\Sigma:\Critf\xrightarrow{\ \sim\ }
\Crit_{f^{(1)}}^{>0}\times\cdots\times\Crit_{f^{(c_f)}}^{>0}$
\textup{\cite[Prop.~4.10]{Galashin}} which \emph{intertwines the measurement maps}: the square
\begin{equation}\label{eq:reduction-square}
\begin{array}{ccc}
 \Thef & \xrightarrow{\ \rho\ } & \prod_r\Theta_{f^{(r)}}^{>0}\\[2pt]
 \ \downarrow{\scriptstyle\Meas_f} & &\ \downarrow{\scriptstyle\prod_r\Meas_{f^{(r)}}}\\[2pt]
 \Critf & \xrightarrow{\ \Sigma\ } & \prod_r\Crit_{f^{(r)}}^{>0}
\end{array}
\end{equation}
commutes, i.e.\ $\Sigma(\Meas_f(\theta))=\bigl(\Meas_{f^{(r)}}(\theta|_{C^{(r)}})\bigr)_r$;
\item if $C^{(r)}=\{p\}$ is a singleton then $S_p$ crosses nothing, $\Theta_{f^{(r)}}^{>0}$ is a point, and
the factor is a point;
\item every non-singleton $C^{(r)}$ has $\overline{f^{(r)}}$ fixed-point-free.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) is \cite[\S4.4]{Galashin}: after the erasure the directions of the surviving strands
still alternate around the boundary of the disk, so the relabeled diagram is a strand diagram in the
sense of \cite[Def.~4.5]{Galashin}.

For~(2), the commutation in \eqref{eq:reduction-square} is not an extra hypothesis: it is how
Proposition~4.10 of \cite{Galashin} is proved. There the disk is split at a boundary label whose two
$\varepsilon$-resolved endpoints lie in different components, producing two cyclic intervals $P,Q$, each
a union of components of $G_f^{\,x}$, with restrictions $g=f|_P$ and $h=f|_Q$. Galashin first records
that $\theta$ is $f$-admissible if and only if $\theta|_P$ is $g$-admissible and $\theta|_Q$ is
$h$-admissible, and then establishes the homeomorphism by the explicit minor identities (4.4)--(4.6)
between $X=\Meas_f(\theta)$ and the pair $\bigl(\Meas_g(\theta|_P),\Meas_h(\theta|_Q)\bigr)$, showing
that each determines the other. In other words the map exhibited there is
$\Meas_f(\theta)\mapsto\bigl(\Meas_g(\theta|_P),\Meas_h(\theta|_Q)\bigr)$, which is exactly the
commuting square for a two-factor splitting; iterating the splitting over the $c_f$ components gives
\eqref{eq:reduction-square}. The top arrow $\rho$ is a homeomorphism because admissibility is a
conjunction of conditions each involving a single component (both labels of an $f$-crossing lie in one
component), and because the gauge slice fixes exactly one angle in each component, so $\rho$ is the
restriction of a linear isomorphism between the ambient affine slices.

For~(3), an isolated vertex of $G_f^{\,x}$ is a strand
crossing no other, so the erased diagram has a single strand and no admissibility constraint; the gauge
fixes its angle. For~(4), a fixed point of $\overline{f^{(r)}}$ is a strand of $D_f|_{C^{(r)}}$ running
between adjacent $\varepsilon$-resolved endpoints, which therefore crosses no other surviving strand and is
isolated in the crossing graph of $f^{(r)}$; since that graph is connected and $n_r\ge2$, there is no such
strand.
\end{proof}

\begin{remark}[why this is not a restriction of $\ba$]\label{rem:not-restriction}
Part~(1) is an erasure-and-relabeling, not the restriction of $\ba$ to an invariant subset, and the
distinction is not cosmetic: a component of $G_f^{\,x}$ need not be $\ba$-stable. Galashin flags the
mechanism --- for $p\in[n]$ the endpoints $b^-_p$ and $b^+_p$ may lie in different components of $D_f$,
so the boundary vertex $b_p$ appears to belong to two components at once \cite[\S4.4]{Galashin}. The
smallest instance is $n=2$, $\ba=(2\,1)$: both chords join adjacent $\varepsilon$-resolved endpoints, so
$G_f^{\,x}$ has no edges and $\{1\}$ is a component, yet $\ba(1)=2$. Relabeling after erasure is what makes
$f^{(r)}$ well defined regardless.
\end{remark}

Because \eqref{eq:reduction-square} commutes and its horizontal arrows are homeomorphisms, $\Meas_f$ is a
homeomorphism $\Thef\to\Critf$ if and only if every $\Meas_{f^{(r)}}$ is one on its factor; and a finite
product of homeomorphisms is a homeomorphism. So Theorem~\ref{thm:main} for all loopless $f$ follows from
Theorem~\ref{thm:main} for those $f$ with $\ba$ fixed-point-free.

\begin{remark}[no standing fixed-point-free hypothesis]\label{rem:no-fpf}
The proof of Proposition~\ref{prop:rowdiff} covers coloops directly (the ``Coloops'' step of its proof), and
Proposition~\ref{prop:wp}, Proposition~\ref{prop:psd} and Theorem~\ref{thm:main} are stated and proved
for every loopless $f$. No statement in \S\ref{sec:gradient}--\S\ref{sec:shift} assumes $\ba$
fixed-point-free. Lemma~\ref{lem:reduction} is therefore not needed for the general loopless case; we
keep it because it identifies the product structure of $\Critf$ and gives a second, independent route to
it.
\end{remark}

Figure~\ref{fig:clh-lean-reduction} shows two constructions: the components of the crossing graph (Lemma~\ref{lem:reduction}) and the deletion of a loop (Remark~\ref{rem:loops}).

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_reduction.pdf}
\caption{(a) The crossing graph of the loopless $f$ with $\ba=(3,1,2,6,4,5)$ has two connected components, $\{1,2,3\}$ (blue, solid) and $\{4,5,6\}$ (ochre, dashed); the ringed vertex is the least label of its component. (b) Deleting a loop: $n=5$, $f(i)=i+5$ except $f(3)=3$; here $\ell(f)=4$ and $k=4$, and after the deletion $\ell(f')=0$. Panel (a) is evaluated by the formal definitions of Appendix~\ref{app:lean-interface}; the lengths and the rank in panel (b) are counted directly.}
\label{fig:clh-lean-reduction}
\end{figure}

\section{Hyperbolic volume and earlier variational principles}\label{app:volume}
This appendix expands the comparison summarized in \S\ref{sec:intro}.

The immediate statistical-mechanical antecedent is Kenyon's critical dimer model
\cite{Kenyon}. Galashin's introduction constructs critical cells from this model on
isoradial plabic tilings \cite[Introduction and \S1.2]{Galashin}. Kenyon's critical
dimer weight is $2\sin\alpha$, where $\alpha$ is a rhombus half-angle
\cite[\S2.3]{Kenyon}; the same sine factor appears in Lemma~\ref{lem:hinge},
whereas Galashin's interior-edge normalization is $\sin(\theta_q-\theta_p)$.
The train-track criterion for rhombic embeddings is due to Kenyon--Schlenker
\cite[Thm.~3.1]{KenyonSchlenker}.
Kenyon's earlier variational argument \cite[\S8, Prop.~8.1 and Thm.~8.2]{Kenyon}
parametrizes isoradial embeddings by a convex space of rhombus angles and obtains
strict concavity by restricting a sum of per-rhombus functions to a linear
subspace. This is a close antecedent of the mechanism here in the embedded
regime, though his normalized log-determinant includes an energy term and is
not identified with $-\Psi_f$.

The distinction relevant here is between positive individual cotangents and positivity
after cycle assembly. When every $\delta_e<\pi/2$, $H_f$ is a graph Laplacian with
positive weights, so its positivity and kernel follow directly from the incidence
matrix. The admissible chamber also permits $\delta_e>\pi/2$, where individual
weights are negative; Proposition~\ref{prop:wp} supplies the cycles that preserve
positivity there. The local rhombus comparison requires an orientation convention:
for ordered unit sides $u_p=e^{-2i\theta_p}$ and $u_q=e^{-2i\theta_q}$, the
counterclockwise signed area is
$\det(u_p,u_q)=-\sin(2\delta_e)$. Thus the \emph{clockwise} signed area is
$\sin(2\delta_e)=2\sin^2(\delta_e)\cot\delta_e$ and has the sign of the Hessian
weight. This local calculation does not assert that every admissible tuple gives
a global rhombic embedding, or identify the crossing-graph Laplacian with the
electrical network of \cite[\S1.6]{Galashin}.

Folded rhombi also occur in the flat and minimal isoradial immersions of
Boutillier--Cimasoni--de~Tili\`ere
\cite[Thms.~15 and~23; \S3.4]{BoutillierCimasoniDeTiliere}.
Their minimal-immersion theorem is stated for graphs without unbounded faces;
the disk boundary and local angle-map conditions require a separate comparison
before one could identify our admissible chamber with their space $Y_G$
\cite[\S4 and Lem.~26]{BoutillierCimasoniDeTiliere}. No such identification is
used here. Proposition~\ref{prop:wp} supplies the winding-one decomposition
that extends our convexity argument across the folds.

The potential of \eqref{eq:potential} is not a new function. Normalise the antiderivative by
$L(u)=\int_0^u\log\sin t\,dt$ (so $L(0)=0$; \eqref{eq:potential} fixes only $L'$), and let
$\Lambda(x)=-\int_0^x\log\lvert2\sin t\rvert\,dt$ be Milnor's Lobachevsky function. Then
$L(u)=-\Lambda(u)-u\log2$ identically on $(0,\pi)$, and by \eqref{eq:cycle-sum} together with
Proposition~\ref{prop:wp} the quantity $\sum_e\delta_e(\theta)$ is a constant --- $\pi$ times the number
of cycles in any winding-one partition --- on the whole chamber. Hence
\begin{equation}\label{eq:lobachevsky}
   \Psi_f(\theta)=-\sum_e\Lambda\bigl(\delta_e(\theta)\bigr)+\mathrm{const},
\end{equation}
with the same gradient and the same Hessian as the right-hand sum: \emph{$\Psi_f$ is minus a sum of
Lobachevsky functions.} Under Galashin's identification $v_p=\exp(2i\theta_p)$
\cite[Rem.~1.2]{Galashin} a winding-one cycle of $G_f^{\,x}$ is an ideal polygon inscribed in a circle in
$\partial\mathbb H^3$, whose edges are the chords of length $2\sin\delta_e$ of Remark~\ref{rem:chord},
and $\sum_{e\in Z}\Lambda(\delta_e)$ is the hyperbolic volume of the ideal polyhedron $P_Z$ obtained by
coning that polygon to the ideal point $\infty$. For a $3$-cycle, $P_Z$ is an ideal tetrahedron and this is
Milnor's formula for its volume in terms of its dihedral angles \cite[Appendix, Lem.~2]{Milnor}, in the form
$\mathrm{vol}(T)=\Lambda(\alpha)+\Lambda(\beta)+\Lambda(\gamma)$ recorded in
\cite[Lem.~5.1]{FuterGueritaud}.\footnote{No result of this paper depends on any reference of this
appendix: \eqref{eq:lobachevsky}, the constancy of $\sum_e\delta_e$ and the fan triangulation below are
internal, Lemma~\ref{lem:cot} is proved in \S\ref{sec:convex}, and the $m=3$ formula is used only to read
\eqref{eq:lobachevsky}.}
For $m\ge4$ it follows from that case by fan triangulation. Cutting the
polygon from $v_{p_1}$ decomposes $P_Z$ into the ideal tetrahedra
$\mathrm{conv}(v_{p_1},v_{p_j},v_{p_{j+1}},\infty)$, $2\le j\le m-1$; the Euclidean base triangle of the
$j$-th is inscribed in the same circle, so by the inscribed-angle theorem its angles are $\delta_{e_j}$,
$\pi-A_j$ and $A_{j-1}$, where $A_j=\delta_{e_1}+\dots+\delta_{e_j}$ (these sum to $\pi$, as they must,
because $A_m=\pi$ by \eqref{eq:cycle-sum}). Since $\Lambda$ is odd and $\pi$-periodic
\cite[Appendix, Lem.~1]{Milnor},
$\Lambda(\pi-A_j)=-\Lambda(A_j)$, so summing Milnor's formula over $j$ telescopes to
$\Lambda(A_1)-\Lambda(A_{m-1})+\sum_{j=2}^{m-1}\Lambda(\delta_{e_j})
=\sum_{e\in Z}\Lambda(\delta_e)$, using $A_1=\delta_{e_1}$ and $A_{m-1}=\pi-\delta_{e_m}$.
So Proposition~\ref{prop:psd} says that a total hyperbolic volume is concave in these angles --- the
analytic mechanism of the Casson--Rivin programme, in which strict concavity of the volume functional on
the space of angle structures of an ideal triangulation is the key input
\cite{Rivin1994,Rivin1996}, \cite[Thm.~1.2 and Lem.~5.3]{FuterGueritaud}. The same functional underlies Bobenko and
Springborn's variational principles for circle patterns, whose functionals are built from
$\operatorname{Im}\mathrm{Li}_2$, i.e.\ from Clausen's $\mathrm{Cl}_2$ with
$\Lambda(x)=\tfrac12\mathrm{Cl}_2(2x)$ \cite{BobenkoSpringborn}, and
Lemma~\ref{lem:cot} for $m=3$ is the classical cotangent formula for the Dirichlet energy of a
piecewise-linear function on a Euclidean triangle \cite{Duffin}, \cite[Lem.~5]{PinkallPolthier}; for $m\ge4$ the lemma
reduces to $m=3$ by telescoping the partial sums $A_j=\alpha_1+\dots+\alpha_j$,
$D_j=d_1+\dots+d_j$, so it may be read as a classical fact rather than a new one.
It is also classical for every $m$ at once, in the theory of the special Lagrangian equation. Put
$\lambda_i=\cot\alpha_i$ and $S(\lambda)=\sum_i\arctan\lambda_i$. Then $\alpha_i=\tfrac\pi2-\arctan\lambda_i$, so
$\sum_i\alpha_i=\pi$ reads $S(\lambda)=(m-2)\pi/2$. Since $\partial_iS=\sin^2\alpha_i$ and
$-\tfrac12\partial_i^2S=\cot(\alpha_i)\sin^4\alpha_i$, a vector $t$ is tangent to this level set exactly when
$d_i=t_i\sin^2\alpha_i$ satisfies $\sum_id_i=0$, and then $-\tfrac12D^2S(t,t)=\sum_i\cot(\alpha_i)\,d_i^2$. So
Lemma~\ref{lem:cot}, without its equality case, says that the level set $\{S=(m-2)\pi/2\}$ is convex. That is
Yuan's lemma \cite[Lem.~2.1]{Yuan}, stated for every phase $c$ with $\lvert c\rvert\ge(m-2)\pi/2$ and proved by
the argument of \S\ref{sec:convex}: at most one obtuse angle, weighted Cauchy--Schwarz over the others, and
superadditivity of $\tan$. For even $m$ at $c=(m-2)\pi/2$ it is \cite[Lem.~8.1]{CNS}, as Yuan notes.
Figure~\ref{fig:clh-lean-lobachevsky} draws $\Lambda$ at the seven gaps of the worked example of Appendix~\ref{app:worked-example}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_lobachevsky.pdf}
\caption{The Lobachevsky function $\Lambda(\delta)=-\int_0^{\delta}\log\lvert2\sin t\rvert\,dt$ on $(0,\pi)$, with the seven gaps $\delta_e$ of $\ba=(3,5,1,2,4)$ and $\theta/\pi=(0,0.1,0.7,0.3,0.8)$ marked and labelled by their edges $e$. They sum to $2\pi$, so by \eqref{eq:lobachevsky} $\Psi_f=-\sum_e\Lambda(\delta_e)+\mathrm{const}$. Numerical values, in floating point.}
\label{fig:clh-lean-lobachevsky}
\end{figure}

Kenyon also relates the Lobachevsky sum to dimer entropy: in the periodic setting
of \cite[\S10.4, Thm.~10.3]{Kenyon}, volume per site equals $2\pi$ times entropy
per site. This is a related variational interpretation, not an entropy formula
for our finite boundary problem. In particular, no normalization of a finite
dimer partition function is identified with $\Psi_f$ here.

What is new here is not the functional but the setting, and the decomposition that produces it. The
domain is not the angle-structure polytope of an ideal triangulation: there is no $3$-manifold and no
edge condition. The variables are the $n$ circle positions $\theta_p$; the ``angles'' are their
differences along the crossing graph; and the relation $\sum_{e\in Z}\delta_e=\pi$ is an \emph{identity}
in $\theta$, equation~\eqref{eq:cycle-sum}, not a constraint cutting out the domain --- so the
nonemptiness of the angle-structure space, which is the hard part in the Casson--Rivin setting, does not
arise, while the image of $\theta\mapsto(\delta_e)_e$ is in general a proper affine subspace of the
product of the cycle simplices. Convexity restricts to a subspace, so the positivity in
Proposition~\ref{prop:psd} is inherited from the classical concavity \emph{once the cycles are
available}, and the new ingredient is Proposition~\ref{prop:wp}: the crossing graph of any
loopless bounded affine permutation decomposes into inscribed polygons each winding exactly once around
the circle. We are not aware of a counterpart to that statement in the variational literature.

Two things this reading does not give. It does not identify $\Meas_f$ with a map studied there: Rivin's
uniqueness of a critical point is a different assertion and is used nowhere below. And it does not
supply boundary control. $\Lambda$ is finite at $0$ and at $\pi$, so $\Psi_f$ extends continuously to
the closed chamber; each $\ell_e=\log\sin\delta_e$ is singular there, but the singularities can cancel in
$G_f=B\ell$. For the directed triangle of Figure~\ref{fig:clh-matrix-small} and $\theta(t)=(0,t,2t)$,
$\delta=(t,t,\pi-2t)$ and $G_f(\theta(t))=(\log(2\cos t),0,-\log(2\cos t))\to(\log2,0,-\log2)$ as
$t\downarrow0$, although $\theta(t)$ tends to a vertex of the chamber. So the gradient need not diverge at
the boundary, let alone with the uniform coercivity a compactification argument would need. Nor is the
gradient image convex: for the same triangle $(\log2,0,-\log2)$ is the midpoint of the images of the
triangles with side ratios $(1/4,1,1)$ and $(1,1/4,1)$, but it would need the degenerate ratio $(1:1:2)$.

\section{Two constructions on actual instances}\label{app:lean-regimes}
The two figures of this appendix draw constructions of the paper on actual instances: the window transition of
Lemma~\ref{lem:wp-local-transition} and the component reduction of Lemma~\ref{lem:reduction}. Every value in them is
computed by the formal definitions of Appendix~\ref{app:lean-interface} (\texttt{Conj43.\allowbreak WindowLemmasDefs} and
\texttt{Conj43.\allowbreak ReductionDefs}); like the paper's other figures, they illustrate and are used in no proof.

\subsection*{The window transition}
Figure~\ref{fig:clh-window} draws the three regimes of Lemma~\ref{lem:wp-local-transition} schematically.
Figure~\ref{fig:clh-lean-regimes} draws them, with the case $A=b$, on actual decorated bounded windows: in each panel
an adjacent active ascent $a<b$ of a window $w$ is exchanged to give $g$, and the chords of both are drawn on one
lifted turn.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clh_lean_regimes.pdf}
\caption{The cases of Lemma~\ref{lem:wp-local-transition} on actual windows: $S<A$ (top left), $A\le S<B$ (top
right), $B\le S$ (bottom left) and $A=b$ (bottom right). Positions are the lifted positions of one turn, counted from
$1$; entries are filled and exits hollow, and each chord runs from a strand's entry to its exit: $\alpha$'s strand
blue, $\beta$'s ochre and dashed, $b$'s dark, the others grey. In the case $A=b$ the strands of $\alpha$ and $b$
coincide. Green dots mark the crossings in $E(w)$ only and vermillion squares those in $E(g)$ only; the two sets are
listed below each panel. Computed by the formal definitions of Appendix~\ref{app:lean-interface}.}
\label{fig:clh-lean-regimes}
\end{figure}

\subsection*{The component reduction}
Figure~\ref{fig:clh-lean-reduction-parts} draws the parts of Lemma~\ref{lem:reduction} on small cells, writing
$f^{(C)}$ for the restriction to a component $C$. In (a), the cell $\ba=(3,1,2,6,4,5)$ of
Figure~\ref{fig:clh-lean-reduction} has two crossing components; erasing the strands outside each and relabeling the
survivors from the least label gives $\overline{f^{(C)}}=(3,1,2)$ for both, with every crossing kept, as part (1)
says. In (b), $\ba=(3,1,2,4)$: the label $4$ crosses nothing, so $\{4\}$ is a component, whose gauge slice is a point
(part (3)), while the other component restricts to $(3,1,2)$, which has no fixed point (part (4)). In (c), the angles
$\theta/\pi=(0,0.2,0.8,0.1,0.4,0.7)$ on the cell of (a) restrict to each component, anchored at its least label, and
every gap $\delta_e$ is unchanged: the slice half of part (2). Panel (d) is the smallest instance of
Remark~\ref{rem:not-restriction}: for $\ba=(2,1)$ the crossing graph has no edges, so $\{1\}$ is a component, yet
$\ba(1)=2$ lies outside it.

\begin{figure}[!htbp]
\centering
\includegraphics[width=0.92\linewidth]{figures/clh_lean_reduction_parts.pdf}
\caption{Lemma~\ref{lem:reduction} on actual cells. (a) Part (1): the two components of $\ba=(3,1,2,6,4,5)$ each
restrict, after erasure and relabeling, to $(3,1,2)$. (b) Parts (3) and (4): for $\ba=(3,1,2,4)$ the coloop $4$ is a
one-label component with a one-point slice, and the other component restricts to a permutation without fixed points.
(c) The slice half of part (2): restricting $\theta$ to each component keeps every gap $\delta_e$; the bars show
$\delta_e/\pi$ before and after the relabeling. (d) Remark~\ref{rem:not-restriction}: for $\ba=(2,1)$ the component
$\{1\}$ is not carried to itself. Computed by the formal definitions of Appendix~\ref{app:lean-interface}.}
\label{fig:clh-lean-reduction-parts}
\end{figure}

\end{document}